\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{5b563f854bd6f09c8d94b4a3dec5152932d2c6197114e2ee9f753177bc611567}
\newcommand{\revS}{f6e8694eaa882a356b91616e82a5bd87a22f0a8884c2183ec0d5b13499f984f2}
\newcommand{\revD}{6e2eabe2401947948d27c58f1393b456073e36a8103b0f8b0fb2876b99806941}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\cj}[1]{\overline{#1}}
\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\one}{\mathbf 1}
\newcommand{\zetaA}{\boldsymbol\zeta}
\newcommand{\Dser}[2]{D_{#1}(#2)}
\newcommand{\Lser}[2]{L(#1,#2)}
\newcommand{\cmult}[1]{\widehat{#1}}
\DeclareMathOperator{\ord}{ord}
\newcommand{\ordN}{\operatorname{ord}^{*}}

\newcommand{\Sel}{\mathcal S}
\newcommand{\SelS}{\mathcal S^{+}}
\newcommand{\Mem}{\mathcal M}
\newcommand{\gf}[1]{\gamma_{#1}}
\newcommand{\dG}[1]{d_{#1}}
\newcommand{\join}{\star}
\newcommand{\Aunit}{\mathsf U}

\newcommand{\GR}{\Gamma_{\mathbb R}}
\newcommand{\Lz}{\Lambda_{\zeta}}
\newcommand{\Lzero}{\Lambda_{0}}
\newcommand{\zetaone}{\zeta_{1}}
\newcommand{\lz}{\lambda_{0}}
\newcommand{\RQ}[1]{R_{#1}}
\newcommand{\Bpsi}{B_{\psi}}
\newcommand{\ZZ}[1]{\mathcal Z(#1)}
\newcommand{\zin}[3]{N_{#1}(#2,#3)}
\newcommand{\vM}{\Lambda_{\mathrm M}}
\newcommand{\PsiC}{\Psi_{\mathrm C}}

\newcommand{\Nsimp}{N_1}
\newcommand{\ReLD}[2]{\Re\bigl(#1'(#2)/#1(#2)\bigr)}
\newcommand{\Mab}[2]{M_{#1,#2}}
\newcommand{\fl}[1]{\lfloor #1\rfloor_{+}}
\newcommand{\lloc}[1]{\ell^{\mathrm{loc}}_{#1}}
\newcommand{\trig}{\psi_{1}}
\newcommand{\htop}[1]{\tau_{#1}}
\newcommand{\phase}[1]{\phi_{#1}}
\newcommand{\tri}{\operatorname{tri}}
\newcommand{\Kh}{\widehat K}
\newcommand{\ex}[1]{\operatorname{e}(#1)}
\newcommand{\PR}[1]{\mathcal P_{#1}}
\newcommand{\PRN}[2]{\mathcal P_{#1,#2}}
\newcommand{\PB}[1]{\mathcal B_{#1}}

\title{A primitive function in the Selberg class with multiple zeros at a positive upper proportion of the simple zeros of the Riemann zeta function}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Multiple zeros of a primitive function at simple zeta zeros}

\hypersetup{
  pdftitle={A primitive function in the Selberg class with multiple zeros at a positive upper proportion of the simple zeros of the Riemann zeta function},
  pdfauthor={Yifeng Li},
  pdfsubject={We construct an element F of the Selberg class with gamma factor Q\textasciicircum s Gamma(s/sqrt 2)\textasciicircum 128 whose order at each non-trivial zero of the Riemann zeta function zeta is at least 128 times the multiplicity of that zero; every factor of F in the Selberg class other than 1 has irrational degree greater than 2; consequently there is a primitive function P other than zeta of the Selberg class such that, for every c < 1/(270 pi) and arbitrarily large T, at least c T log T distinct simple zeros rho of zeta with 0 < Im rho <= T are zeros of P of order at least 2; this disproves Perelli's simple zeros and distinct zeros conjectures, including their interpretation with zeros counted as points; the construction uses the reflection method of Gu and Iskander, and the proportion of simple zeros is proved by Montgomery's argument; we also prove that if a and b are in the Selberg class with functional equations whose gamma factors have degrees d != d', and M(x) = sum over primes p <= x of |a(p) - b(p)|/sqrt p satisfies M(x) <= C\textunderscore eps x\textasciicircum eps for every eps > 0 and all x >= 1, then there is C with M(x) >= log x/(128 max(d, d')) - C for all x >= 1; the results are formalised in Lean 4},
  pdfkeywords={Selberg class, primitive functions, Riemann zeta function, multiple zeros, simple zeros conjecture, pair correlation, degree, strong multiplicity one, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
We construct an element $F$ of the Selberg class with gamma factor $Q^s\Gamma(s/\sqrt2)^{128}$ whose
order at each non-trivial zero of the Riemann zeta function $\zeta$ is at least $128$ times the
multiplicity of that zero. Every factor of $F$ in the Selberg class other than $1$ has irrational
degree greater than $2$. Consequently there is a primitive function $P\ne\zeta$ of the Selberg class
such that, for every $c<1/(270\pi)$ and arbitrarily large $T$, at least $cT\log T$ distinct simple
zeros $\rho$ of $\zeta$ with $0<\Im\rho\le T$ are zeros of $P$ of order at least $2$. This disproves
Perelli's simple zeros and distinct zeros conjectures, including their interpretation with zeros
counted as points. The construction uses the reflection method of Gu and Iskander, and the
proportion of simple zeros is proved by Montgomery's argument. We also prove that if $a$ and $b$ are
in the Selberg class with functional equations whose gamma factors have degrees $d\ne d'$, and
$M(x)=\sum_{p\le x}\abs{a(p)-b(p)}/\sqrt p$ satisfies $M(x)\le C_\varepsilon x^\varepsilon$ for every
$\varepsilon>0$ and all $x\ge1$, then there is $C$ with $M(x)\ge\log x/(128\max(d,d'))-C$ for all
$x\ge1$. The results are formalised in Lean~4.
\end{abstract}

\keywords{Selberg class, primitive functions, Riemann zeta function, multiple zeros, simple zeros
conjecture, pair correlation, degree, strong multiplicity one, formal verification}

\section{Introduction}\label{sec:intro}

\subsection{The Selberg class and the conjectures of Perelli}

The Selberg class $\Sel$ consists of the Dirichlet series $\sum_{n\ge1}a(n)n^{-s}$ with $a(1)=1$
whose coefficients satisfy the Ramanujan bound, which have an Euler product, and which continue to
$\C$ with at most a pole at $s=1$ and satisfy a functional equation with a gamma factor
$\gf G(s)=Q^s\prod_{j=1}^{n_G}\Gamma(\lambda_js+\mu_j)$, whose degree is $\dG G=2\sum_j\lambda_j$
(\cref{def:selberg}). We represent an element of $\Sel$ by its arithmetic function $a$. Its
Dirichlet series $\Dser as$ has the meromorphic continuation $\Lser as=g(s)/(s-1)^m$, where $g$ is
entire of finite order; we call $g$ the numerator of the functional equation $(G,m,g)$ of $a$. For
$\rho\ne1$ we write $\ord_\rho a$ for the order $\ord_\rho g$ of a numerator $g$ of $a$; it is finite
and does not depend on the numerator, and the degree $\deg a$ equals $\dG G$ for every functional
equation $(G,m,g)$ of $a$ (\cref{sec:selberg}). An element $a\ne\one$ of $\Sel$ is primitive if it
is not the product of two elements of $\Sel$ different from $\one$. Conrey and Ghosh prove that
every $F\in\Sel$ is $1$ or has degree at least $1$ \cite[Theorem~3.1, p.~7]{ConreyGhosh1993}, that
every function in $\Sel$ is a product of primitive functions \cite[Corollary~3.3, p.~10]{ConreyGhosh1993},
with the additivity of the degree stated in its proof, and that every $F\in\Sel$ of degree less than
$2$ is primitive in their sense, which does not require $F\ne1$
\cite[Corollary~3.4, p.~10]{ConreyGhosh1993}. Kaczorowski and Perelli prove that the extended
Selberg class has no element of degree strictly between $1$ and $2$
\cite[Theorem, p.~1399]{KaczorowskiPerelli2011VII}. Balasubramanian and Raghunathan prove that their
class $\mathfrak A^\#$ has no element of degree $1<d<2$
\cite[Theorem~1.1, p.~2]{BalasubramanianRaghunathan2020}; its hypotheses are a Dirichlet series with
abscissa of absolute convergence at least $1/2$, polynomial growth in vertical strips after
multiplication by a polynomial clearing the poles, and a functional equation with gamma factors in
numerator and denominator, with no Euler product. The Riemann zeta function is primitive, since
$\deg\zetaA=1$, the degree is additive, and every element of $\Sel$ other than $\one$ has degree at
least $1$.

Perelli's survey states two conjectures on the zeros of primitive functions
\cite[p.~107]{Perelli2004SurveyII}. The simple zeros conjecture (Conjecture~7.1) asserts that for a
primitive $F\in\Sel$ all but $o(T\log T)$ of the non-trivial zeros of $F$ up to height $T$ are simple.
The distinct zeros conjecture (Conjecture~7.2) asserts that for distinct primitive $F,G\in\Sel$ all
but $o(T\log T)$ of the non-trivial zeros of $F$ and $G$ are strongly distinct. On the same page
Perelli poses the problem of dealing with the strongly distinct zeros of the functions of $\Sel$
(Problem~7.2), and he records the general expectation that a non-trivial zero of multiplicity greater
than $1$ of a primitive function can occur only at $s=1/2$. He calls zeros at different points
strongly distinct and counts differences of multiplicities by sums over points
\cite[pp.~104--105 and~107]{Perelli2004SurveyII}; accordingly we count multiple zeros in two ways:
as points, and by the sum of their orders.

\subsection{Main results}

The first theorem gives a primitive function other than $\zetaA$ with multiple zeros at a set of
simple zeros of $\zeta$ whose number up to height $T$ is at least a constant times $T\log T$ for
arbitrarily large $T$, and for the same $T$ the orders of its multiple zeros at zeros of $\zeta$ up
to height $T$ add up to at least another constant times $T\log T$.

\begin{theorem}\label{thm:C}
There are an arithmetic function $P$, $m\in\N$ and a function $g\colon\C\to\C$ such that $P$ is
primitive, $P\ne\zetaA$, $g$ is entire, $\Dser Ps$ has sum $g(s)/(s-1)^m$ for every $s$ with
$\Re s>1$, and for all real $c<1/(270\pi)$ and $c'<13/(90\pi)$ there are arbitrarily large real
$T$ with both
\[
c\,T\log T\le\#\{\rho\in\C:\ \zeta(\rho)=0,\ 0<\Im\rho\le T,\ \ordN_\rho\zeta=1,\ \ordN_\rho g\ge2\}
\]
and
\[
c'\,T\log T\le\sum_{\substack{\rho\in\C:\ \zeta(\rho)=0,\ 0<\Im\rho\le T,\\ \ordN_\rho g\ge2}}\ordN_\rho g .
\]
\end{theorem}

Here $\#A$ is the number of elements of a finite set $A$. For $T\in\R$ let
$\ZZ T=\{\rho\in\C:\zeta(\rho)=0,\ 0<\Im\rho\le T\}$; it is finite (\cref{sec:zeta}), and the set on
the first inequality is a subset of it, and the sum is the finite-support sum over the points of
$\ZZ T$ at which $\ordN_\rho g\ge2$. ``For arbitrarily large $T$'' means that for every $T_1$ there is
$T\ge T_1$ with the inequalities, and $P$, $m$, $g$ are chosen before $c$ and $c'$. The orders
$\ordN_\rho g$ are the orders $\ord_\rho P$, so the set consists of the simple zeros $\rho$ of $\zeta$
with $0<\Im\rho\le T$ that are zeros of $P$ of order at least $2$. For $c\le0$ the first inequality
holds for every $T\ge1$, since $T\log T\ge0$, and for $c'\le0$ so does the second, since the sum of
the orders is non-negative.

\paragraph{The conjectures of Perelli.} Every point $\rho$ counted in \cref{thm:C} satisfies
$0<\Re\rho<1$ (\cref{sec:zeta}) and $\Im\rho>0$, is a zero of $P$ of order at least $2$ and is a
simple zero of $\zeta$; since $\zetaA$ is primitive and $P\ne\zetaA$, these points are common
non-trivial zeros of two distinct primitive functions, they are not strongly distinct, and they lie
off the point $s=1/2$. Their number with $0<\Im\rho\le T$ is not $o(T\log T)$, and neither is the sum
of the orders $\ordN_\rho g$ over the zeros $\rho$ of $\zeta$ with $0<\Im\rho\le T$ and
$\ordN_\rho g\ge2$. Hence \cref{thm:C} contradicts Conjecture~7.1 for $P$ and Conjecture~7.2 for the
pair $P,\zetaA$ when zeros are counted as points, and also when they are counted with multiplicity.

The proof of \cref{thm:C} obtains $P$ as a factor of the function $F$ of the next theorem, whose
numerator vanishes at every zero of $\zeta$ in the critical strip to at least $128$ times the order
of $\zeta$, and whose zeros in the half-plane $\Re s<0$ lie on the lattice $-\sqrt2\,\N$ instead of at
the trivial zeros of $\zeta$.

\begin{theorem}\label{thm:A}
\begin{enumerate}[label=(\alph*)]
\item There are an arithmetic function $F$, a gamma factor $G$ and a function $g\colon\C\to\C$ such
that
\begin{enumerate}[label=(\roman*)]
\item $F\in\Sel$;
\item $n_G=128$, $\lambda_j=1/\sqrt2$ and $\mu_j=0$ for every $j$, and $\omega_G=1$;
\item $F$ has the functional equation $(G,128,g)$;
\item for every $\rho\in\C$ with $\zeta(\rho)=0$ and $0<\Re\rho<1$,
\[
128\,\ordN_\rho\zeta\le\ordN_\rho g;
\]
\item for every $s\in\C$ with $\Re s<0$, $g(s)=0$ if and only if $s=-n\sqrt2$ for some $n\in\N$ with
$n>0$;
\item there is $e\colon\C\to\N$ such that for every $\rho\in\C$ with $0<\Re\rho<1$
\[
\ordN_\rho g=128\,\ordN_\rho\zeta+e(\rho),\qquad e(\rho)\le1,
\]
and $\Re\rho=1/2$ if $e(\rho)=1$, and the set of $\rho\in\C$ with $0<\Re\rho<1$ and $e(\rho)=1$ is
infinite;
\item $\ordN_{-n\sqrt2}\,g=128$ for every $n\in\N$ with $n>0$, $g(1)\ne0$ and $g(0)\ne0$.
\end{enumerate}
\item Let $g\colon\C\to\C$ satisfy (v). Then $g(-2n)\ne0$ for every $n\in\N$ with $n>0$. If $F$ is an
arithmetic function with a functional equation $(G,m,g)$, then $F\ne\zetaA*b$ for every $b\in\Sel$;
if moreover $F\in\Sel$, $n_G=128$ and $\lambda_j=1/\sqrt2$ for every $j$, then for every $h\in\N$ and
all primitive arithmetic functions $P_1,\dots,P_h$ with $P_1*\dots*P_h=F$ we have $h\le90$.
\item Let $F\in\Sel$ have a functional equation $(G,m,g)$ with $n_G=128$ and $\lambda_j=1/\sqrt2$ for
every $j$. Then $\deg F=128\sqrt2$.
\end{enumerate}
\end{theorem}

Part~(a) with (i) to (v) is the result \texttt{R0152} of batch \texttt{B0072} of \cite{clarelab2026math}. By (ii) and (iii),
$\gf G(s)=Q^s\Gamma(s/\sqrt2)^{128}$ with $Q=Q_G>0$ and $g(s)=(s-1)^{128}\Lser Fs$ for $\Re s>1$, so
(iv) says that $\ord_\rho F\ge128\ord_\rho\zeta$ at every zero $\rho$ of $\zeta$ with $0<\Re\rho<1$,
(vi) that the excess is $0$ or $1$, the excess $1$ occurring only on the line $\Re s=1/2$ and at
infinitely many points, and (vii) that the points $-n\sqrt2$ are zeros of order exactly $128$, that
$\Lser Fs$ has a pole of order exactly $128$ at $s=1$ and that $\Lser F0\ne0$.

Counting the multiple zeros of the factors of $F$ with their orders gives the next theorem, proved in
\cref{sec:factors}.

\begin{theorem}\label{thm:B}
There are an arithmetic function $P$, $m\in\N$ and a function $g\colon\C\to\C$ such that $P$ is
primitive, $P\ne\zetaA$, $g$ is entire, $\Dser Ps$ has sum $g(s)/(s-1)^m$ for every $s$ with
$\Re s>1$, and
\begin{enumerate}[label=(\roman*)]
\item for every real $c<13/(60\pi)$ and arbitrarily large real $T$
\[
c\,T\log T\le\sum_{\substack{\rho\in\C:\ \zeta(\rho)=0,\ 0<\Im\rho\le T,\\ \ordN_\rho g\ge2}}\ordN_\rho g ;
\]
\item $\deg P>2$, and $\deg P$ is irrational;
\item for every functional equation $(G',m',g')$ of $P$ and every $s\in\C$ with $\Re s<0$ and
$g'(s)=0$, there is $n\in\N$ with $n>0$ and $s=-n\sqrt2$;
\item for every functional equation $(G',m',g')$ of $P$ and every $j\in\{1,\dots,n_{G'}\}$, there are
$k,a\in\N$ with $k>0$ such that the weight $\lambda_j$ and the shift $\mu_j$ of $G'$ are
$\lambda_j=1/(k\sqrt2)$ and $\mu_j=a/k$;
\item the set of $\rho\in\C$ with $\zeta(\rho)=0$, $\Im\rho>0$ and $\ordN_\rho g\ge2$ is infinite.
\end{enumerate}
\end{theorem}

The existence of a primitive $P\ne\zetaA$, of $m\in\N$ and an entire $g$ such that $\Dser Ps$ has
sum $g(s)/(s-1)^m$ for $\Re s>1$, and of $c>0$ such that the inequality of (i) holds for arbitrarily
large real $T$, is the result \texttt{R0153} of batch \texttt{B0072}. The sum in (i)
is a finite-support sum over a subset of $\ZZ T$, all of whose points satisfy $0<\Re\rho<1$
(\cref{sec:zeta}); so it is the sum of the orders $\ord_\rho P$ at the zeros $\rho$ of $\zeta$ with
$0<\Im\rho\le T$ at which $P$ vanishes to order at least $2$. For $c\le0$ the inequality of (i)
holds for every $T\ge1$, since the sum of the orders is non-negative and $T\log T\ge0$.

\subsection{The proportion of simple zeros}

The proof of \cref{thm:C} combines \cref{thm:A} with the following lower bound for the number of
simple zeros of $\zeta$.

\begin{theorem}\label{thm:D}
For every real $\kappa<2/3$ there is $T_0\in\R$ such that for every real $T\ge T_0$
\[
\kappa\,\frac T{2\pi}\log T\le\#\{\rho\in\C:\ \zeta(\rho)=0,\ 0<\Im\rho\le T,\ \ordN_\rho\zeta=1\}.
\]
\end{theorem}

For $\kappa\le0$ the inequality holds for every $T\ge1$. \Cref{thm:D} is Montgomery's Corollary~2,
proved under the Riemann hypothesis \cite[Corollary~2, p.~182]{Montgomery1973Pair}; the proof in
\cref{sec:explicit,sec:meansquare,sec:simple} follows his argument, and the paper uses \cref{thm:D}
through its Lean proof, in which the Riemann hypothesis enters as \cref{thm:v-rh}
(\cref{sec:intro-uses}). Alp\"oge and Furman prove unconditionally that, with the Montgomery--Taylor window, at
least $0.6725\ldots$ of the zeros are simple and on the critical line
\cite[Theorem~A and p.~2]{AlpogeFurman2026}, Lamzouri gives another proof of the same constant
\cite[Theorem~1.1, p.~3]{Lamzouri2026}, Knausg\aa rd proves $0.67800919\ldots$ for simple zeros and
$0.67353820\ldots$ for simple zeros on the line \cite[Corollary~1.2; Theorem~1.3, p.~3]{Knausgard2026},
and Xu proves $0.7127406684$ for simple zeros assuming the Riemann hypothesis
\cite[Theorem~1]{Xu2026Simple}.

\subsection{Prime coefficients of functions of different degrees}\label{sec:intro-degrees}

The last theorem concerns the same class and a different question: how far the coefficients at the
primes of two functions of $\Sel$ of different degrees must differ.

\begin{theorem}\label{thm:E}
Let $a,b\in\Sel$, let $a$ have the functional equation $(G,m,g)$ and $b$ the functional equation
$(G',m',h)$, and suppose that $\dG G\ne\dG{G'}$. For real $x$ let
\[
\Mab ab(x)=\sum_{p\le x}\frac{\abs{a(p)-b(p)}}{\sqrt p},
\]
the sum over the primes $p\le x$. Suppose that for every real $\varepsilon>0$ there is $C\in\R$ with
$\Mab ab(x)\le Cx^{\varepsilon}$ for all real $x\ge1$. Then there is $C\in\R$ such that for all real
$x\ge1$
\[
\frac{\log x}{128\max(\dG G,\dG{G'})}-C\le\Mab ab(x).
\]
\end{theorem}

Here $\dG G\ge0$, $\dG{G'}\ge0$ and $\dG G\ne\dG{G'}$, so $\max(\dG G,\dG{G'})>0$, and the constant $C$
of the hypothesis may depend on $\varepsilon$. \Cref{thm:E} is the result \texttt{R0297} of batch \texttt{B0123}.

\begin{corollary}\label{cor:E-criterion}
Let $a,b$ be arithmetic functions and let $\Mab ab$ be as in \cref{thm:E}.
\begin{enumerate}[label=(\roman*)]
\item If $a,b\in\Sel$, $a$ has the functional equation $(G,m,g)$, $b$ has the functional equation
$(G',m',h)$ and $\Mab ab(x)/\log x\to0$ as $x\to\infty$ through the real numbers, then
$\dG G=\dG{G'}$.
\item Let $a,b,G,G'$ be as in (i) and $\dG G\ne\dG{G'}$. If for every real $\varepsilon>0$ there is
$C\in\R$ with $\Mab ab(x)\le Cx^{\varepsilon}$ for all real $x\ge1$, then $\Mab ab(x)\to\infty$ as
$x\to\infty$ through the real numbers.
\item Let $a,b,G,G'$ be as in (i) and $\dG G\ne\dG{G'}$. If there are $B,C\in\R$ with
$\Mab ab(x)\le C(1+\log x)^B$ for all real $x\ge1$, then for every real
$c<1/(128\max(\dG G,\dG{G'}))$ there is $X\in\R$ with $c\log x\le\Mab ab(x)$ for all real $x\ge X$.
\item Suppose that there are real numbers $\delta>0$ and $C$ such that for every real $x\ge1$ the
number of primes $p\le x$ with $a(p)\ne b(p)$ is at most $Cx^{1/2-\delta}$. If $a$ and $b$ satisfy
the Ramanujan bound, then there is $B\in\R$ with $\Mab ab(x)\le B$ for all real $x$.
\item If $a,b,G,G'$ are as in (i) and $a,b$ satisfy the hypothesis on the primes of (iv), then
$\dG G=\dG{G'}$.
\end{enumerate}
\end{corollary}

Here $(1+\log x)^B$ is the real power of the number $1+\log x\ge1$. Soundararajan proves that two
elements of $\Sel$ have the same degree if their coefficients agree at all primes outside a set $E$
with $\#\{p\in E:p\le x\}\ll x^{1/2-\delta}$ for some fixed $\delta>0$, and that they are equal under
an additional condition on their coefficients at the squares of the primes
\cite[Theorem, p.~2]{Soundararajan2004Strong}; \cref{cor:E-criterion}(v) is the first
of these, with the bound $Cx^{1/2-\delta}$ for all $x\ge1$. \Cref{cor:E-criterion}(i)
requires of the coefficients at the primes only that $\Mab ab(x)/\log x\to0$.

Two works state that two elements of $\Sel$ are equal under hypotheses on the
differences of their coefficients at the primes. Shaibat, in version~1 of 16 December 2026, states
that $F=G$ for $F,G\in\Sel$ if $\sum_{J\le j\le CJ}L_j^2\to0$ as $J\to\infty$ for every fixed $C>1$,
where $L_j$ is the sum of $\abs{a_F(p)-a_G(p)}/\sqrt p$ over the primes $e^j\le p<e^{j+1}$
\cite[Theorem~1, p.~2]{Shaibat2026FirstPrime}; his Lemmas~3 and~4 and equations (4) to (7) set up
the boundary phase of the logarithm of $F/G$, its constancy modulo $\pi$ together with the gamma
phase, a bound for its variation, and its approximation in mean by a smoothed sum over prime powers
\cite[Sections~2 and~3, pp.~2--4]{Shaibat2026FirstPrime}. Dominik M.~B., in version~2.0 of 14 December 2026,
states that $F=G$ if $\sum_p\abs{a_F(p)-a_G(p)}/\sqrt p<\infty$, or if
$\sum_{p\le x}\abs{a_F(p)-a_G(p)}=o(\sqrt{x/\log x})$, or if for some fixed $1<q\le2$ and every
$\varepsilon>0$ the bound $\sum_{p\le x}\abs{a_F(p)-a_G(p)}^q\ll x^{1-q/2+\varepsilon}$ holds
\cite[Theorem~1, p.~1]{DominikMB2026Integer}, and he uses smoothing and mean-square arguments for
the integer-valued signed zero counts of $F/G$ \cite[Sections~3 to~5, pp.~2--6]{DominikMB2026Integer}. In the
proof of \cref{thm:E} we retain the first powers through a fixed logarithmic bandwidth, estimate the
higher powers separately and use the curvature $(\dG G-\dG{G'})/(2t)$ of the gamma phase, under the
growth condition of \cref{thm:E}.

\subsection{What the proofs use}\label{sec:intro-uses}

The batches that contain the Lean proofs of \cref{thm:A,thm:B,thm:C,thm:D} ship three Lean
libraries of other authors, whose origin the notice files of the batches record: the libraries SelbergDefinitions and
SelbergOrthogonality of the formalisation \cite{FireflySentinelSelbergLean} of the work of Gu and
Iskander \cite{GuIskander2026Selberg}, at commit \texttt{0a819232}; the library abc-lean
\cite{AlpogeSernauAbcLean}, at commit \texttt{6b1a33c1}; and an adapted part of the project Prime
Number Theorem and More \cite{PNTplus}, at commit \texttt{127b50e3}, in the adaptation carried by
\cite{FireflySentinelSelbergLean}. \Cref{sec:libraries} prints the statements of these libraries
that the proofs of this paper cite, with their declarations; they are credited to these libraries
and to the works they formalise. Besides standard facts on the Selberg class (\cref{sec:selberg})
and classical inputs on the degree, the factorisation into primitive functions and the number of
zeros (\cref{thm:v-gap-one}), the construction of \cref{thm:A} rests on the reflection statement of
\cite{FireflySentinelSelbergLean}, a formal version and extension of the reflection construction of
Gu and Iskander \cite[Proposition~10.1, p.~32, and Section~11.2, p.~37]{GuIskander2026Selberg},
specialised in \cref{prop:aux-exists} in the manner of their construction (114)
\cite[p.~45]{GuIskander2026Selberg}. \Cref{thm:v-rh} is the Riemann hypothesis, the declaration
\texttt{Theorems.riemannHypothesis} of \cite{AlpogeSernauAbcLean}. In the proofs of
\cref{thm:A,thm:B} it enters only in the proof of the kernel used in \cref{prop:aux-exists}, the
declaration \texttt{Selberg.Reflection.kernel\_zeta}, and there at two places: through the
non-vanishing of the entire continuation of $(u-1)\zeta(u)$, with value $1$ at $u=1$, on
$\Re u>1/2$, and through the bound $\abs{\zeta'(s)/\zeta(s)}\le C\log\abs{\Im s}$ for
$\sigma_1\le\Re s\le2$ and $\abs{\Im s}\ge3$, with $C$ depending on $\sigma_1>1/2$; the remaining
ranges are treated by compactness and absolute convergence. In the proof of \cref{thm:D}, and hence
of \cref{thm:C}, it enters in addition in the explicit formula and the mean square
(\cref{thm:explicit-formula,thm:mean-square}), for the zeros of $\zeta$ in $0<\Re s<1$ and in the
bound for the error term of the prime number theorem; the other inputs of that proof are classical
estimates for $\zeta'/\zeta$ and for the zeros of $\zeta$, a mean value theorem for Dirichlet
polynomials (\cref{thm:v-mean-value}) and the residue theorem on rectangles.

Batch \texttt{B0123}, which contains the Lean proof of \cref{thm:E}, ships the libraries
SelbergDefinitions and SelbergOrthogonality of \cite{FireflySentinelSelbergLean} and the adapted part
of \cite{PNTplus}, at the commits named above, and unchanged copies of the files of batch
\texttt{B0072} that define the Selberg class; it does not ship \cite{AlpogeSernauAbcLean}. The proof
of \cref{thm:E} uses the statements of \cref{sec:libraries-degrees}, the facts on membership and on
$\GR$ and $\psi$ of \cref{sec:selberg}, \cref{thm:v-gap-one}(iv) and \cref{thm:v-mean-value}, and
none of \cref{thm:A,thm:B,thm:C,thm:D}; in particular \cref{thm:v-rh} does not enter it.

\subsection{Comparison with earlier work}

The nearest earlier construction is that of Gu and Iskander. Their Theorem~14.2 states that neither
$\Sel$ nor the submonoid of functions in $\Sel$ satisfying the Riemann hypothesis has a prime element
\cite[Theorem~14.2, p.~46]{GuIskander2026Selberg}, and \cite{FireflySentinelSelbergLean} contains a
Lean proof of the core of its argument, the declaration \texttt{Selberg.noprime\_core}. Its proof
takes two successive poles $z'$, $z$ with $\Re z<\Re z'<0$ of one factor $\Gamma(\lambda s+\mu)$ of
the gamma factor of a function $P\ne1$ in $\Sel$, and constructs an Euler product $E$ that has just
one pole, simple at $z$, and a function $H\in\Sel$ that vanishes at $z$ but not at $z'$, such that
$PE\in\Sel$ and $HE\in\Sel$, with an auxiliary factor of degree $5$ ($D=5/2$ in their (114)); the construction applies to every
$P\ne1$ in $\Sel$ \cite[proof of Theorem~14.2, p.~46]{GuIskander2026Selberg}. Their Theorem~14.3 gives, for the $L$-functions $L_3$ and
$L_4$ of the primitive odd quadratic characters of conductors $3$ and $4$, entire functions
$U_3,U_4\in\Sel$ of degree $6$ with $U_3L_4=U_4L_3$, $L_3\nmid U_3$ and $L_4\nmid U_4$ in $\Sel$
\cite[Theorem~14.3 and its proof, p.~46]{GuIskander2026Selberg}. Their Theorem~14.1 gives entire
functions in $\Sel$ of every real degree $d>4$ \cite[Theorem~14.1, p.~45]{GuIskander2026Selberg},
and their Theorem~15.4 gives primitive entire functions in $\Sel$ of every real degree $d>3$
\cite[Theorem~15.4, p.~48]{GuIskander2026Selberg}; in the proof of their Theorem~1.4 the two
primitive functions contain a common Artin factor $M_\chi$ \cite[Section~11.2, p.~37,
equation~(98)]{GuIskander2026Selberg}. The degree $128\sqrt2$ of the function $F$ of
\cref{thm:A} is not an integer, so $F$ contradicts the degree conjecture
\cite[Conjecture~6.3, p.~91]{Perelli2004SurveyII}; non-integral degrees are known from
\cite{GuIskander2026Selberg}. Kaczorowski and Perelli recall the strong $\lambda$-conjecture, that
every function of the extended Selberg class has a functional equation in which all weights
$\lambda_j$ equal $1/2$ \cite[p.~340]{KaczorowskiPerelli2017Weak}; by
\cref{prop:factor-degree}(vi), $F$ has no such functional equation.

In \cref{thm:A} the zeros of high order are those of $\zeta$ itself, and the whole negative divisor
of $\zeta^{128}$ is replaced: the zeros of the numerator in $\Re s<0$ are exactly the points
$-n\sqrt2$, $n\ge1$, and the gamma factor is $Q^s\Gamma(s/\sqrt2)^{128}$ with root number $1$. The
vanishing at the zeros of $\zeta$ is built into the construction: $F=\zetaA^{128}*\cmult t$ for a
function $t$ on the primes with $\abs{t(p)}\le1$ (\cref{prop:aux-exists,prop:construction-selberg}).
The content of \cref{thm:A} is that $F$ belongs to $\Sel$ with this gamma factor, and the position of
its zeros in $\Re s<0$ is what controls the factors of $F$ (\cref{prop:factor-degree}) and what the
proofs of \cref{thm:B,thm:C} need.

Henriksson states in Theorem~1 that for every even $d\ge18$, given for each of two signs a finite
set of points in $0<\Re s<1$ with a positive integer at each point, completed under conjugation and
$s\mapsto1-s$ with equal integers on each orbit and an even integer at $1/2$ if it is included, for
every sufficiently large integer $L$ there are two primitive entire functions $F_+,F_-$ in $\Sel$,
with independently assigned data, real coefficients and precisely the assigned orders at these
points \cite[Theorem~1, p.~1]{Henriksson2026Prescribed}. His theorem concerns multiple zeros at
finitely many prescribed points; in \cref{thm:B,thm:C} the
multiple zeros of $P$ lie at infinitely many zeros of $\zeta$.

\subsection{Outline of the proofs}

The construction replaces the gamma factor $\GR^{128}$ of $\zeta^{128}$ by
$\Gamma(s/\sqrt2)^{128}$. The quotient $\RQ Q(s)=Q^s\bigl(\Gamma(\lz s)/\GR(s)\bigr)^{128}$ with
$\lz=1/\sqrt2$ is holomorphic and non-zero on $\Re s>0$, satisfies $\cj{\RQ Q(\cj s)}=\RQ Q(s)$, and
there is a real number $C\ge0$ such that for every integer $L\ge1$ and every $s$ with $\Re s\ge1/4$
\[
\ReLD{\RQ L}{s}\ge\log(L+\abs{\Im s})+15\log(2+\abs{\Im s})-C
\]
(\cref{prop:ratio-lower}(iii)), because $128\lz-64\ge128\cdot\frac58-64=16$. This is what the
reflection statement of \cite{FireflySentinelSelbergLean} asks of a prescribed gamma function, and it
gives an integer $L\ge1$, real numbers $t(p)$ with $\abs{t(p)}\le1$ and an entire function $\Lambda$
of finite order with $\Lambda(s)=\RQ L(s)\Dser{\cmult t}s$ for $\Re s>1$, $\Lambda(1-s)=\Lambda(s)$ and
$\Lambda(\cj s)=\cj{\Lambda(s)}$ (\cref{prop:aux-exists}). The function $F=\zetaA^{128}*\cmult t$
then has the gamma factor $\RQ L\GR^{128}=L^s\Gamma(s/\sqrt2)^{128}$
(\cref{prop:construction-selberg}); on $\Re s>0$ its numerator is $\zeta(s)^{128}$ times a function
holomorphic there, which gives (iv) (\cref{prop:construction-orders}), and in $\Re s<0$ it vanishes
exactly where some $\lambda_js+\mu_j$ is a non-positive integer (\cref{lem:left-zeros}), which gives
(v).

Let $b\ne\one$ be a factor of $F$ in $\Sel$. A zero of a numerator of $b$ in $\Re s<0$ is a zero of
the numerator of $F$, hence lies in $-\sqrt2\,\N$; two consecutive poles of a factor
$\Gamma(\lambda s+\mu)$ of a gamma factor of $b$ differ by $1/\lambda$, so $\lambda=1/(k\sqrt2)$ with
an integer $k\ge1$. Hence $\deg b\in\sqrt2\,\Q$ is irrational, and with the gaps of
\cref{thm:v-gap-one} it is greater than $2$; since $\deg F=128\sqrt2$ and $2h<128\sqrt2<182$, every
factorisation $F=P_1*\dots*P_h$ into primitive functions has $h\le90$ (\cref{prop:factor-degree}). At
a zero $\rho$ of $\zeta$ with $\Im\rho>0$ the orders of the factors add up to at least
$128\ord_\rho\zeta$, while the factors with order at most $1$ contribute at most $h-1\le89$, so the
factors with a multiple zero at $\rho$ carry total order at least $39\ord_\rho\zeta$
(\cref{lem:sum-order}). Summing over the zeros of $\zeta$ up to height $T$
(\cref{prop:zero-count-sharp}) and a pigeonhole argument over the $h$ factors give one factor $P$ and
every $c<\frac{39}{2\pi}\cdot\frac1{90}=\frac{13}{60\pi}$ in \cref{thm:B}; $P\ne\zetaA$, since
$\deg P>2$. For \cref{thm:C}, at every simple zero of $\zeta$ with positive imaginary part the
weights $\min(1,m_i/39)$ of the factors with order $m_i\ge2$ add up to at least $1$, and the same
pigeonhole argument with \cref{thm:D} gives the constants
$\frac23\cdot\frac1{2\pi}\cdot\frac1{90}=\frac1{270\pi}$ and $39\cdot\frac1{270\pi}=\frac{13}{90\pi}$.
For \cref{thm:D}, an
explicit formula for a sum over the zeros of $\zeta$ (\cref{thm:explicit-formula}) and a mean square
of that sum averaged over $x=T^\alpha$ (\cref{thm:mean-square}) bound
$\sum_{\rho\in\ZZ T}(\ordN_\rho\zeta)^2$ from above (\cref{lem:square-sum}), and the inequality
$2m-m^2\le1$ for $m=1$ and $2m-m^2\le0$ for every other integer $m$ turns this bound into a lower
bound for the number of simple zeros.

For \cref{thm:E} let $\dG{G'}<\dG G$ and assume the growth hypothesis. With the Ramanujan bound it
makes the Euler logarithm $\ell$ of the quotient, the difference of the logarithms of the Euler
products of $a$ and $b$, a convergent series on $\Re s>\frac12$, and $g(s)(s-1)^{m'}=e^{\ell(s)}h(s)(s-1)^m$
there (\cref{lem:deg-discrepancy,lem:deg-euler-log,prop:deg-log-quotient}). On the critical line the
two functional equations make the sum of the boundary phase $u$ of $\ell$ and the difference
$v=\phase G-\phase{G'}$ of the phases of the gamma factors constant modulo $\pi$ off the zeros, and the
jumps of $u$ at the zeros on the line are counted with the Riemann--von Mangoldt formula in windows
(\cref{prop:deg-phase}); moreover $v''(t)=\Delta/(2t)+O(t^{-2})$ with $\Delta=\dG G-\dG{G'}>0$
(\cref{lem:deg-gamma-phase}). Smoothing $u$ at the scale $1/R$, with $R=32\dG G\log T$, by a kernel
whose Fourier transform has compact support replaces $u$ on $[T,2T]$ in mean by a finite sum over the
prime powers below $e^R$ (\cref{prop:deg-smoothing}). We retain every first power and discard the
terms with $k\ge1$ and $p^{k+1}>N$, at a cost arbitrarily small compared with $T$ in $L^1[T,2T]$
(\cref{prop:deg-truncation}); let $\mathrm{Head}$ be the remaining sum and $S_R=\Im\mathrm{Head}$.
Then $\abs{\int_T^{2T}\ex{2(S_R+v)}}$ is at least a constant times $T$, while the second-derivative
test (\cref{lem:deg-vdc}) bounds it by $12\sqrt{T/\Delta}\,e^{2(\Mab ab(e^R)+C_N)}$. This gives
$\Mab ab(T^{32\dG G})\ge\frac14\log T-O(1)$ (\cref{prop:deg-engine}), and
$\frac14\cdot\frac1{32}=\frac1{128}$.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batches \href{https://github.com/clareLab/math/tree/\rev/batches/B0072}{\texttt{B0072}} (repository
commit \href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}),
\href{https://github.com/clareLab/math/tree/\revS/batches/B0095}{\texttt{B0095}} (repository commit
\href{https://github.com/clareLab/math/tree/\revS}{\texttt{\StrLeft{\revS}{8}}}) and
\href{https://github.com/clareLab/math/tree/\revD/batches/B0123}{\texttt{B0123}} (repository commit
\href{https://github.com/clareLab/math/tree/\revD}{\texttt{\StrLeft{\revD}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, together with the libraries that these batches
ship, and in the Lake projects
\href{https://github.com/yifen9/math/tree/main/papers/P0022/lean}{\texttt{papers/P0022/lean}},
\href{https://github.com/yifen9/math/tree/main/papers/P0022/lean-simple}{\texttt{papers/P0022/lean-simple}}
and
\href{https://github.com/yifen9/math/tree/main/papers/P0022/lean-degrees}{\texttt{papers/P0022/lean-degrees}}
of \cite{li2026math}. \Cref{thm:C} is stated by the declaration \texttt{cor\_C\_both} of
\texttt{papers/P0022/lean-simple}, which contains the result \texttt{R0223} of batch \texttt{B0095}.
\Cref{thm:A} is stated by the declarations \texttt{cor\_A}, \texttt{cor\_exact\_orders} and the
further declarations of its row in \texttt{papers/P0022/lean}, which contain the result
\texttt{R0152} of batch \texttt{B0072}. \Cref{thm:B} is stated by the declaration
\texttt{cor\_B\_one} of \texttt{papers/P0022/lean-simple}, which contains the result \texttt{R0153}
of batch \texttt{B0072}. \Cref{thm:D} is the declaration \texttt{proportion\_of\_simple\_zeta\_zeros} of
batch \texttt{B0095}, and \cref{thm:E} is the result \texttt{R0297} of batch \texttt{B0123}.
\Cref{app:lean} lists the declarations of every numbered statement.

\section{Notation and definitions}\label{sec:defs}

This section fixes the conventions and the notation of the paper and defines the Selberg class, the
degree of a gamma factor and primitivity.

\subsection{Conventions}

We write $\N=\{0,1,2,\dots\}$, and $p$ always denotes a prime. Logarithms are natural. For $x>0$
and $s\in\C$ we put $x^s=e^{s\log x}$. The complex conjugate of $z\in\C$ is $\cj z$. Series are
absolutely convergent sums. A sum over a set of points, such as $\sum_{\rho\in A}f(\rho)$, is the
finite-support sum, used only where the set of points with non-zero terms is shown to be finite,
unless it is explicitly designated an absolutely summable family. Where a formula defines a total function, logarithms,
quotients and the special functions below at their poles are taken as in Mathlib; these conventions
are listed in the preamble of \cref{app:lean}. A property holds for all sufficiently large real $t$ if
there is $t_0$ such that it holds for all $t\ge t_0$.

An \emph{arithmetic function} is a map $a\colon\N\to\C$ with $a(0)=0$. The Dirichlet convolution
$(a*b)(n)=\sum_{de=n}a(d)\,b(e)$ $(n\ge1)$ makes the arithmetic functions a commutative ring with
identity $\one$, where $\one(1)=1$ and $\one(n)=0$ for $n\ne1$; $a^k$ is the $k$-th power in this
ring, and $\zetaA(n)=1$ for $n\ge1$. An arithmetic function $a$ is \emph{multiplicative} if $a(1)=1$
and $a(mn)=a(m)a(n)$ for coprime $m,n$. For an arithmetic function $a$ and $s\in\C$ write $\Dser as$
for the value of the Dirichlet series $\sum_{n\ge1}a(n)n^{-s}$, with value zero if it is not
absolutely convergent; $\Dser as$ \emph{has sum} $v$ if the series converges absolutely with sum $v$.
Statements that a series has sum $v$ always refer to $\Dser as$.

$\Gamma$ is Euler's gamma function, $\psi=\Gamma'/\Gamma$, and $\GR(s)=\pi^{-s/2}\Gamma(s/2)$. The
Riemann zeta function is $\zeta$, $\Lz$ is the completed zeta function, so that
$\zeta(s)=\Lz(s)/\GR(s)$ for $s\ne0$, and $\Lzero(s)=\Lz(s)+1/s+1/(1-s)$.

For $f\colon\C\to\C$ analytic at $z$, the order $\ord_zf\in\N\cup\{\infty\}$ is the order of
vanishing of $f$ at $z$, equal to $\infty$ if $f$ vanishes on a neighbourhood of $z$, and
$\ordN_zf$ is $\ord_zf$ if this is finite and $0$ otherwise.

\subsection{The Selberg class}

\begin{definition}\label{def:selberg}
A function $g\colon\C\to\C$ has \emph{finite order} if there are $C\in\R$ and $d\in\N$ with
$\abs{g(s)}\le\exp\bigl(C(1+\abs s)^d\bigr)$ for all $s\in\C$. A \emph{gamma factor} $G$ consists of
$Q>0$, $n=n_G\in\N$, $\lambda_1,\dots,\lambda_{n_G}>0$, $\mu_1,\dots,\mu_{n_G}\in\C$ with
$\Re\mu_j\ge0$ for every $j$, and the \emph{root number} $\omega=\omega_G\in\C$ with $\abs\omega=1$;
its function and its \emph{degree} are
\[
\gf G(s)=Q^s\prod_{j=1}^{n_G}\Gamma(\lambda_js+\mu_j)\quad(s\in\C),\qquad
\dG G=2\sum_{j=1}^{n_G}\lambda_j.
\]
Let $a$ be an arithmetic function.
\begin{enumerate}[label=(\alph*)]
\item For a gamma factor $G$, $m\in\N$ and $g\colon\C\to\C$, $a$ has the \emph{functional equation
$(G,m,g)$} if $g$ is entire and of finite order, $\Dser as$ has sum $g(s)/(s-1)^m$ for every $s$ with
$\Re s>1$, and for every $s$ with $0<\Re s<1$, with $w=1-\cj s$,
\[
\gf G(s)\,\frac{g(s)}{(s-1)^m}=\omega_G\,\cj{\Bigl(\gf G(w)\,\frac{g(w)}{(w-1)^m}\Bigr)}.
\]
\item $a$ satisfies the \emph{Ramanujan bound} if for every $\varepsilon>0$ there is $C\in\R$ with
$\abs{a(n)}\le Cn^\varepsilon$ for all $n\in\N$.
\item $a$ has an \emph{Euler product} if there are $\theta<1/2$, $C\in\R$ and
$b\colon\N\times\N\to\C$ with $\abs{b(p,j)}\le C\,p^{j\theta}$ for all primes $p$ and all $j\ge1$
such that for every $s$ with $\Re s>1$ the family $\bigl(b(p,k+1)(p^{-s})^{k+1}\bigr)$, indexed by
the pairs $(p,k)$ of a prime $p$ and $k\in\N$, is summable and
\[
\Dser as=\exp\Bigl(\sum_{(p,k)}b(p,k+1)\,(p^{-s})^{k+1}\Bigr).
\]
\item The \emph{Selberg class} $\Sel$ is the set of arithmetic functions $a$ with $a(1)=1$ that
satisfy the Ramanujan bound, have an Euler product and have some functional equation $(G,m,g)$.
\item $a$ is \emph{primitive} if $a\in\Sel$, $a\ne\one$, and for all $b,c\in\Sel$ with $a=b*c$ one
has $b=\one$ or $c=\one$.
\end{enumerate}
\end{definition}

For $a\in\Sel$ write $\Lser as$ for the meromorphic continuation of $\Dser as$: if $a$ has a
functional equation $(G,m,g)$, then $\Lser as=g(s)/(s-1)^m$ for $s\ne1$. The two agree on $\Re s>1$
by (a). We call $g$ a \emph{numerator} of $a$, and $\dG G$ the degree $\deg a$ of $a$. By the facts
of \cref{sec:selberg} neither $\Lser as$ for $s\ne1$ nor $\deg a$ depends on the choice of $(G,m,g)$.

\section{General facts on the Selberg class}\label{sec:selberg}

This section collects the general facts on the class $\Sel$ that the later sections use. They are
stated with the strict forms of the notions of \cref{def:selberg}, the classes $\SelS$ and $\Mem$, the
degree $\deg$ and the growth degree, all defined in \cref{app:lean}; by the dictionary stated there,
the strict notions agree with those of \cref{def:selberg}, $\SelS=\Sel$ and $\Sel\subseteq\Mem$, so an
element of $\Sel$ satisfies every requirement of membership in $\SelS$ or $\Mem$ below. Except for
\cref{lem:left-zeros}, which determines the zeros of a numerator in the half-plane $\Re s<0$, they
are the following standard facts, cited as the facts of \cref{sec:selberg}; those on $\SelS$, $\Mem$,
the reflection formula, the functional equation of a product, the functions $\cmult c$, the growth
degree, growth and the gamma function are
declarations of the libraries SelbergDefinitions and SelbergOrthogonality of
\cite{FireflySentinelSelbergLean}.

Numerators. Let $a$ be an arithmetic function, $m,n\in\N$ and $g_1,g_2\colon\C\to\C$ entire such that
for every $s$ with $\Re s>1$, $\Dser as$ has sum $g_1(s)/(s-1)^m$ and has sum $g_2(s)/(s-1)^n$. Then
$g_1(z)(z-1)^n=g_2(z)(z-1)^m$ for every $z\in\C$, and $\ord_zg_1=\ord_zg_2$ for every $z\ne1$. If
$a\in\Sel$ has the functional equation $(G,m,g)$, then $g(s)/(s-1)^m\ne0$ for every $s$ with
$\Re s>1$. If $a\in\Sel$, $m\in\N$ and $g\colon\C\to\C$ is entire such that $\Dser as$ has sum
$g(s)/(s-1)^m$ for every $s$ with $\Re s>1$, then $\ord_zg<\infty$ for every $z\in\C$. For every
$s\in\C$, $\Dser{\one}s$ has sum $1$.

Products. Let $\iota$ be a set, $I\subseteq\iota$ a finite subset, and let $P_i$ be arithmetic
functions with functional equations $(G_i,m_i,g_i)$ for $i\in I$. Let $f\colon\C\to\C$ be entire and
$k\in\N$, and suppose that $\Dser{\prod_{i\in I}P_i}z$ has sum $f(z)/(z-1)^k$ for every $z$ with
$\Re z>1$, the product being taken in the ring of arithmetic functions. Then for every $z\ne1$,
$\ord_zf=\sum_{i\in I}\ord_zg_i$ in $\N\cup\{\infty\}$, and $f(z)=0$ if $g_i(z)=0$ for some $i\in I$.
If an arithmetic function $a$ has the functional equation $(A,m_1,g_1)$ and an arithmetic function $b$
has the functional equation $(B,m_2,g_2)$, both in the strict sense, then $a*b$ has the functional
equation $(A\join B,m_1+m_2,g_1g_2)$ in the strict sense, where $(g_1g_2)(z)=g_1(z)g_2(z)$.

Membership. Let $a$ and $b$ be arithmetic functions. Then $a\in\Mem$ if and only if $a\in\SelS$, and
$a$ is primitive in $\Mem$ if and only if $a$ is primitive in $\SelS$. We have $\one\in\SelS$; if
$a,b\in\SelS$, then $a*b\in\SelS$; and $\prod_{i\in J}f_i\in\SelS$ for every finite subset $J$ of a
set $\iota$ and every family $(f_i)_{i\in\iota}$ of elements of $\SelS$. If $a$ and $b$ satisfy the
Ramanujan bound, then so does $a*b$. If $a$ and $b$ have Euler products in the strict sense and
$\Dser{a*b}s=\Dser as\,\Dser bs$ for every $s$ with $\Re s>1$, then $a*b$ has an Euler product in the
strict sense.

Degree. If $a\in\Sel$ has the functional equation $(G,m,g)$, then $\deg a=\dG G$; $\deg\one=0$; and
if $\iota$ is a set, $I\subseteq\iota$ a finite subset and $(P_i)_{i\in\iota}$ a family of arithmetic
functions with $P_i\in\Sel$ for every $i\in\iota$, then $\deg\prod_{i\in I}P_i=\sum_{i\in I}\deg P_i$.
More generally, if $a$ has growth degree $d$, then $\deg a=d$; if $a$ has the functional equation
$(A,m,g)$ in the strict sense and $a(1)=1$, then $a$ has growth degree $\dG A$; if $a,b\in\Mem$, then
$\deg(a*b)=\deg a+\deg b$; and $\one$ has the functional equation $(\Aunit,0,z\mapsto1)$ in the strict
sense.

Reflection. Let $a$ have the functional equation $(A,m,g)$ in the strict sense, where $A$ has the
data $Q_A$, $n_A$, $\lambda_j$, $\mu_j$, $\omega_A$, and let $s\in\C$ with $\Re s<0$ and $w=1-\cj s$.
Then
\[
\frac{g(s)}{(s-1)^m}=\omega_A\,\cj{\Bigl(\gf A(w)\,\frac{g(w)}{(w-1)^m}\Bigr)}\;
Q_A^{-s}\prod_{j=1}^{n_A}\Gamma(\lambda_js+\mu_j)^{-1},
\]
and $g(s)=0$ if $\lambda_js+\mu_j=-k$ for some $j\in\{1,\dots,n_A\}$ and some $k\in\N$.

Multiplicative functions. Let $c\colon\N\to\C$, and let $\cmult c$ be the arithmetic function with
$\cmult c(0)=0$ and $\cmult c(n)=\prod_{p\mid n}c(p)^{v_p(n)}$ for $n\ge1$, where $v_p(n)$ is the
exponent of the prime $p$ in $n$. Then $\cmult c(1)=1$, and $\cmult c$ is multiplicative. If
$\abs{c(p)}\le1$ for every prime $p$, then $\abs{\cmult c(n)}\le1$ for every $n\in\N$, $\cmult c$
satisfies the Ramanujan bound and has a local Euler product, and for every $s$ with $\Re s>1$
\[
\Dser{\cmult c}s=\exp\Bigl(\sum_{p}\sum_{k\in\N}\frac{c(p)^{k+1}\,p^{-(k+1)s}}{k+1}\Bigr),
\]
the outer sum running over the primes. A multiplicative arithmetic function that satisfies the
Ramanujan bound and has a local Euler product has an Euler product in the strict sense.

Growth. A function of quadratic growth has finite order in the strict sense. If
$f,g\colon\C\to\C$ have quadratic growth, then so have $z\mapsto f(z)g(z)$, $z\mapsto f(z)+g(z)$ and
$z\mapsto f(\alpha z+\beta)$ for all $\alpha,\beta\in\C$; every constant function, the function
$z\mapsto x^{cz}$ for every real $x>0$ and every $c\in\C$, and $z\mapsto\Gamma(z)^{-1}$ have quadratic
growth. If $f,g\colon\C\to\C$ have finite order in the strict sense, then so has $z\mapsto f(z)g(z)$.
For real $q>0$ the function $z\mapsto q^{-z}$ is entire and has finite order in the strict sense. For
$\alpha,\beta\in\C$ the function $z\mapsto\Gamma(\alpha z+\beta)^{-1}$ is entire. If
$f\colon\R\to\R$ is continuous on $(0,\infty)$ and $f(x)=O(e^{-bx})$ as $x\to\infty$ for some $b>0$,
then $t\mapsto f(t)$, as a function $\R\to\C$, decays exponentially. If $k>0$ and $f,g\colon\R\to\C$
decay exponentially and satisfy $\abs{f(1/t)}=t^k\abs{g(t)}$ for every $t>0$, then the Mellin
transform $s\mapsto\int_0^\infty t^{s-1}f(t)\,dt$ of $f$ has quadratic growth, the integral being $0$
where the integrand is not integrable on $(0,\infty)$.

The gamma function. Put $\Bpsi=\sum_{n\in\N}(1/8+n)^{-2}$; then $\Bpsi\ge0$. If $z\in\C$ and
$x_0\in\R$ satisfy $0<x_0\le\Re z$, then $\abs{\Re\psi(z)-\log\abs z}\le\sum_{n\in\N}(x_0+n)^{-2}$. If
$\Re w\ge1/8$, then $\log\abs w-\Bpsi\le\Re\psi(w)$. If $x_1\in\R$ and $w\in\C$ satisfy
$0<x_1\le\Re w$, then $\log\bigl((x_1+\abs{\Im w})/2\bigr)\le\log\abs w$. If $\Re w>0$, then $w\ne-m$
for every $m\in\N$. If $c\ge0$ is real and $\Re s>0$, then $z\mapsto\GR(z+c)$ is differentiable at
$s$, $\GR(s+c)\ne0$, and
\[
\frac{\frac{d}{dz}\GR(z+c)\big|_{z=s}}{\GR(s+c)}=-\frac{\log\pi}2+\frac12\,\psi\Bigl(\frac{s+c}2\Bigr).
\]
If $c\in\R$ and $w\in\C$ satisfy $0<c\le\Re w$, then $\abs{\Gamma(w)}\le(2/c)\exp\bigl(2\abs w^2\bigr)$.

\begin{lemma}\label{lem:left-zeros}
Let $a\in\Sel$ have the functional equation $(G,m,g)$, where $G$ has the data $Q$, $n_G$,
$\lambda_j$, $\mu_j$, $\omega$, and let $s\in\C$ with $\Re s<0$. Then $g(s)=0$ if and only if there
are $j\in\{1,\dots,n_G\}$ and $n\in\N$ with $\lambda_js+\mu_j=-n$. Moreover $\ordN_sg$ is the number
of $j\in\{1,\dots,n_G\}$ for which there is $n\in\N$ with $\lambda_js+\mu_j=-n$.
\end{lemma}

\begin{proof}
By the dictionary of \cref{app:lean}, $a$ has the functional equation $(G,m,g)$ in
the strict sense, and the reflection formula above gives, with $w=1-\cj s$,
\[
\frac{g(s)}{(s-1)^m}=\omega\,\cj{\Bigl(\gf G(w)\,\frac{g(w)}{(w-1)^m}\Bigr)}\;
Q^{-s}\prod_{j=1}^{n_G}\Gamma(\lambda_js+\mu_j)^{-1}.
\tag{$\ast$}
\]
Since $\Re s<0<1$, $s\ne1$, so $(s-1)^m\ne0$. We have $\Re w=1-\Re s>1$, so
$g(w)/(w-1)^m\ne0$ by the facts on numerators above. For every $j$,
$\Re(\lambda_jw+\mu_j)=\lambda_j\Re w+\Re\mu_j>0$ because $\lambda_j>0$ and $\Re\mu_j\ge0$, so
$\Gamma(\lambda_jw+\mu_j)\ne0$; with $Q^w\ne0$ this gives $\gf G(w)\ne0$. Finally $\omega\ne0$
because $\abs\omega=1$, and $Q^{-s}\ne0$. Thus the factor
$\omega\,\cj{(\gf G(w)g(w)/(w-1)^m)}$ of $(\ast)$ is non-zero.

If $g(s)=0$, the left-hand side of $(\ast)$ is $0$, hence
$Q^{-s}\prod_j\Gamma(\lambda_js+\mu_j)^{-1}=0$, hence $\Gamma(\lambda_js+\mu_j)^{-1}=0$ for some $j$.
With the conventions of \cref{app:lean} ($\Gamma$ takes the value $0$ at its poles and $0^{-1}=0$),
this means $\Gamma(\lambda_js+\mu_j)=0$, which holds exactly when $\lambda_js+\mu_j=-n$ for some
$n\in\N$. Conversely, if $\lambda_js+\mu_j=-n$, then $\Gamma(-n)^{-1}=0$, so the right-hand side of
$(\ast)$ is $0$, and $g(s)=0$ because $(s-1)^m\ne0$.

For the orders, $(\ast)$ holds at every point $z$ with $\Re z<0$, and the factor
$z\mapsto(z-1)^m\,\omega\,\cj{\bigl(\gf G(1-\cj z)g(1-\cj z)/(-\cj z)^m\bigr)}\,Q^{-z}$ is analytic and
non-zero at $s$ by the argument above. Hence $\ord_sg=\sum_j\ord_s\Gamma(\lambda_jz+\mu_j)^{-1}$. For
$w\ne0$, the gamma recurrence gives $\Gamma(w)^{-1}=w\,\Gamma(w+1)^{-1}$. At $w=0$ both sides are
zero. Iteration gives $\Gamma(w)^{-1}=w(w+1)\cdots(w+k)\,\Gamma(w+k+1)^{-1}$ for every $k\in\N$ and
every $w\in\C$; at $w=-k$ the last factor is $\Gamma(1)^{-1}=1$, so $\Gamma^{-1}$ has a simple zero
at every non-positive integer. Since
$\lambda_j\ne0$, the term of index $j$ is $1$ if $\lambda_js+\mu_j=-n$ for some $n\in\N$ and $0$
otherwise.
\end{proof}

\section{The Riemann zeta function}\label{sec:zeta}

This section collects the facts on the Riemann zeta function that the later proofs use, cited as the
facts of \cref{sec:zeta}. Throughout, $\zeta$ is the Riemann zeta function of \cref{sec:defs}; its
orders are taken at points $\ne1$, where it is analytic. Let $G_\zeta$ be the gamma factor with
$Q=\pi^{-1/2}$, $n_{G_\zeta}=1$, $\lambda_1=1/2$, $\mu_1=0$ and $\omega=1$, and for $s\in\C$ let
\[
\zetaone(s)=\frac12\bigl((s-1)(s\Lzero(s)-1)+s\bigr)\,\pi^{s/2}\,\Gamma(s/2+1)^{-1}.
\]
Then $\gf{G_\zeta}(s)=\GR(s)$ for every $s\in\C$, and $\dG{G_\zeta}=1$. The function $\zetaone$ is
entire, and $\zetaone(s)=(s-1)\zeta(s)$ and $\zetaone(s)/(s-1)=\zeta(s)$ for every $s\ne1$. We have
$\GR(s)\zeta(s)=\Lz(s)$ for every $s$ with $\Re s>0$, and $\Dser{\zetaA}s$ has sum $\zetaone(s)/(s-1)$
for every $s$ with $\Re s>1$. The arithmetic function $\zetaA$ has the functional equation
$(G_\zeta,1,\zetaone)$ in the strict sense (\cref{app:lean}), hence also the functional equation
$(G_\zeta,1,\zetaone)$; moreover $\deg\zetaA=1$, $\zetaA\ne\one$ and $\zetaA\in\Sel$.

If $\zeta(\rho)=0$ and $\Im\rho\ne0$, then $0<\Re\rho<1$. For every $T\in\R$ the set
$\ZZ T=\{\rho\in\C:\zeta(\rho)=0,\ 0<\Im\rho\le T\}$ is finite. If $\rho\ne1$ and $\zeta(\rho)=0$,
then $\ordN_\rho\zeta\ge1$.

\section{Statements from the shipped libraries}\label{sec:libraries}

This section states the results of the libraries shipped with batches \texttt{B0072},
\texttt{B0095} and \texttt{B0123} that the later proofs cite, other than the facts of
\cref{sec:selberg}. Except for \cref{thm:v-rh}, they are declarations of the libraries
SelbergDefinitions and SelbergOrthogonality of \cite{FireflySentinelSelbergLean}, a formalisation of
the work of Gu and Iskander \cite{GuIskander2026Selberg}; \cref{thm:v-rh} is a declaration of the
library abc-lean \cite{AlpogeSernauAbcLean}. They are stated as the libraries state them, and their proofs are those of the libraries. As in
\cref{sec:selberg}, they are formulated with the strict forms of the notions of \cref{def:selberg}
and with the classes $\SelS$ and $\Mem$ of \cref{app:lean}, and an element of $\Sel$ satisfies every
requirement of membership in $\SelS$ or $\Mem$ below. The other hypotheses are verified separately.

\subsection{Degrees, factorisation and zeros}\label{sec:libraries-basic}

\begin{theorem}[{\cite{FireflySentinelSelbergLean}; \cite[Theorem~3.1, p.~7, and Corollary~3.3, p.~10]{ConreyGhosh1993}}]\label{thm:v-gap-one}
\begin{enumerate}[label=(\roman*)]
\item If $a\in\Mem$ and $a\ne\one$, then $\deg a\ge1$.
\item If an arithmetic function $a$ has the functional equation $(A,m,g)$ in the strict sense and
$a(1)=1$, then it is not the case that $1<\dG A<2$.
\item If $a\in\Mem$, then there are $h\in\N$ and arithmetic functions $f_1,\dots,f_h$, each
primitive in $\Mem$, with $f_1*\dots*f_h=a$.
\item Let $a$ be an arithmetic function with the functional equation $(A,m,g)$ in the strict sense,
with $a(1)=1$ and with an Euler product in the strict sense. Then there are $C,T_0\in\R$ such that
for all real $t_0$ and $U$ with $T_0\le t_0$ and $1\le U\le t_0$, with the counting function
$\zin g{t_0}U$ of \cref{app:lean},
\[
\Bigl\lvert\zin g{t_0}U-\frac{\dG A}{2\pi}\,U\log t_0\Bigr\rvert\le C\,(U+\log t_0).
\]
\end{enumerate}
\end{theorem}

\begin{theorem}[{\cite{AlpogeSernauAbcLean}}]\label{thm:v-rh}
Let $s\in\C$ with $\zeta(s)=0$ and $s\ne1$, and suppose that $s\ne-2(n+1)$ for every $n\in\N$. Then
$\Re s=1/2$.
\end{theorem}

\subsection{The von Mangoldt function and a mean value theorem}\label{sec:libraries-zeros}

The statement of this subsection is used in \cref{sec:meansquare,sec:degrees}, and its notation
also in \cref{sec:explicit}. We write $\vM$ for the von Mangoldt function: $\vM(n)=\log p$ if $n=p^k$ for a prime $p$ and an integer $k\ge1$, and
$\vM(n)=0$ otherwise, in particular $\vM(0)=0$. For $f\colon\C\to\C$ and $z\in\C$, $f'(z)$ denotes
the complex derivative of $f$ at $z$, taken to be $0$ where $f$ is not differentiable.

\begin{theorem}[{\cite{FireflySentinelSelbergLean}; \cite[Corollary~3, p.~75]{MontgomeryVaughan1974Hilbert}}]\label{thm:v-mean-value}
There is $C\in\R$ such that for all $N\in\N$, all functions $c\colon\N\to\C$ and all real $t_0$ and
$U$
\[
\Bigl\lvert\int_{t_0}^{t_0+U}\Bigl\lvert\sum_{n=1}^Nc(n)\,n^{-it}\Bigr\rvert^2dt
-\sum_{n=1}^N\abs{c(n)}^2\,U\Bigr\rvert\le C\sum_{n=1}^N\abs{c(n)}^2\,n,
\]
where for $U<0$ the integral is the negative of the integral over $[t_0+U,t_0]$.
\end{theorem}

\subsection{Euler products, continuations and the gamma factor}\label{sec:libraries-degrees}

The statements of this subsection are used in \cref{sec:degrees}. They are declarations of the
libraries SelbergDefinitions and SelbergOrthogonality of \cite{FireflySentinelSelbergLean} as batch
\texttt{B0123} ships them.

\begin{definition}\label{def:v-degrees}
\begin{enumerate}[label=(\alph*)]
\item For $c\colon\N\to\C$ and $z\in\C$ let $\lloc c(z)=\sum_{j\in\N}c(j+1)\,z^{j+1}$, a sum in the
convention of \cref{app:lean}. For an arithmetic function $a$, $p\in\N$ and $z\in\C$ the local series
of $a$ at $p$ is $\sum_{j\in\N}a(p^j)z^j$, in the same convention.
\item Let $p\in\N$, $\theta,C\in\R$ and $c\colon\N\to\C$. The sequence $c$ is \emph{log-bounded at
$p$ with $(\theta,C)$} if $p$ is prime, $\theta<1/2$, $C>0$ and $\abs{c(j)}\le Cp^{j\theta}$ for every
$j\in\N$ with $j>0$.
\item For an arithmetic function $a$, $s\in\C$ and $n\in\N$ let $t_{a,s}(0)=0$ and
$t_{a,s}(n)=a(n)n^{-s}$ for $n\ge1$. For a real or complex exponent $x$, $0^x=1$ if $x=0$ and
$0^x=0$ otherwise, as in Mathlib.
\item $\trig(z)=\sum_{n\in\N}\bigl((z+n)^2\bigr)^{-1}$ for $z\in\C$, a sum in the convention of
\cref{app:lean}, with $0^{-1}=0$.
\item For a gamma factor $A$ with weights $\lambda_j$ and shifts $\mu_j$,
$\htop A=\sum_{j=1}^{n_A}\abs{\Im\mu_j}/\lambda_j$.
\end{enumerate}
\end{definition}

\begin{theorem}[{\cite{FireflySentinelSelbergLean}}]\label{thm:v-euler-log}
Let $p\in\N$, $\theta,C\in\R$, $c\colon\N\to\C$, $s\in\C$ and let $a$ be an arithmetic function.
\begin{enumerate}[label=(\roman*)]
\item If $c$ is log-bounded at $p$ with $(\theta,C)$, then $\lloc c$ is holomorphic on the disc
$\abs z<p^{-1/2}$, and for every $z\in\C$ with $\abs z<p^{-1}$ the family
$(c(j+1)z^{j+1})_{j\in\N}$ is summable with sum $\lloc c(z)$.
\item If $p$ is prime, then $\abs{p^{-s}}=p^{-\Re s}$, and $\abs{p^{-s}}<p^{-1}$ if $\Re s>1$.
\item Let $a$ satisfy the Ramanujan bound, let $\theta<1/2$, $C>0$ and $b\colon\N\times\N\to\C$
with $b(q,1)=a(q)$ and $\abs{b(q,j)}\le Cq^{j\theta}$ for every prime $q$ and every $j\in\N$ with
$j>0$, and let $\Re s>1$. Then the family $\bigl(b(q,k+1)(q^{-s})^{k+1}\bigr)_{(q,k)}$, indexed by
the pairs of a prime $q$ and $k\in\N$, is summable.
\item Let $b\colon\N\times\N\to\C$ be such that the family of (iii) is summable. Then the products
of $\exp\lloc{b(q,\cdot)}(q^{-s})$ over the finite sets of primes $q$ converge, along the directed
set of these sets, to $\exp\bigl(\sum_{(q,k)}b(q,k+1)(q^{-s})^{k+1}\bigr)$.
\item If $a$ is multiplicative and $\Dser as$ has sum $u$, then the products of
$\sum_{e\in\N}t_{a,s}(q^e)$ over the finite sets of primes $q$ converge, along the directed set of
these sets, to $u$.
\item $\sum_{j\in\N}a(p^j)(p^{-s})^j=\sum_{j\in\N}t_{a,s}(p^j)$.
\item If $a$ satisfies the Ramanujan bound and $\Re s>1$, then the series of $\Dser as$ converges absolutely.
\end{enumerate}
\end{theorem}

\begin{theorem}[{\cite{FireflySentinelSelbergLean}}]\label{thm:v-continuation}
Let $a$ be an arithmetic function with the functional equation $(A,m,g)$ in the strict sense.
\begin{enumerate}[label=(\roman*)]
\item If $a(1)=1$, then for all real $l$ and $r$ there are a real $C>0$ and $k\in\N$ with
$\abs{g(z)}\le C(1+\abs{\Im z})^k$ for every $z\in\C$ with $l\le\Re z\le r$.
\item If $a$ has an Euler product in the strict sense, then $g(s)\ne0$ for every $s\in\C$ with
$\Re s>1$.
\item If $a$ has an Euler product in the strict sense, $s\in\C$, $\htop A<\Im s$ and $g(s)=0$, then
$0\le\Re s\le1$.
\end{enumerate}
Moreover, let $f\colon\C\to\C$ be entire.
\begin{enumerate}[label=(\roman*),resume]
\item If $f(c)\ne0$ for some $c\in\C$, then for every compact $K\subseteq\C$ the set of $z\in K$ with
$f(z)=0$ is finite.
\end{enumerate}
\end{theorem}

\begin{theorem}[{\cite{FireflySentinelSelbergLean}}]\label{thm:v-dirichlet}
Let $a$ be an arithmetic function and $s\in\C$.
\begin{enumerate}[label=(\roman*)]
\item $\abs{t_{a,s}(n)}=\abs{a(n)}/n^{\Re s}$ for every $n\in\N$, and $t_{a-\one,s}=t_{a,s}-t_{\one,s}$.
\item If $a(1)=0$ and the family $(t_{a,2}(n))_{n\in\N}$ is summable, then
$\sum_{n\in\N}\abs{a(n)}/n^x\to0$ as $x\to+\infty$ through the real numbers.
\end{enumerate}
\end{theorem}

\begin{theorem}[{\cite{FireflySentinelSelbergLean}}]\label{thm:v-gamma-right}
Let $A$ be a gamma factor with the data $Q_A$, $n_A$, $\lambda_j$, $\mu_j$, and let $s\in\C$ with
$\Re s>0$. Then $\Re(\lambda_js+\mu_j)>0$ for every $j\in\{1,\dots,n_A\}$, the function $\gf A$ is
complex differentiable at $s$, $\gf A(s)\ne0$, and
\[
\frac{\gf A'(s)}{\gf A(s)}=\log Q_A+\sum_{j=1}^{n_A}\lambda_j\,\psi(\lambda_js+\mu_j).
\]
The function $\gf A'/\gf A$ is complex differentiable on the half-plane $\Re s>0$.
\end{theorem}

\begin{theorem}[{\cite{FireflySentinelSelbergLean}}]\label{thm:v-trigamma}
Let $z\in\C$.
\begin{enumerate}[label=(\roman*)]
\item The family $\bigl(((z+n)^2)^{-1}\bigr)_{n\in\N}$ is summable, and $\abs{z+n}^2=(\Re z+n)^2+(\Im z)^2$
for every $n\in\N$.
\item If $\Re z>0$, then $\trig$ is complex differentiable at $z$, and $z$ lies in
$\C\setminus(-\infty,0]$.
\item If $z\in\C\setminus(-\infty,0]$, then $\psi$ has the complex derivative $\trig(z)$ at $z$.
\item For real $x$ and $y>0$,
\[
\frac{y}{\bigl(2+\frac1{2y^2}\bigr)(x^2+y^2)}\le\arctan\frac{x+1/2}y-\arctan\frac{x-1/2}y.
\]
\end{enumerate}
\end{theorem}

\section{The gamma ratio}\label{sec:ratio}

This section proves the properties of the gamma ratio $\RQ L$ that \cref{prop:aux-exists} needs when it
applies the reflection statement of \cite{FireflySentinelSelbergLean} with $\RQ L$ as the prescribed
gamma function. For a
function $f\colon\C\to\C$ that is differentiable at $s$, $f'(s)$ denotes its complex derivative at $s$.

\begin{proposition}\label{prop:ratio-lower}
Let $\lz=1/\sqrt2$ and, for real $Q>0$ and $s\in\C$,
\[
\RQ Q(s)=Q^s\Bigl(\frac{\Gamma(\lz s)}{\GR(s)}\Bigr)^{128}.
\]
\begin{enumerate}[label=(\roman*)]
\item Let $Q>0$ and $\Re s>0$. Then $\RQ Q$ is differentiable at $s$ and $\RQ Q(s)\ne0$.
\item Let $Q>0$. Then $\cj{\RQ Q(\cj s)}=\RQ Q(s)$ for every $s\in\C$.
\item There is a real number $C\ge0$ such that for every integer $L\ge1$ and every $s\in\C$ with
$\Re s\ge1/4$
\[
\log(L+\abs{\Im s})+15\log(2+\abs{\Im s})-C\le\ReLD{\RQ L}{s}.
\]
\item Let $Q>0$. Then there is a real number $M\ge0$ such that
$\abs{\RQ Q(w)}\le\exp\bigl(M(1+\abs w)^2\bigr)$ for every $w\in\C$ with $\Re w\ge3/8$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $a=\lz$. Then $0<a\le1$ because $\sqrt2\ge1$, and $5/8\le a$ because $(5\sqrt2)^2=50\le64$. Since
$a$ is real, $\Re(as)=a\Re s$ for every $s\in\C$.

(i) The function $z\mapsto Q^z=e^{z\log Q}$ is entire and has no zeros. By the facts on $\GR$ and $\psi$ in \cref{sec:selberg}, $\GR$ is
differentiable and non-zero at every point of $\Re s>0$, and no point of positive real part is a pole of
$\Gamma$; since $\Re(as)>0$ and $\Gamma(w)\ne0$ whenever $\Re w>0$, the chain rule makes $z\mapsto\Gamma(az)$
differentiable at $s$ with $\Gamma(as)\ne0$. Hence $\RQ Q$ is a product of two functions differentiable and non-zero at $s$.

(ii) The argument of $Q$ is $0\ne\pi$, so $\cj{Q^{\cj s}}=Q^s$. Moreover $a\cj s=\cj{as}$, and
$\Gamma(\cj w)=\cj{\Gamma(w)}$, $\GR(\cj w)=\cj{\GR(w)}$ for every $w\in\C$. Taking conjugates factor by
factor gives the identity.

(iii) Let first $Q>0$ and $\Re s>0$. The logarithmic derivative of $z\mapsto Q^z$ is $\log Q$; that of
$z\mapsto\Gamma(az)$ at $s$ is $a\,\psi(as)$ by the chain rule; and
$\GR'(s)/\GR(s)=-\frac12\log\pi+\frac12\psi(s/2)$ by the facts on $\GR$ and $\psi$ in \cref{sec:selberg}. By (i) and its proof all
factors are differentiable and non-zero at $s$, so the logarithmic derivative of the product, the power and
the quotient is the corresponding sum, multiple and difference:
\[
\frac{\RQ Q'(s)}{\RQ Q(s)}=\log Q+64\log\pi+128a\,\psi(as)-64\,\psi(s/2).\tag{$\ast$}
\]
By the facts on $\GR$ and $\psi$ in \cref{sec:selberg}, with $\Bpsi=\sum_{n\in\N}(1/8+n)^{-2}\ge0$,
\[
\log\abs w-\Bpsi\le\Re\psi(w)\le\log\abs w+\Bpsi\qquad\text{whenever }\Re w\ge1/8.\tag{$\ast\ast$}
\]
Put $C=128+64\log16+192\Bpsi\ge0$. Let $L\ge1$ be an integer and $\Re s\ge1/4$; write $t=\Im s$,
$y=\log(2+\abs t)\ge0$ and $u=\log\abs s$ (note $s\ne0$). Since $\Re(as)\ge\frac58\cdot\frac14\ge\frac18$
and $\Re(s/2)\ge\frac18$, ($\ast\ast$) gives $\Re\psi(as)\ge\log a+u-\Bpsi$ and
$\Re\psi(s/2)\le u-\log2+\Bpsi$. Taking real parts in ($\ast$) with $Q=L$, and using $a>0$,
$\log\pi\ge0$ and $\log2\ge0$,
\[
\ReLD{\RQ L}{s}\ge\log L+128\,a\log a+(128a-64)\,u-(128a+64)\Bpsi.
\]
We bound the terms on the right. First, $\log a\ge1-1/a=1-\sqrt2\ge-1$, so $a\log a\ge-a\ge-1$; and
$(128a+64)\Bpsi\le192\Bpsi$ because $a\le1$ and $\Bpsi\ge0$. Second, $\abs s\ge\Re s\ge1/4$ and $\abs s\ge\abs t$
give $\abs s\ge(1/4+\abs t)/2\ge(2+\abs t)/16$, that is $u\ge y-\log16$; since $128a-64\ge16>0$,
\[
(128a-64)\,u\ge(128a-64)(y-\log16)\ge16y-64\log16,
\]
where the last inequality holds because the difference of its two sides is
$128(a-\frac58)\,y+128(1-a)\log16\ge0$. Third, $L+\abs t\le L(2+\abs t)$ since $L\ge1$, so
$\log L\ge\log(L+\abs t)-y$. Together,
\[
\ReLD{\RQ L}{s}\ge\log(L+\abs t)-y-128+16y-64\log16-192\Bpsi=\log(L+\abs t)+15y-C.
\]

(iv) By the growth facts in \cref{sec:selberg}, the functions $z\mapsto Q^z$ and
$z\mapsto\GR(z)^{-1}=\pi^{z/2}\,\Gamma(z/2)^{-1}$ (with $0^{-1}=0$) have quadratic growth, that is a bound $\exp\bigl(C(1+\abs z)^2\bigr)$ on $\C$, and hence so
has their product $z\mapsto Q^z(\GR(z)^{-1})^{128}$, by induction on the exponent; let $C_A>0$ with
$\abs{Q^w(\GR(w)^{-1})^{128}}\le\exp\bigl(C_A(1+\abs w)^2\bigr)$ for every $w\in\C$. Let $\Re w\ge3/8$.
Then $\Re(aw)\ge\frac58\cdot\frac38=\frac{15}{64}$ and $\abs{aw}\le\abs w$, so the bound for $\Gamma$
in \cref{sec:selberg} with $c=15/64$ gives
$\abs{\Gamma(aw)}\le\frac{128}{15}\exp\bigl(2\abs w^2\bigr)\le\exp\bigl(\frac{128}{15}+2\abs w^2\bigr)
\le\exp\bigl(11(1+\abs w)^2\bigr)$. Since $\RQ Q(w)=Q^w(\GR(w)^{-1})^{128}\,\Gamma(aw)^{128}$, this
proves (iv) with $M=C_A+128\cdot11=C_A+1408$.
\end{proof}

\section{The auxiliary Euler product and its completion}\label{sec:auxiliary}

This section constructs the Euler product whose completion replaces the gamma factor $\GR^{128}$ of
$\zeta^{128}$ by $L^s\,\Gamma(s/\sqrt2)^{128}$: an entire function $\Lambda$ of finite order with
$\Lambda(s)=\RQ L(s)\Dser{\cmult t}s$ for $\Re s>1$, with $\Lambda(1-s)=\Lambda(s)$ and
$\Lambda(\cj s)=\cj{\Lambda(s)}$. \Cref{prop:aux-exists} obtains it from the reflection statement of
\cite{FireflySentinelSelbergLean}, a formal version and extension of the reflection construction of
Gu and Iskander \cite[Proposition~10.1, p.~32, and Section~11.2, p.~37]{GuIskander2026Selberg}, applied to
the gamma ratio $\RQ L$ of \cref{prop:ratio-lower}; its precise hypotheses and constants are those of
the declarations listed for \cref{prop:aux-exists} in \cref{app:lean}. The application of the
reflection statement, the proof of finite order and the identification of the Euler product follow
the proof of the declaration \texttt{Selberg.aux\_of\_data} of \cite{FireflySentinelSelbergLean},
which takes a gamma datum as a hypothesis and constructs in the same way an Euler product whose
completion has the gamma function $(Q\pi^{-D})^s\,\Gamma(Ds+u)\prod_j(s+\beta_j)$ in place of
$\RQ L$; the choice of kernel follows \texttt{Selberg.aux\_exists}. The conditions defining an
auxiliary triple below are those of the structure \texttt{Selberg.AuxProduct} of the same library
with an integer $L\ge1$ in place of $Q>0$ and $\RQ L$ as gamma function, except that the
summability of $\sum_p\abs{t(p)}/p$ is not required and the conditions on the zeros are stated for
the triple that the proposition provides. In \cref{sec:construction} an auxiliary triple defines the
function $F$ of \cref{thm:A}.

\begin{proposition}\label{prop:aux-exists}
Let $L\ge1$ be an integer, $t\colon\N\to\R$ a function and $\Lambda\colon\C\to\C$ a function. Let
$\cmult t$ be the arithmetic function of \cref{sec:selberg} for $c=t$. We call $X=(L,t,\Lambda)$ an
\emph{auxiliary triple}, $\Dser{\cmult t}s$ its \emph{auxiliary Euler product} and $\Lambda$ its
\emph{completion}, if
\begin{enumerate}[label=(\alph*)]
\item $\abs{t(p)}\le1$ for every prime $p$;
\item $\Lambda$ is entire and has finite order in the strict sense (\cref{app:lean});
\item $\Lambda(s)=\RQ L(s)\,\Dser{\cmult t}s$ for every $s\in\C$ with $\Re s>1$;
\item $\Lambda(1-s)=\Lambda(s)$ for every $s\in\C$;
\item $\Lambda(\cj s)=\cj{\Lambda(s)}$ for every $s\in\C$.
\end{enumerate}
Let $K_2=\int_\R(2+\abs y)^{-2}\,dy$, $K(q)=\int_\R(1+\abs y)^{-q}\,dy$ for $q\in\{16/15,64/63\}$, and
\[
C_1=\frac{64}\pi\Bigl(K_2+K\Bigl(\frac{16}{15}\Bigr)\Bigr)+\frac{128}\pi\Bigl(K_2+K\Bigl(\frac{64}{63}\Bigr)\Bigr).
\]
\begin{enumerate}[label=(\roman*)]
\item For every sufficiently large $L\in\N$ there are a real function $p\mapsto t_p$ on the primes and
a function $\Lambda\colon\C\to\C$ with the following properties:
\begin{enumerate}[label=(\arabic*)]
\item for every $s$ with $\Re s>5/8$ the family $f_s(p,k)=t_p^{\,k+1}(p^{-s})^{k+1}/(k+1)$, indexed
by the pairs of a prime $p$ and $k\in\N$, is absolutely summable, and there is $F_s\in\C$ such that
the products of the numbers $\exp\bigl(\sum_{k\in\N}f_s(p,k)\bigr)$ over the finite sets of primes
converge to $F_s$, and $\Lambda(s)=\RQ L(s)F_s$;
\item $\Lambda$ is entire;
\item $\Lambda(s)=\Lambda(1-s)$ and $\Lambda(s)=\cj{\Lambda(\cj s)}$ for every $s\in\C$;
\item every zero $s$ of $\Lambda$ has $\Re s=1/2$ and $\Lambda'(s)\ne0$, and $\Lambda$ has infinitely
many zeros;
\item $\abs{\Lambda(1/2+z)}\le\exp\bigl(C_1+\frac18\log(L+\abs{\Im z})\bigr)\bigl(\abs{\RQ L(1/2+z)}+
\abs{\RQ L(1/2-\cj z)}\bigr)$ for $\abs{\Re z}\le1/16$, and
$\abs{\Lambda(1/2+z)}\le\exp\bigl(C_1+\frac18\log(L+\abs{\Im z})\bigr)\abs{\RQ L(1/2+z)}$ for
$\Re z\ge1/16$;
\item $\Lambda$ has finite order in the strict sense.
\end{enumerate}
\item There is an auxiliary triple $(L,t,\Lambda)$ such that every $s\in\C$ with $\Lambda(s)=0$
satisfies $\Re s=1/2$ and $\Lambda'(s)\ne0$, the set of zeros of $\Lambda$ is infinite, and there is
$C\in\R$ with $\abs{t(p)}\le C\log p\;p^{-3/8}$ for every prime $p$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) We apply the reflection statement of \cite{FireflySentinelSelbergLean} with the parameters
$\theta=r_0=1/8$, $t_s=1$ and $C_L=1$ (\texttt{kernelParams}), the character family on one point with
character $1$ and conductor $1$, the local datum $S(p,k,x)=x^k$, the perturbation $u=0$ and $\kappa=0$.
Three of its declarations are used, together with \texttt{Selberg.order\_of\_rh} for the finite order.

Kernel. For $\sigma_0=3/4-\theta=5/8>1/2$, \texttt{Selberg.Reflection.kernel\_zeta} gives $C_H\ge0$
and a function $H$, holomorphic on $\Re u>1/2$, with $H(u)=\sum_p\log p\;p^{-u}-1/(u-1)$ for $\Re u>1$,
$H(\cj u)=\cj{H(u)}$ for $\Re u>1/2$, and $\abs{H(u)}+\abs{H'(u)}\le C_H\log(2+\abs{\Im u})$ for
$\Re u\ge5/8$: a kernel for these data.

Reflection. \texttt{Selberg.Reflection.prop\_rh}, applied to these parameters, to $C_H$ and to
$\kappa=0$ (so that $0\le\kappa\le t_s$ and $\kappa\le1/4$), gives a number $\eta^*>0$ and a threshold
$\ell^*$, depending only on the parameters and on $C_H$, with the following property: for every gamma
datum with a gamma function $G$, the number $\omega=1$, a weight $\ell\colon\R\to\R$ with
$\ell^*\le\ell(y)$ for every $y$, and a mass $\eta\le\eta^*$, there are real numbers $t_p$, one for each
prime $p$, with
\[
\abs{t_p}\le\frac2\pi\,\eta\log p\;p^{\theta-1/2}\le t_s=1,
\tag{$\dagger$}
\]
and a function $\Lambda$ that satisfies (1) to (5) with $G$ in place of $\RQ L$ and with $\ell(\Im z)$
in place of $\log(L+\abs{\Im z})$; the condition on the perturbation holds since $\abs{u(p)}=0$, and
the identities of (3) are those of the reflection statement for $\omega=1$ and the character family,
which is its own conjugate.

Gamma datum. \texttt{Selberg.Artin.gammaGen}, applied with $D=32$ and $A=0$, for which
$(D-2r_0)\theta=(32-\frac14)\cdot\frac18=\frac{127}{32}$ exceeds $1$ and $0$, with the conductor $1$
(so that the conductors are self-conjugate and $(1^{-a})$, having one term, is summable for every
$a$), with the constant $C\ge0$ of \cref{prop:ratio-lower}(iii), and with $\varepsilon=\eta^*$ and
$\ell_0=\ell^*$, gives the following for every sufficiently large $L\in\N$: if $G\colon\C\to\C$ is
differentiable and non-zero at every $s$ with $\Re s>0$, satisfies $\cj{G(\cj s)}=G(s)$ for every
$s$, and satisfies, for $1/4\le\Re s\le3/4$,
\[
\log(L+\abs{\Im s})+15\log(2+\abs{\Im s})-C\le\ReLD{G}{s},
\]
which is the condition of the declaration for the conductor $1$ and $D/2-1=15$, then $G$ and
$\omega=1$ belong to a gamma datum with the weight $\ell(y)=\log(L+\abs y)$, with $\ell^*\le\ell(y)$
for every $y$ and with mass $\eta\le\eta^*$. Let $L\ge1$ be such an integer. By
\cref{prop:ratio-lower}(i) to (iii) with $Q=L>0$, the function $G=\RQ L$ satisfies these conditions,
and the reflection step gives $t_p$ with $(\dagger)$ and $\Lambda$ with (1) to (5).

Finite order. \texttt{Selberg.order\_of\_rh} states: if $\Lambda,G\colon\C\to\C$ and
$\theta,r_0,C',Q,M\in\R$ satisfy $\theta<1/4$, $r_0\ge0$, $Q>0$, $M\ge0$,
$\abs{G(w)}\le\exp\bigl(M(1+\abs w)^2\bigr)$ for $\Re w\ge3/8$, $\Lambda(1-s)=\Lambda(s)$ for every
$s$, and the two bounds of (5) with $\theta/2$ in place of $1/16$, $r_0$ in place of $1/8$, $C'$ in
place of $C_1$ and $\log\bigl(Q(2+\abs{\Im z})\bigr)$ in place of $\log(L+\abs{\Im z})$, then $\Lambda$
has finite order in the strict sense. We apply it with $G=\RQ L$, $\theta=r_0=1/8$, $C'=C_1$, $Q=L$
and the constant $M$ of \cref{prop:ratio-lower}(iv) for $Q=L$. Since $L\ge1$, $L+\abs y\le L(2+\abs y)$
for every $y\in\R$, and as $r_0>0$ and the factors involving $\RQ L$ are non-negative, the bounds of~(5)
imply the required ones. Hence (6) holds.

(ii) Fix $L\ge1$, the real numbers $t_p$ and the function $\Lambda$ given by the proof of (i), so that
$(\dagger)$ and (1) to (6) hold.

Let $t\colon\N\to\R$ be given by $t(m)=t_m$ if $m$ is prime and $t(m)=0$ otherwise. We show that
$(L,t,\Lambda)$ is an auxiliary triple; its zeros have the stated properties by~(4), and since $\theta-1/2=-3/8$, $(\dagger)$ gives the bound
on $t(p)$ with $C=(2/\pi)\eta$. Condition (a)
holds since $\abs{t(p)}=\abs{t_p}\le1$, and $\Lambda$ is entire by~(2). Condition (d) is the first
identity of~(3) at the point $1-s$, and condition (e) is the second identity of~(3) at the point
$\cj s$, since $\cj{\cj s}=s$. Condition (b) is (6).

Euler identification. Let $\Re s>1$. Then $\Re s>5/8$, and~(1) applies to $s$. Since the family
$f_s$ is summable over the pairs $(p,k)$, its sum may be computed by summing first over $k$ for each
fixed $p$: the family $\bigl(\sum_{k\in\N}f_s(p,k)\bigr)_p$ has sum $\sum_{(p,k)}f_s(p,k)$. The
exponential is continuous and turns finite sums into finite products, so the products of the numbers
$\exp\bigl(\sum_kf_s(p,k)\bigr)$ over the finite sets of primes converge to
$\exp\bigl(\sum_{(p,k)}f_s(p,k)\bigr)$. Limits are unique, so
\[
F_s=\exp\Bigl(\sum_{(p,k)}f_s(p,k)\Bigr)=\exp\Bigl(\sum_p\sum_{k\in\N}f_s(p,k)\Bigr),
\]
the second equality again by summability over the pairs. On the other hand $\abs{t(p)}\le1$ for
every prime $p$, so the exponential form of the Euler product of $\cmult t$ in \cref{sec:selberg}
gives
\[
\Dser{\cmult t}s=\exp\Bigl(\sum_p\sum_{k\in\N}\frac{t(p)^{k+1}\,p^{-(k+1)s}}{k+1}\Bigr).
\]
The two double sums agree term by term: $t(p)=t_p$ for every prime $p$, and
$p^{-(k+1)s}=(p^{-s})^{k+1}$ because $x^{nz}=(x^z)^n$ for $x>0$, $n\in\N$ and $z\in\C$. Hence
$F_s=\Dser{\cmult t}s$ and $\Lambda(s)=\RQ L(s)F_s=\RQ L(s)\Dser{\cmult t}s$, which is (c).
\end{proof}

\section{The construction and the proof of \texorpdfstring{\cref{thm:A}}{Theorem 1.2}}\label{sec:construction}

This section constructs the function of \cref{thm:A} from an auxiliary triple $X=(L,t,\Lambda)$ as
in \cref{prop:aux-exists}. The function is $F_X=\zetaA^{128}*\cmult t$, and its gamma factor $G_X$
has $\gf{G_X}(s)=L^s\Gamma(\lz s)^{128}$, and $\gf{G_X}(s)=\RQ L(s)\,\GR(s)^{128}$ for $\Re s>0$,
where $\RQ L$ is the gamma ratio of \cref{prop:ratio-lower}. For $\Re s>1$ the completed Dirichlet series $\gf{G_X}(s)\Dser{F_X}s$
therefore equals $\Lz(s)^{128}\Lambda(s)$. Its meromorphic continuation is given by the same product.
In particular, for $\Re s>0$ and $s\ne1$,
\[
\gf{G_X}(s)\,\frac{g_X(s)}{(s-1)^{128}}=\Lz(s)^{128}\,\Lambda(s),
\]
where $g_X$ is the entire numerator of \cref{prop:construction-selberg}. This gives the functional
equation of $F_X$. Since $\Lambda/\RQ L$ is holomorphic on $\Re s>0$, the numerator $g_X$ is
$\zeta^{128}$ times a holomorphic function there, which gives the exact orders at the zeros of $\zeta$
(\cref{prop:construction-orders}). In the half-plane $\Re s<0$ the $128$ factors $\Gamma(\lz s)$ take
the place of $\GR(s)^{128}$, and the zeros of $g_X$ lie at the points $-n\sqrt2$ instead of the
trivial zeros of $\zeta$.

\begin{proposition}\label{prop:construction-selberg}
Let $X=(L,t,\Lambda)$ be an auxiliary triple. Put $c_X=\cmult t$ and $F_X=\zetaA^{128}*c_X$. Let
$G_X$ be the gamma factor with $Q=L$, $n_{G_X}=128$, $\lambda_j=\lz$ and $\mu_j=0$ for every $j$, and
$\omega=1$, so that $\gf{G_X}(s)=L^s\,\Gamma(\lz s)^{128}$. Let
$\xi(s)=\frac12\bigl(s(s-1)\Lzero(s)+1\bigr)$ for $s\in\C$, and let $g_X\colon\C\to\C$ be given by
\[
g_X(s)=\bigl(2\lz\,\xi(s)\bigr)^{128}\,\Lambda(s)\,L^{-s}\,\bigl(\Gamma(\lz s+1)^{-1}\bigr)^{128}.
\]
\begin{enumerate}[label=(\roman*)]
\item For every $s$ with $\Re s>1$, $\Dser{F_X}s$ has sum $g_X(s)/(s-1)^{128}$.
\item For every $s$ with $\Re s>0$, $\gf{G_X}(s)\ne0$; if moreover $s\ne1$, then
\[
\gf{G_X}(s)\,\frac{g_X(s)}{(s-1)^{128}}=\Lz(s)^{128}\,\Lambda(s)
\qquad\text{and}\qquad
g_X(s)=\zeta(s)^{128}\,\frac{(s-1)^{128}\,\Lambda(s)}{\RQ L(s)}.
\]
\item The function $g_X$ is entire of finite order, $F_X$ has the functional equation
$(G_X,128,g_X)$, and $F_X\in\Sel$.
\item For every $s\in\C$ with $\Re s<0$, $g_X(s)=0$ if and only if $s=-n\sqrt2$ for some $n\in\N$
with $n>0$.
\item For every prime $p$ and every $z\in\C$ with $\abs z<1$, $\sum_{k\in\N}F_X(p^k)z^k$ converges absolutely to $(1-z)^{-128}(1-t(p)z)^{-1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(ii) Let $\Re s>0$. Then $s\ne0$ and $\Re(\lz s)>0$, so $\Gamma(\lz s)\ne0$, and
$L^s\ne0$ since $L>0$; hence $\gf{G_X}(s)\ne0$. Let now also $s\ne1$. The recurrence
$\Gamma(\lz s+1)=\lz s\,\Gamma(\lz s)$ gives $\Gamma(\lz s+1)\ne0$. Since $\Lz(s)=\Lzero(s)-1/s-1/(1-s)$ (\cref{sec:defs}),
\[
s(s-1)\Lz(s)=s(s-1)\Lzero(s)-(s-1)+s=2\xi(s),
\]
so $2\lz\,\xi(s)=\lz s\,(s-1)\Lz(s)$. The factors $(\lz s)^{128}$ cancel, and
\[
g_X(s)=\frac{(\lz s)^{128}(s-1)^{128}\Lz(s)^{128}\,\Lambda(s)}{L^s\,(\lz s)^{128}\,\Gamma(\lz s)^{128}}
=(s-1)^{128}\,\frac{\Lz(s)^{128}\,\Lambda(s)}{\gf{G_X}(s)}.
\]
Dividing by $(s-1)^{128}$ and multiplying by $\gf{G_X}(s)$ gives the first identity. For the second,
$\Lz(s)=\GR(s)\zeta(s)$ and $\gf{G_X}(s)=\RQ L(s)\,\GR(s)^{128}$ (\cref{prop:ratio-lower}), and
$\GR(s)\ne0$ because $\Re s>0$ (\cref{sec:selberg}); cancelling $\GR(s)^{128}$ gives
$g_X(s)=\zeta(s)^{128}(s-1)^{128}\Lambda(s)/\RQ L(s)$.

(i) Let $\Re s>1$. By (ii) and the identity $\Lambda(s)=\RQ L(s)\,\Dser{c_X}s$ of
\cref{prop:aux-exists}, with $\RQ L(s)\ne0$ (\cref{prop:ratio-lower}(i)),
$g_X(s)/(s-1)^{128}=\zeta(s)^{128}\,\Dser{c_X}s$. The series $\Dser{\zetaA}s$ converges absolutely
to $\zeta(s)$, and the series of a Dirichlet convolution of two absolutely convergent Dirichlet series
converges absolutely to the product of their sums (Mathlib), so by induction $\Dser{\zetaA^{128}}s$
converges absolutely to $\zeta(s)^{128}$. Since
$\abs{t(p)}\le1$ for every prime $p$, $\abs{c_X(n)}\le1$ for every $n$ (\cref{sec:selberg}), so
$\Dser{c_X}s$ converges absolutely, and $\Dser{F_X}s$ has sum
$\zeta(s)^{128}\Dser{c_X}s=g_X(s)/(s-1)^{128}$.

(iii) The functions $\Lzero$, $\Lambda$, $s\mapsto L^{-s}$ and $1/\Gamma$ are entire, hence so is
$g_X$. The functions $\xi$ and $s\mapsto\Gamma(\lz s+1)^{-1}$ have quadratic growth, since $\Lzero$
and $1/\Gamma$ have it and it passes to sums, products and affine substitutions, and $\Lambda$ and
$s\mapsto L^{-s}$ have finite order; a product of such functions has finite order
(\cref{sec:selberg}). This gives the first two conditions of a functional equation
(\cref{def:selberg}), and (i) gives the third. For the fourth, let $0<\Re s<1$ and $w=1-\cj s$; then
$\Re w>0$, $w\ne1$ and $s\ne1$. By (ii) at $s$ and at $w$, it suffices to show
$\Lz(w)^{128}\Lambda(w)=\cj{\Lz(s)^{128}\Lambda(s)}$, the root number being $1$. This follows from
$\Lz(1-z)=\Lz(z)$ and $\Lambda(1-z)=\Lambda(z)$ with $z=\cj s$ (Mathlib and \cref{prop:aux-exists})
and from $\Lz(\cj s)=\cj{\Lz(s)}$ and $\Lambda(\cj s)=\cj{\Lambda(s)}$. Hence $F_X$ has the
functional equation $(G_X,128,g_X)$. The remaining conditions of $\Sel$ (the value $1$ at $1$, the
Ramanujan bound and the Euler product) hold for $\zetaA^{128}$, since $\zetaA\in\Sel$
(\cref{sec:zeta}), and for $c_X=\cmult t$, since $\abs{t(p)}\le1$; they pass to the Dirichlet
convolution $F_X$, whose series is the product of the two series by the proof of (i)
(\cref{sec:selberg}). Hence $F_X\in\Sel$.

(iv) By (iii), \cref{lem:left-zeros} applies to $F_X$ and $(G_X,128,g_X)$: for $\Re s<0$,
$g_X(s)=0$ if and only if $\lz s=-n$ for some $n\in\N$, that is, since $\sqrt2\,\lz=1$, if and only
if $s=-n\sqrt2$ for some $n\in\N$. Here $n>0$, because $n=0$ would give $s=0$.

(v) Let $p$ be a prime and $\abs z<1$. For $k\in\N$, $F_X(p^k)=\sum_{i+j=k}\zetaA^{128}(p^i)\,c_X(p^j)$,
since the divisors of $p^k$ are the powers $p^i$ with $i\le k$. The series $\sum_k\zetaA(p^k)z^k$ is
the geometric series with sum $(1-z)^{-1}$, and by induction on the exponent, with the Cauchy product
of absolutely convergent series, $\sum_k\zetaA^{128}(p^k)z^k$ converges absolutely to $(1-z)^{-128}$.
Since $c_X$ is completely multiplicative with $c_X(p)=t(p)$ and $\abs{t(p)z}<1$, the series
$\sum_kc_X(p^k)z^k=\sum_k(t(p)z)^k$ converges absolutely to $(1-t(p)z)^{-1}$. The Cauchy product of
the two series gives (v).
\end{proof}

\begin{proposition}\label{prop:construction-orders}
Let $X=(L,t,\Lambda)$ be an auxiliary triple, and let $\rho\in\C$ with $\Re\rho>0$ and $\rho\ne1$.
Then, in $\N\cup\{\infty\}$,
\[
\ord_\rho g_X=128\,\ord_\rho\zeta+\ord_\rho\Lambda.
\]
If moreover $\Re\rho<1$, then $128\,\ordN_\rho\zeta\le\ordN_\rho g_X$.
\end{proposition}

\begin{proof}
Let $U=\{s\in\C:\Re s>0\}$ and $h(s)=(s-1)^{128}/\RQ L(s)$. By \cref{prop:ratio-lower}(i), $\RQ L$ is
holomorphic and non-zero on $U$, so $h$ is analytic at $\rho$ with $h(\rho)\ne0$, that is,
$\ord_\rho h=0$. The functions $\zeta$ and $\Lambda$ are analytic at $\rho$, and by
\cref{prop:construction-selberg}(ii), $g_X=\zeta^{128}\,\Lambda\,h$ on the neighbourhood
$U\setminus\{1\}$ of $\rho$. Since the order at $\rho$ depends only on the function near $\rho$ and
is additive on products of functions analytic at $\rho$, the identity follows.

Let now $\Re\rho<1$. By \cref{prop:construction-selberg}(iii) and the finiteness of the orders of numerators
(\cref{sec:selberg}), $\ord_\rho g_X<\infty$, so both terms on the right are finite, and taking truncated orders gives
$\ordN_\rho g_X=128\,\ordN_\rho\zeta+\ordN_\rho\Lambda\ge128\,\ordN_\rho\zeta$.
\end{proof}

\begin{proof}[Proof of \cref{thm:A}]
(a) By \cref{prop:aux-exists}(ii) there is an auxiliary triple $X=(L,t,\Lambda)$ such that every $s$
with $\Lambda(s)=0$ has $\Re s=1/2$ and $\Lambda'(s)\ne0$, and $\Lambda$ has infinitely many zeros. Take
$F=F_X$, $G=G_X$ and $g=g_X$. Then (i) and (iii) are \cref{prop:construction-selberg}(iii), (ii) holds
by the definition of $G_X$, (iv) is the second assertion of \cref{prop:construction-orders} (the
hypothesis $\zeta(\rho)=0$ is not used), and (v) is \cref{prop:construction-selberg}(iv).

For (vi) put $e(\rho)=\ordN_\rho\Lambda$. Let $0<\Re\rho<1$. As in the proof of
\cref{prop:construction-orders}, $\ordN_\rho g=128\,\ordN_\rho\zeta+e(\rho)$. If $\Lambda(\rho)\ne0$,
then $e(\rho)=0$; if $\Lambda(\rho)=0$, then $\Lambda'(\rho)\ne0$, so $e(\rho)=1$ and $\Re\rho=1/2$.
Every zero of $\Lambda$ lies in the strip $0<\Re s<1$ and has $e=1$, so the set of $\rho$ with
$0<\Re\rho<1$ and $e(\rho)=1$ is infinite.

For (vii), let $n\in\N$ with $n>0$. Every weight of $G_X$ is $\lz$ and every shift is $0$, and
$\lz\cdot(-n\sqrt2)=-n$, so \cref{lem:left-zeros} gives $\ordN_{-n\sqrt2}\,g=128$. At $s=0$ and $s=1$
the definition of $\xi$ gives $\xi(s)=1/2$, so $2\lz\,\xi(s)=\lz\ne0$; moreover $\Lambda(s)\ne0$
because $\Re s\ne1/2$, $L^{-s}\ne0$, and $\Gamma(\lz s+1)^{-1}\ne0$ because $\Re(\lz s+1)>0$. Hence
$g(0)\ne0$ and $g(1)\ne0$.

(b) Let $g$ satisfy (v). If $g(-2n)=0$ for some $n\in\N$ with $n>0$, then by (v) there is $k\in\N$
with $k>0$ and $k\sqrt2=2n$, which is impossible because $\sqrt2$ is irrational. Let $F$ be an
arithmetic function with a functional equation $(G,m,g)$. Then $F\ne\zetaA*b$ for every $b\in\Sel$
by \cref{prop:factor-degree}(iv). If moreover $F\in\Sel$, $n_G=128$ and $\lambda_j=1/\sqrt2$ for
every $j$, then every factorisation of $F$ into primitive functions has at most $90$ factors by
\cref{prop:factor-degree}(v).

(c) Let $F$, $G$, $m$ and $g$ be as in (c). By the degree fact of \cref{sec:selberg},
$\deg F=\dG G=2\cdot128/\sqrt2=128\sqrt2$.
\end{proof}

\begin{corollary}\label{cor:extra-zeros}
There are an arithmetic function $F$, a gamma factor $G$ and functions $g,\Lambda\colon\C\to\C$ with
(i) to (v) of \cref{thm:A}(a) such that $\Lambda$ is entire, every $s\in\C$ with $\Lambda(s)=0$
satisfies $\Re s=1/2$ and $\Lambda'(s)\ne0$, and
\begin{enumerate}[label=(\alph*)]
\item for all real $t_0>0$ and $U$,
\[
\zin g{t_0}U-128\,\zin{\zetaone}{t_0}U=\#\{\rho\in\C:\ \Lambda(\rho)=0,\ t_0\le\Im\rho\le t_0+U\};
\]
\item there are $D,T_0\in\R$ such that for every real $T\ge T_0$
\[
\Bigl\lvert\#\{\rho\in\C:\ 0<\Re\rho<1,\ 0<\Im\rho\le T,\ 128\,\ordN_\rho\zeta<\ordN_\rho g\}
-\frac{128(\sqrt2-1)}{2\pi}\,T\log T\Bigr\rvert\le D\,T;
\]
\item for every real $c<(128(\sqrt2-1)-1)/(2\pi)$ there is $T_0\in\R$ such that for every real
$T\ge T_0$
\[
c\,T\log T\le\#\{\rho\in\C:\ 0<\Re\rho<1,\ 0<\Im\rho\le T,\ \zeta(\rho)\ne0,\ \ordN_\rho g=1\}.
\]
\end{enumerate}
\end{corollary}

\begin{proof}
Let $X=(L,t,\Lambda)$ be the auxiliary triple of the proof of \cref{thm:A}(a), whose zeros satisfy
$\Re s=1/2$ and are simple, and take $F=F_X$, $G=G_X$, $g=g_X$ and this $\Lambda$; then (i) to (v)
hold, and $\Lambda$ is entire (\cref{prop:aux-exists}). Put $a=128(\sqrt2-1)/(2\pi)>0$.

The counted points. Let $\rho\in\C$ with $\Re\rho>0$ and $\Im\rho>0$. Then $\rho\ne1$, and by
\cref{prop:construction-orders} and the simplicity of the zeros of $\Lambda$,
$\ordN_\rho g=128\,\ordN_\rho\zeta+1$ if $\Lambda(\rho)=0$ and $\ordN_\rho g=128\,\ordN_\rho\zeta$
otherwise. Since every zero of $\Lambda$ has real part $1/2$, the set in (b) is the set
$Z_\Lambda(T)$ of zeros $\rho$ of $\Lambda$ with $0<\Im\rho\le T$, and the set in (c) is the set of
$\rho\in Z_\Lambda(T)$ with $\zeta(\rho)\ne0$. These sets are finite, since $\Lambda$ is entire,
$\Lambda(1)\ne0$, and $Z_\Lambda(T)$ lies in the closed disc of radius $T+1$ about $0$; for the same
reason the set on the right of (a) is finite.

(a) For $U<0$ both sides are $0$. Let $U\ge0$. A zero $\rho$ of $g$ with $t_0\le\Im\rho\le t_0+U$ is
not real; since $L^{-s}$ and $\Gamma(\lz s+1)^{-1}$ do not vanish off the real axis, the definition
of $g_X$ in \cref{prop:construction-selberg} makes $\rho$ a zero of $\xi$, hence of $\zeta$ because
$2\xi(s)=s(s-1)\Lz(s)$, or a zero of $\Lambda$; in both cases $\Re\rho>0$ (\cref{sec:zeta}). The
zeros of $\zetaone$ in this window are those of $\zeta$, with the same orders. Summing the identity
of the previous paragraph over the finitely many zeros of $\zeta$ and of $\Lambda$ in the window, each
zero of $\Lambda$ contributing $1$, gives (a).

The windows. By \cref{thm:v-gap-one}(iv), applied to $g$, with $\dG{G_X}=128\sqrt2$
(\cref{thm:A}(c)), and to $\zetaone$, with $\dG{G_\zeta}=1$, as in the proof of
\cref{prop:zero-count-sharp}, and by (a), there are $C$ and $T_1\ge2$ such that for all real $t_0$
and $U$ with $T_1\le t_0$ and $1\le U\le t_0$ the number $W(t_0,U)$ of zeros of $\Lambda$ with
$t_0\le\Im\rho\le t_0+U$ satisfies
\[
\abs{W(t_0,U)-a\,U\log t_0}\le C\,(U+\log t_0).
\]

(b) Let $T\ge T_1$, and let $K\in\N$ with $T_1\le T/2^K\le2T_1$. The interval $(0,T]$ is covered by
$(0,T/2^K]$ and the windows $[t_k,2t_k]$ with $t_k=T/2^{k+1}$, $k<K$, so
$\#Z_\Lambda(T)\le\#Z_\Lambda(2T_1)+\sum_{k<K}W(t_k,t_k)$. With $\log t_k\le\log T$,
$\sum_{k<K}t_k\le T$ and $K\le\log T/\log2$, this gives $\#Z_\Lambda(T)\le aT\log T+D_1T$ for all
$T\ge T_1$, with $D_1$ independent of $T$. The windows $[t_k,2t_k-1]$, $k<K$, are disjoint subsets of
$(0,T]$, so $\sum_{k<K}W(t_k,t_k-1)\le\#Z_\Lambda(T)$. With $\log t_k=\log T-(k+1)\log2$,
$\sum_{k<K}t_k=T(1-2^{-K})\ge T-2T_1$ and $\sum_{k<K}(k+1)t_k\le2T$, the lower bounds of the windows
sum to at least $aT\log T-D_2T$ for all $T\ge T_1$, with $D_2$ independent of $T$. This is (b).

(c) For $c\le0$ the inequality holds for every $T\ge1$, since $T\log T\ge0$. The number of elements of
$\ZZ T$ is at most the sum of the orders $\ordN_\rho\zeta$ over $\ZZ T$ (\cref{sec:zeta}), and the
covering argument of (b), applied to $\zetaone$ alone, bounds this sum by $T\log T/(2\pi)+D_3T$ for
all large $T$. Hence the set in (c) has at least $\#Z_\Lambda(T)-\#\ZZ T\ge
\bigl(a-1/(2\pi)\bigr)T\log T-(D_2+D_3)T$ elements for all large $T$, and
$a-1/(2\pi)=(128(\sqrt2-1)-1)/(2\pi)>c$.
\end{proof}

\section{Factors of \texorpdfstring{$F$}{F} and the proof of \texorpdfstring{\cref{thm:B}}{Theorem 1.3}}\label{sec:factors}

This section proves \cref{thm:B}. Let $F$, $G$, $g$ be as in \cref{thm:A}(a). Every factor $b\ne\one$ of
$F$ in $\Sel$ inherits the zeros of its numerators in $\Re s<0$ from $g$, hence has gamma weights
$1/(k\sqrt2)$ with integers $k\ge1$ and an irrational degree, which the gaps of \cref{thm:v-gap-one}
push above $2$. Since $\dG G=128\sqrt2<182$, a factorisation of $F$ into primitive functions has at
most $90$ factors (\cref{prop:factor-degree}), so at a zero of $\zeta$ the $128$-fold vanishing of
$g$ cannot be carried by simple zeros of the factors alone (\cref{lem:sum-order}). The count of the
zeros of $\zeta$ in \cref{prop:zero-count-sharp} and a pigeonhole argument over the factors conclude.

\begin{proposition}\label{prop:factor-degree}
In (i) to (vi) let $F$ be an arithmetic function with the functional equation $(G,m,g)$, and suppose
that for every $s\in\C$ with $\Re s<0$, $g(s)=0$ if and only if $s=-n\sqrt2$ for some $n\in\N$ with
$n>0$; in (i) to (iii) let moreover $b,c\in\Sel$ with $F=b*c$ and $b\ne\one$.
\begin{enumerate}[label=(\roman*)]
\item $\deg b>2$, and $\deg b$ is irrational;
\item for every functional equation $(G_b,m_b,g_b)$ of $b$ and every $s\in\C$ with $\Re s<0$ and
$g_b(s)=0$, there is $n\in\N$ with $n>0$ and $s=-n\sqrt2$;
\item for every functional equation $(G_b,m_b,g_b)$ of $b$ and every $j\in\{1,\dots,n_{G_b}\}$, there
are $k,a\in\N$ with $k>0$ such that the weight $\lambda_j$ and the shift $\mu_j$ of $G_b$ are
$\lambda_j=1/(k\sqrt2)$ and $\mu_j=a/k$;
\item $F\ne\zetaA*b$ for every $b\in\Sel$;
\item if $F\in\Sel$, $n_G=128$ and $\lambda_j=1/\sqrt2$ for every $j$, then for every $h\in\N$ and all
primitive arithmetic functions $P_1,\dots,P_h$ with $P_1*\dots*P_h=F$, we have $h\le90$;
\item if $F\in\Sel$, $n_G=128$ and $\lambda_j=1/\sqrt2$ for every $j$, then every functional equation
$(G',m',g')$ of $F$ has a weight $\lambda_j$ of $G'$ with $\lambda_j\ne1/2$;
\item for every auxiliary triple $X=(L,t,\Lambda)$, $c_X=\cmult t\notin\Sel$.
\end{enumerate}
\end{proposition}

\begin{proof}
(ii) Let $(G_b,m_b,g_b)$ be a functional equation of $b$, and let $s\in\C$ with $\Re s<0$ and
$g_b(s)=0$. Since $c\in\Sel$, it has a functional equation $(G_c,m_c,g_c)$. By the dictionary of
\cref{app:lean} both functional equations hold in the strict sense, and by the product of
functional equations in \cref{sec:selberg}, $\Dser Fz$ has sum
$g_b(z)g_c(z)/(z-1)^{m_b+m_c}$ for $\Re z>1$, with $g_bg_c$ entire, and the facts on numerators
in \cref{sec:selberg} give
\[
g(z)\,(z-1)^{m_b+m_c}=g_b(z)\,g_c(z)\,(z-1)^m\qquad(z\in\C).
\]
At $z=s$ the right-hand side vanishes, and $(s-1)^{m_b+m_c}\ne0$ because $\Re s<0<1$. Hence
$g(s)=0$, and the hypothesis on $g$ gives $n>0$ with $s=-n\sqrt2$.

(iii) As in the opening of \cite[Section~12.2, p.~40]{GuIskander2026Selberg}, two consecutive
negative poles of a gamma factor determine its weight and shift. Let $(G_b,m_b,g_b)$ be a functional
equation of $b$, fix $j$, and write $\lambda=\lambda_j>0$
and $\mu=\mu_j$, so that $\Re\mu\ge0$. For $\nu\in\N$ with $\nu>0$ put $s_\nu=-(\mu+\nu)/\lambda$. Then
$\lambda s_\nu+\mu=-\nu$ is a pole of $\Gamma$, and $\Re s_\nu=-(\Re\mu+\nu)/\lambda<0$. By the
dictionary of \cref{app:lean}, $(G_b,m_b,g_b)$ is a functional equation of $b$ in the
strict sense, and by the reflection formula of \cref{sec:selberg}, $g_b$ vanishes at every point of $\Re s<0$ at which a
factor $\Gamma(\lambda_js+\mu_j)$ of $\gf{G_b}$ has a pole; so $g_b(s_\nu)=0$ for every $\nu>0$. By
(ii) there are $n_1,n_2\in\N$ with $s_1=-n_1\sqrt2$ and $s_2=-n_2\sqrt2$. Since
$s_1-s_2=\bigl(-(\mu+1)+(\mu+2)\bigr)/\lambda=1/\lambda$,
\[
(n_2-n_1)\sqrt2=1/\lambda>0
\]
as real numbers. Hence $n_1<n_2$, and $k=n_2-n_1>0$ satisfies $\lambda=1/(k\sqrt2)$. Then
$\mu+1=-\lambda s_1=n_1\sqrt2\lambda=n_1/k$, so $\mu=(n_1-k)/k$ is real, and $\Re\mu\ge0$ gives
$a=n_1-k\in\N$ with $\mu=a/k$.

(i) Since $b\in\Sel$, it has a functional equation $(G_b,m_b,g_b)$, and $\deg b=\dG{G_b}$ by the
degree fact of \cref{sec:selberg}. By (iii) there are integers $k_j\ge1$ with $\lambda_j=1/(k_j\sqrt2)$
for $j=1,\dots,n_{G_b}$, and, using $2=\sqrt2\cdot\sqrt2$,
\[
\dG{G_b}=2\sum_{j=1}^{n_{G_b}}\frac1{k_j\sqrt2}=\sqrt2\,q,\qquad q=\sum_{j=1}^{n_{G_b}}\frac1{k_j}\in\Q.
\]
By the dictionary of \cref{app:lean}, $b\in\Mem$, $b(1)=1$ and $b$ has the functional
equation $(G_b,m_b,g_b)$ in the strict sense; since $b\ne\one$, \cref{thm:v-gap-one}(i) gives
$\deg b\ge1$, and \cref{thm:v-gap-one}(ii) gives that it is not the case that $1<\dG{G_b}=\deg b<2$. From $\deg b\ge1$ we get $q\ne0$, so $\deg b=\sqrt2\,q$ is
irrational; in particular $\deg b\ne1$ and $\deg b\ne2$. Together with the gap this leaves
$\deg b>2$.

(iv) If $F=\zetaA*b$ with $b\in\Sel$, then, since $\zetaA\in\Sel$ and $\zetaA\ne\one$
(\cref{sec:zeta}), (i) with $\zetaA$ in place of $b$ and $b$ in place of $c$ gives $\deg\zetaA>2$,
whereas $\deg\zetaA=1$ (\cref{sec:zeta}).

(v) Each $P_i$ lies in $\Sel$ and $P_i\ne\one$, and $c_i=\prod_{l\ne i}P_l\in\Sel$ because $\Sel$ is
closed under products (\cref{sec:selberg} and the dictionary of \cref{app:lean}); since
$F=P_i*c_i$, (i) gives $\deg P_i>2$. By the degree fact of \cref{sec:selberg}, the degree is additive and $\deg F=\dG G=
2\cdot128/\sqrt2=128\sqrt2$. Hence $2h\le\sum_{i=1}^h\deg P_i=128\sqrt2$, and since
$(71/50)^2>2$, $2h<128\cdot71/50<182$, so $h\le90$.

(vi) As in (v), $\deg F=128\sqrt2$, while $\deg\one=0$ (\cref{sec:selberg}); so $F\ne\one$, and
$F=F*\one$ with $\one\in\Sel$ (\cref{sec:selberg}). By (iii) with $b=F$ and $c=\one$, every weight of $G'$ is $1/(k\sqrt2)$ with $k\in\N$, $k>0$, which is not
$1/2$ since $\sqrt2$ is irrational. Finally $n_{G'}>0$, since $\dG{G'}=\deg F>0$.

(vii) Suppose $c_X\in\Sel$. Then $b=\zetaA^{127}*c_X\in\Sel$, because $\zetaA^{127}\in\Sel$ and $\Sel$
is closed under products (\cref{sec:selberg} and the dictionary of \cref{app:lean}), and
$F_X=\zetaA^{128}*c_X=\zetaA*b$. By \cref{prop:construction-selberg}, $F_X$ has the functional
equation $(G_X,128,g_X)$ and $g_X$ satisfies the hypothesis on the zeros in $\Re s<0$; so (iv),
applied to $F_X$, gives $F_X\ne\zetaA*b$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:sum-order}
Let $F\in\Sel$ have the functional equation $(G,m,g)$,
where $n_G=128$ and $\lambda_j=1/\sqrt2$ for every $j$. Suppose that
$128\,\ordN_\rho\zeta\le\ordN_\rho g$ for every $\rho\in\C$ with $\zeta(\rho)=0$ and $0<\Re\rho<1$, and
that for every $s\in\C$ with $\Re s<0$, $g(s)=0$ if and only if $s=-n\sqrt2$ for some $n\in\N$ with
$n>0$. Let $h\in\N$, let $P_1,\dots,P_h$ be primitive arithmetic functions with $P_1*\dots*P_h=F$, and
let $P_i$ have the functional equation $(G_i,m_i,g_i)$ for $i=1,\dots,h$.
\begin{enumerate}[label=(\roman*)]
\item For every $\rho\in\C$ with $\zeta(\rho)=0$ and $0<\Re\rho<1$,
\[
128\,\ordN_\rho\zeta-(h-1)\le\sum_{\substack{1\le i\le h\\ \ordN_\rho g_i\ge2}}\ordN_\rho g_i
\qquad\text{and}\qquad
39\,\ordN_\rho\zeta\le\sum_{\substack{1\le i\le h\\ \ordN_\rho g_i\ge2}}\ordN_\rho g_i .
\]
\item For every $T\in\R$,
\[
39\sum_{\rho\in\ZZ T}\ordN_\rho\zeta\le\sum_{i=1}^h\ \sum_{\substack{\rho\in\ZZ T\\ \ordN_\rho g_i\ge2}}\ordN_\rho g_i .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
By \cref{prop:factor-degree}(v), $h\le90$. (i) Let $\zeta(\rho)=0$ and $0<\Re\rho<1$; then
$\rho\ne1$. Since $\Dser{P_1*\dots*P_h}z$ has sum $g(z)/(z-1)^m$ for $\Re z>1$, the additivity of
orders over products and the finiteness of the orders of numerators (\cref{sec:selberg}) give
$\ordN_\rho g=\sum_{i=1}^h\ordN_\rho g_i$. Put $\mu=\ordN_\rho\zeta$; then $\mu\ge1$ by
\cref{sec:zeta}, and $128\mu\le\ordN_\rho g$ by hypothesis. Since $128\mu>90\ge h$, some index has
$\ordN_\rho g_i\ge2$, so at most $h-1$ indices have $\ordN_\rho g_i\le1$, and they contribute at most
$h-1$. This gives the first inequality of (i), and $128\mu-(h-1)\ge128\mu-89\ge39\mu$ gives the
second.

(ii) Every $\rho\in\ZZ T$ satisfies $\zeta(\rho)=0$ and $\Im\rho>0$, hence $0<\Re\rho<1$ by
\cref{sec:zeta}. Summing the second inequality of (i) over the finite set $\ZZ T$ (\cref{sec:zeta})
and exchanging the two finite sums gives (ii).
\end{proof}

\begin{proof}[Proof of \cref{thm:B}]
Let $F$, $G$ and $g_F$ be as in \cref{thm:A}(a), with $g_F$ in place of $g$. Since
$F\in\Sel\subseteq\Mem$ (\cref{app:lean}), \cref{thm:v-gap-one}(iii) gives $h\in\N$ and
$P_1,\dots,P_h$, each primitive in $\Mem$, with $P_1*\dots*P_h=F$; by the facts on membership in
\cref{sec:selberg} and the dictionary of \cref{app:lean} each $P_i$ is primitive and lies in $\Sel$.
Choose for every $i$ a functional equation $(G_i,m_i,g_i)$ of $P_i$. By \cref{prop:factor-degree}(v),
$h\le90$, and \cref{lem:sum-order} applies. For $T\in\R$ put
\[
S_i(T)=\sum_{\substack{\rho\in\ZZ T\\ \ordN_\rho g_i\ge2}}\ordN_\rho g_i\ \ge0 .
\]

The choice of one factor. Put $K=13/(60\pi)$, so that $39/(2\pi)=90K$. By \cref{lem:sum-order}(ii)
and \cref{prop:zero-count-sharp}, for every $\varepsilon>0$ there is $T_\varepsilon$ with
$\sum_{i=1}^hS_i(T)\ge90(1-\varepsilon)K\,T\log T$ for all $T\ge T_\varepsilon$. First $h>0$:
otherwise the left-hand side is $0$, while the right-hand side is positive for $T>1$. Suppose that for
every $i$ there are $c_i<K$ and $T_i$ with $S_i(T)<c_iT\log T$ for all $T\ge T_i$. Let
$c=\max(0,\max_ic_i)<K$ and choose $\varepsilon>0$ with $c<(1-\varepsilon)K$. For
$T\ge\max(3,T_\varepsilon,\max_iT_i)$ we have $T\log T>0$ and, since $h\le90$,
\[
\sum_{i=1}^hS_i(T)<h\,c\,T\log T\le90(1-\varepsilon)K\,T\log T\le\sum_{i=1}^hS_i(T),
\]
a contradiction. Hence there is an index $i_0$ such that for every real $c<K$ the inequality
$c\,T\log T\le S_{i_0}(T)$ holds for arbitrarily large real $T$. Put $P=P_{i_0}$, $m=m_{i_0}$ and
$g=g_{i_0}$. Then $P$ is primitive, $g$ is entire, and $\Dser Ps$ has sum $g(s)/(s-1)^m$ for
$\Re s>1$ (\cref{def:selberg}). The sum in (i) is a finite-support sum whose index set is a subset of
$\ZZ T$, so it equals $S_{i_0}(T)$, and (i) holds.

The shape of $P$. Let $c=\prod_{l\ne i_0}P_l$; then $c\in\Sel$ because $\Sel$ is closed under products
(\cref{sec:selberg}), $F=P*c$, $P\in\Sel$ and $P\ne\one$. \Cref{prop:factor-degree}(i) to (iii), applied with
the functional equation $(G,128,g_F)$ of $F$ and \cref{thm:A}(a)(v), give that $\deg P>2$ and $\deg P$ is
irrational, that every numerator of $P$ vanishes in $\Re s<0$ only at points $-n\sqrt2$ with $n>0$,
and that every weight and every shift of every gamma factor of $P$ have the forms $1/(k\sqrt2)$ and
$a/k$ with $k,a\in\N$, $k>0$; these are (ii), (iii) and (iv). In particular $P\ne\zetaA$, since $\deg\zetaA=1$ (\cref{sec:zeta}).

Infinitely many multiple zeros. Suppose that the set
$Z=\{\rho\in\C:\zeta(\rho)=0,\ \Im\rho>0,\ \ordN_\rho g\ge2\}$ is finite, and put
$M=\sum_{\rho\in Z}\ordN_\rho g$. The sum in (i) is a sum of non-negative terms over a subset of $Z$,
so by (i) with $c=K/2>0$ there are arbitrarily large $T$ with $K\,T\log T/2\le M$, which is
impossible since $T\log T\to\infty$. Hence $Z$ is infinite, which is (v).
\end{proof}

\section{The zeros of \texorpdfstring{$\zeta$}{zeta} and an explicit formula}\label{sec:explicit}


This section shows that $\ZZ T$ has at least $(1-\varepsilon)\frac T{2\pi}\log T$ elements counted
with multiplicity for large $T$ (\cref{prop:zero-count-sharp}), and proves the explicit formula
(\cref{thm:explicit-formula}), which expresses a smoothed sum over the zeros of $\zeta$ by a sum over
prime powers up to a remainder bounded uniformly in the height; both are used for \cref{thm:D}. For
$f\colon\C\to\C$ and $s\in\C$ we write $\frac{f'}f(s)=f'(s)/f(s)$, with $f'$ as in
\cref{sec:libraries-zeros}; it is $0$ where $f(s)=0$, since $z/0=0$ (\cref{app:lean}).

\begin{proposition}\label{prop:zero-count-sharp}
For real $T$ let $N(T)=\sum_{\rho\in\ZZ T}\ordN_\rho\zeta$. For every real $\varepsilon>0$ there is
$T_1\in\R$ such that for every real $T\ge T_1$
\[
(1-\varepsilon)\,\frac T{2\pi}\log T\le N(T).
\]
\end{proposition}

\begin{proof}
The Riemann--von Mangoldt formula \cref{thm:v-gap-one}(iv), applied to $\zetaA$, which has
$\zetaA(1)=1$, the functional equation $(G_\zeta,1,\zetaone)$ in the strict sense with $\dG{G_\zeta}=1$
and, being in $\Sel$, an Euler product in the strict sense (\cref{sec:zeta} and \cref{app:lean}),
gives $C$ and $T_0$ with
$\abs{\zin{\zetaone}{t_0}U-\frac1{2\pi}U\log t_0}\le C(U+\log t_0)$ for $T_0\le t_0$ and $1\le U\le t_0$,
where $\zin{\zetaone}{t_0}U$ counts the zeros of $\zetaone$ with $t_0\le\Im\rho\le t_0+U$ with multiplicity
(\cref{app:lean}). Take $K\in\N$ with $2^{-K}<\varepsilon/2$, and for $k<K$ let $t_k=T/2^{k+1}$. The windows $[t_k,2t_k-1]$ are disjoint subsets of
$(0,T]$, and a zero of $\zetaone$ in one of them is a point of $\ZZ T$ of the same multiplicity, so for
large $T$ the counts $\zin{\zetaone}{t_k}{t_k-1}$, $k<K$, sum to at most $N(T)$. With
$\log t_k=\log T-(k+1)\log2$, $\sum_{k<K}t_k=T(1-2^{-K})$ and
$\sum_{k<K}(k+1)t_k\le2T$ this gives
$N(T)\ge\frac1{2\pi}\bigl(T(1-2^{-K})\log T-2T\log2-K\log T\bigr)-\abs C(T+K\log T)$, and the error
terms are at most $\frac\varepsilon2\cdot\frac T{2\pi}\log T$ for large $T$.
\end{proof}

The kernel and the prime sum. For $w\in\C$ let $K(w)=1/\bigl((w+\frac12)(\frac32-w)\bigr)$, for real
$y>0$ let $W(y)=\min(y^{-1/2},y^{3/2})$, and for real $x>0$ and $t$ and for $z\in\C$ let
$p_t=-\frac12+it$,
\[
\phi_{x,t}(z)=x^{z-it}K(z-it),\qquad H_{x,t}(z)=-\frac{\zeta'}\zeta(z)\,\phi_{x,t}(z),\qquad
\mathcal D(x,t)=\sum_{n\ge1}\vM(n)\,W(x/n)\,n^{-it}.
\]
For $z\in\C$ let $\psi_2(z)=\frac12\bigl(\psi(z/2)+\psi((1-z)/2)\bigr)$, and for real $\sigma$ let
$V(\sigma)=\sum_{n\ge1}\vM(n)n^{-\sigma}$, which is $0$ where the series diverges (\cref{app:lean}).
Let $C_{\mathrm{dg}}=\sum_{n\in\N}(\frac12+n)^{-2}$, $C_{\mathrm{st}}=C_{\mathrm{dg}}+10+\pi/2$ and
$C_{\mathrm{ld}}=V(\frac32)+\log\pi+2C_{\mathrm{st}}$, for real $v$ let
$M(v)=\bigl(V(\frac74)+4C_{\mathrm{st}}+\log(1+\abs v)\bigr)\,16/(1+v^2)$, and let
$C_E=\frac1{2\pi}\int_\R M(v)\,dv$.

The zero sums. For $\rho\in\C$ let $w(\rho)=\ordN_\rho\zeta$ if $0<\Re\rho<1$ and $w(\rho)=0$
otherwise, and for real $u$ let $k(u)=1/(1+u^2)$. For real $x>0$, $t$ and $T$ let
\[
Z_\rho(x,t)=w(\rho)\,x^{i\Im\rho}\,k(t-\Im\rho),\qquad
\Sigma(x,t)=\sum_{\rho\in\C}Z_\rho(x,t),\qquad
\Sigma_T(x,t)=\sum_{\rho\in\ZZ T}Z_\rho(x,t),
\]
where the first sum is the sum of the family $(Z_\rho(x,t))_{\rho\in\C}$, $0$ if this family is not
summable (\cref{app:lean}), and the second is finite (\cref{sec:zeta}). The window count of
\cite{FireflySentinelSelbergLean} gives a real $A_{\mathrm w}\ge0$, fixed once and for all, such that for
every real $H\ge0$, every finite multiset $S$ of points $\rho$ with $\Re\rho=\frac12$ and
$\abs{\Im\rho}\le H$ in which every $\rho$ has multiplicity at most $\ord_\rho\zeta$, and every real
$\tau$, at most $A_{\mathrm w}\log(H+4)$ elements of $S$, counted with multiplicity, satisfy
$\abs{\Im\rho-\tau}\le\frac12$. Let $C_{\mathrm j}=\sum_{j\in\N}(1+j)^{-9/8}$,
$C_{\mathrm z}=36A_{\mathrm w}C_{\mathrm j}$, and for real $T$ and $t$ let
$B(T,t)=C_{\mathrm z}\log(T+6)\bigl((1+\abs t)^{-3/4}+(1+\abs{t-T})^{-3/4}\bigr)$.

The proof of \cref{thm:explicit-formula} integrates $H_{x,t}$ around a rectangle and lets its height
tend to infinity along good heights: the line $\Re z=\frac54$ produces $\mathcal D(x,t)$, the zeros
produce $\Sigma(x,t)$, and the line $\Re z=-\frac34$ is small. It has five steps.

Step 1: the logarithmic derivative. By the Riemann hypothesis (\cref{thm:v-rh}) every zero $s$ of
$\zeta$ with $\Im s\ne0$ has $\Re s=\frac12$, and $\zeta(s)\ne0$ for $-2<\Re s\le0$ (Mathlib) and for
$\Re s\ge1$. For $z\ne0,1$ such that $z/2$ and $(1-z)/2$ are not poles of $\Gamma$ and
$\zeta(z)\zeta(1-z)\ne0$, the derivative of the functional equation $\Lz(1-s)=\Lz(s)$, with
$\Lz=\GR\zeta$ and $\frac{\GR'}{\GR}(s)=-\frac12\log\pi+\frac12\psi(s/2)$, gives
\[
-\frac{\zeta'}\zeta(z)=\frac{\zeta'}\zeta(1-z)-\log\pi+\psi_2(z).
\]
For real $\sigma>1$ and $\Re s\ge\sigma$, $\abs{\frac{\zeta'}\zeta(s)}\le V(\sigma)$, from the absolutely
convergent series $-\frac{\zeta'}\zeta(s)=\sum_{n\ge1}\vM(n)n^{-s}$ (Mathlib). The series of $\psi$
\cite{PNTplus} gives $\abs{\Im\psi(z)}\le1+\pi/2$ for $\Re z\ge\frac12$: with $y=\Im z$, the first term
is at most $1$ in absolute value, and the others have sum at most
$\int_0^\infty\abs y/(u^2+y^2)\,du\le\pi/2$. With the bound
$\abs{\Re\psi(z)-\log\abs z}\le C_{\mathrm{dg}}$ for $\Re z\ge\frac12$ (\cref{sec:selberg}) and
$\psi(w)=\psi(w+1)-1/w$, it gives, for $-\frac34\le\Re z\le\frac74$, $\abs z\ge\frac12$ and
$\abs{1-z}\ge\frac12$,
\[
\Bigl\lvert\Re\psi_2(z)-\tfrac12\log\bigl(1+(\Im z/2)^2\bigr)\Bigr\rvert\le C_{\mathrm{st}},\qquad
\abs{\Im\psi_2(z)}\le C_{\mathrm{st}}.
\]
At $z=p_t$, with $\frac12\log(1+(y/2)^2)\le\log(\abs y+2)$ and $\Re(1-p_t)=\frac32$, these give
$\abs{\frac{\zeta'}\zeta(p_t)}\le\log(\abs t+2)+C_{\mathrm{ld}}$ for every real $t$.

Step 2: sums over the zeros. If $w(\rho)\ne0$, then $\zeta(\rho)=0$ and $0<\Re\rho<1$, hence
$\Re\rho=\frac12$ by Step 1, and $w(\rho)=\ordN_\rho\zeta$; and $w(\rho)=\ordN_\rho\zeta$ for
$\rho\in\ZZ T$. Let $S\subset\C$ be finite, $t$ real and $u\ge0$, with $\abs{\Im\rho-t}\ge u$ for
every $\rho\in S$ with $w(\rho)\ne0$. Splitting $S$ into the layers $j=\lfloor\abs{\Im\rho-t}\rfloor$,
each covered by two windows of the window count with $H=\abs t+j+1$, and using
$k(t-\Im\rho)\le2(1+u)^{-3/4}(1+j)^{-5/4}$ and $\log(\abs t+j+5)\le9\log(\abs t+6)(1+j)^{1/8}$, one
obtains
\[
\sum_{\rho\in S}w(\rho)\,k(t-\Im\rho)\le C_{\mathrm z}\log(\abs t+6)\,(1+u)^{-3/4},
\]
and the same with $\log(H+4)$ in place of $\log(\abs t+6)$ if moreover $H\ge0$ and
$\abs{\Im\rho}\le H$ for these $\rho$. Since $\abs{Z_\rho(x,t)}=w(\rho)k(t-\Im\rho)$, the family
$(Z_\rho(x,t))_{\rho\in\C}$ is summable, the sum over the $\rho\notin S$ is bounded in the same way,
and $t\mapsto\Sigma(x,t)$ and $t\mapsto\Sigma_T(x,t)$ are continuous (for $\Sigma$ by the Weierstrass
test with $k(t-\gamma)\le2(1+a^2)k(\gamma)$ for $\abs t\le a$). Applied with $S=\ZZ T$ and
$u=\min(t,T-t)$ for $0\le t\le T$, and otherwise with $H=T$ and $u$ the distance from $t$ to
$[0,T]$, these bounds give, for real $x>0$, $T>0$ and $t$,
\[
\abs{\Sigma_T(x,t)-\one_{[0,T]}(t)\,\Sigma(x,t)}\le B(T,t).
\]

Step 3: residues and the rectangle. For real $T$ let $R_T$ be the set of $s$ with
$-\frac34\le\Re s\le\frac54$ and $\abs{\Im s}\le T$, and let $Z^\square_T$ be the set of zeros of
$\zeta$ in $R_T$; it is finite, since $R_T$ is compact and the zeros of $\zeta$ have no accumulation
point in $\C$. Let $x>0$ and $t$ be real. The function $\phi_{x,t}$ is analytic at every $s\ne p_t$
with $\Re s<\frac32$, since $K(z-it)=\frac{1/(3/2-(z-it))}{z-p_t}$, and $\frac{\zeta'}\zeta$ is analytic
wherever $s\ne1$ and $\zeta(s)\ne0$. Each of the points $1$, $p_t$ and $\rho$ with $\rho\ne1,p_t$ and
$\Re\rho<\frac32$ is at most a simple pole of $H_{x,t}$, and the following limits compute the
residues, including the value zero in the removable case: $\phi_{x,t}(1)$ at $1$, from
$\frac{\zeta'}\zeta=\frac{\zetaone'}{\zetaone}-\frac1{z-1}$ with $\zetaone(1)\ne0$;
$-\frac{\zeta'}\zeta(p_t)\,x^{-1/2}/2$ at $p_t$; and $-\ordN_\rho\zeta\cdot\phi_{x,t}(\rho)$ at $\rho$,
from the local form $\frac{\zeta'}\zeta(z)=\ordN_\rho\zeta/(z-\rho)+\tilde g(z)$ with $\tilde g$
analytic at $\rho$ \cite{FireflySentinelSelbergLean}. If $\Re\rho=\frac12$, then
$\phi_{x,t}(\rho)=x^{1/2-it}x^{i\Im\rho}k(t-\Im\rho)$. Let now $\abs t+1<T$, and suppose that
$\zeta$ does not vanish on the horizontal sides of $R_T$. By Step 1, $H_{x,t}$ is analytic on the
vertical sides, and a point of $Z^\square_T$ has $\Re\rho=\frac12$ and $w(\rho)=\ordN_\rho\zeta$, so
the residue theorem for rectangles of \cite{PNTplus} gives
\[
\oint_{\partial R_T}H_{x,t}=2\pi i\Bigl(\phi_{x,t}(1)-\frac{\zeta'}\zeta(p_t)\,\frac{x^{-1/2}}2
-x^{1/2-it}\sum_{\rho\in Z^\square_T}Z_\rho(x,t)\Bigr),
\]
where the left-hand side is the sum of the integrals over the four sides, oriented anticlockwise.

Step 4: the limit. There is $C>0$ such that every real $X\ge4$ has a $T\in[X,X+1]$ with $\zeta(s)\ne0$
and $\abs{\frac{\zeta'}\zeta(s)}\le C(X+4)$ whenever $-\frac34\le\Re s\le\frac54$ and $\abs{\Im s}=T$: for
$\frac14\le\Re s\le\frac34$ by the good heights of \cite{FireflySentinelSelbergLean}, which under the
Riemann hypothesis give such $T$ with the bound $C\log^2(X+4)$, and $\log^2y\le4y$; for
$\frac34<\Re s\le\frac54$ by the bound $C\log\abs{\Im s}/\delta$ of \cite{FireflySentinelSelbergLean}
at distance at least $\delta=\frac14$ from the zeros on the critical line; and for $\Re s<\frac14$ by
the functional equation and the bounds of Step 1. Let $x\ge1$ and $t$ be real, and suppose that
$y\mapsto H_{x,t}(\frac54+iy)$ and $y\mapsto H_{x,t}(-\frac34+iy)$ are integrable on $\R$. Apply Step 3
at such heights $T_n$ for $X_n=n+\abs t+4$ and let $n\to\infty$: since $\abs{K(w)}\le1/(\Im w)^2$ for
$\Im w\ne0$, the horizontal sides are at most $2C(X_n+4)x^{5/4}/(T_n-\abs t)^2\to0$, and
$\sum_{\rho\in Z^\square_{T_n}}Z_\rho(x,t)\to\Sigma(x,t)$ by Step 2 with $u=T_n-\abs t$, since a $\rho$
outside $Z^\square_{T_n}$ with $w(\rho)\ne0$ has $\abs{\Im\rho}>T_n$. Hence
\[
i\Bigl(\int_\R H_{x,t}\bigl(\tfrac54+iy\bigr)\,dy-\int_\R H_{x,t}\bigl(-\tfrac34+iy\bigr)\,dy\Bigr)
=2\pi i\Bigl(\phi_{x,t}(1)-\frac{\zeta'}\zeta(p_t)\,\frac{x^{-1/2}}2-x^{1/2-it}\,\Sigma(x,t)\Bigr).
\]

Step 5: the Mellin kernel. For real $y>0$, $0<W(y)\le1$, with $W(y)=y^{-1/2}$ for $y\ge1$ and
$W(y)=y^{3/2}$ for $y\le1$. If $\abs{\Re w+\frac12}\ge\frac14$ and $\abs{\frac32-\Re w}\ge\frac14$,
then $\abs{K(w)}\le16/(1+(\Im w)^2)$, since $\abs{w+\frac12}^2$ and $\abs{\frac32-w}^2$ are then at
least $(1+(\Im w)^2)/16$; so $v\mapsto K(\sigma+iv)$ is continuous and integrable on $\R$ for such
real $\sigma$, and $\abs{K(1-it)}\le16/(1+t^2)$. Integrating the powers $u^{s-1/2}$ and $u^{s-5/2}$
on $(0,1]$ and on $(1,\infty)$, with $K(s)=\frac12\bigl(\frac1{s+1/2}+\frac1{3/2-s}\bigr)$, shows that
$K(s)$ is the Mellin transform $\int_0^\infty u^{s-1}f(u)\,du$ of $f(u)=\frac12W(u^{-1})$ for
$-\frac12<\Re s<\frac32$ and of $f(u)=\frac12\bigl(\min(u^{-3/2},u^{1/2})-u^{1/2}\bigr)$ for
$\Re s<-\frac12$, functions of $u>0$; the Mellin inversion theorem of Mathlib on the lines
$\Re s=\frac54$ and $\Re s=-\frac34$ then gives
\[
\int_\R u^{-(5/4+iv)}K\bigl(\tfrac54+iv\bigr)\,dv=\pi W(u^{-1})\quad(u>0),\qquad
\int_\R u^{-(-3/4+iv)}K\bigl(-\tfrac34+iv\bigr)\,dv=0\quad(0<u\le1).
\]

\begin{theorem}\label{thm:explicit-formula}
For all real $x\ge1$ and $t$,
\[
\Bigl\lvert\Sigma(x,t)-\Bigl(-\tfrac12x^{-1/2+it}\mathcal D(x,t)
+\tfrac12x^{-1+it}\Bigl(-\frac{\zeta'}\zeta(p_t)\Bigr)\Bigr)\Bigr\rvert
\le\frac{16x^{1/2}}{1+t^2}+C_Ex^{-5/4}.
\]
\end{theorem}

\begin{proof}
On $\Re z=\frac54$ insert $-\frac{\zeta'}\zeta(z)=\sum_{n\ge1}\vM(n)n^{-z}$, where
$\abs{\vM(n)n^{-z}}=\vM(n)n^{-5/4}$, and integrate termwise, as the bound for $K$ of Step 5 allows;
after $y=v+t$ the term $n$ is $\pi\vM(n)W(x/n)n^{-it}$ by Step 5 with $u=n/x$, so
$y\mapsto H_{x,t}(\frac54+iy)$ is integrable with integral $\pi\mathcal D(x,t)$. On $\Re z=-\frac34$,
the functional equation of Step 1 (applicable since $\zeta(z)\ne0$ there and $\Re(1-z)=\frac74$) gives
$H_{x,t}(z)=c_0\phi_{x,t}(z)+q(z)$ with $c_0=-\log\pi+\psi_2(-\frac34+it)$; the integral of
$\phi_{x,t}$ over this line is $0$ by Step 5 with $u=x^{-1}\le1$ (here $x\ge1$ is used), and the
bound $V(\frac74)$ of Step 1, the bound
$\abs{\psi_2(-\frac34+i(t+v))-\psi_2(-\frac34+it)}\le\log(1+\abs v)+4C_{\mathrm{st}}$, which follows from
Step 1 and $\abs{\log(1+a^2)-\log(1+b^2)}\le2\log(1+\abs{a-b})$, and the bound for $K$ of Step 5 give
$\abs{q(-\frac34+iy)}\le x^{-3/4}M(y-t)$, with $M$ integrable since
$\log(1+\abs v)/(1+v^2)\le4(1+\abs v)^{-3/2}$. So $y\mapsto H_{x,t}(-\frac34+iy)$ is integrable, with
integral $L_-$ of modulus at most $x^{-3/4}\int_\R M(v)\,dv$. Solving the identity of Step 4 for
$\Sigma(x,t)$ and multiplying by $x^{-1/2+it}$, the left-hand side of the claim is
$\abs{x^{1/2}K(1-it)+x^{-1/2+it}L_-/(2\pi)}$, since $\phi_{x,t}(1)=x^{1-it}K(1-it)$, and the bound
$\abs{K(1-it)}\le16/(1+t^2)$ of Step 5 bounds it by $16x^{1/2}/(1+t^2)+C_Ex^{-5/4}$.
\end{proof}

\section{A mean square and the pairs of zeros}\label{sec:meansquare}


This section bounds the mean square over $t\in\R$ of the truncated zero sum $\Sigma_T(x,t)$ of
\cref{sec:explicit} (\cref{thm:mean-square}) and averages this bound in Fejér's manner over
$x=T^\alpha$, $0\le\alpha\le a$. The resulting double integral $\Phi(T,a)$ is at least
$\frac\pi2a^2\sum_{\rho\in\ZZ T}w(\rho)^2$ (\cref{lem:fejer-lower}), where $w(\rho)=\ordN_\rho\zeta$
for $\rho\in\ZZ T$ (\cref{sec:explicit}), and at most $(1+\eta)\frac{T\log T}4(\frac{a^3}3+a)$ plus
terms which, for each fixed $0<a<1$ and fixed $\eta>0$, are $o(T\log T)$
(\cref{prop:fejer-upper,lem:square-sum}); \cref{sec:simple} combines the two bounds. Integrals are
Lebesgue integrals and are $0$ when the integrand is not integrable; for real $a$ and $b$, $\int_a^b$
is the integral over $(a,b]$ if $a\le b$ and the negative of the integral over $(b,a]$ otherwise.

The constants. Let $W$, $\mathcal D$, $p_t$, $C_E$, $C_{\mathrm{ld}}$ and $C_{\mathrm z}$ be as in
\cref{sec:explicit}. For real $x>0$ and $n\in\N$ put $w_x(n)=\vM(n)\,W(x/n)$ if $n\ge1$ and
$w_x(0)=0$, and $S_1(x)=\sum_{n\in\N}w_x(n)^2$, $S_2(x)=\sum_{n\in\N}n\,w_x(n)^2$. For real $x>0$ and
$t$ put $\mathcal A_x(t)=-\frac12x^{-1/2+it}\mathcal D(x,t)$ and
$\mathcal B_x(t)=\frac12x^{-1+it}\bigl(-\frac{\zeta'}\zeta(p_t)\bigr)$. By
\cite{FireflySentinelSelbergLean} there is a real $A_0$ with
$\abs{\PsiC(y)-y}\le A_0\bigl(\sqrt y\,\log^2(y+2)+1\bigr)$ for every real $y\ge0$; fix such an $A_0$
and a real $C_0$ with the property of $C$ in \cref{thm:v-mean-value}. Put $A_\psi=\max(A_0,0)$,
$E_\psi(y)=A_\psi\bigl(\sqrt y\,\log^2(y+2)+1\bigr)$ for real $y\ge0$, $K_\psi=6912A_\psi$,
\[
C_{\mathrm{sq}}=\max\Bigl(\frac14+\frac{16}3K_\psi,\ 8\sum_{n\in\N}\vM(n)^2n^{-3}\Bigr),\qquad
C_{\mathrm{mo}}=\max\Bigl(2+\frac{28}5K_\psi,\ 8\sum_{n\in\N}\vM(n)^2n^{-2}\Bigr),
\]
$C_{\mathrm{MV}}=\max(C_0,0)$, $C_R=512\pi+2C_E^2+1$ and
$C_{\mathrm{tr}}=4C_{\mathrm z}^2\int_\R(1+\abs t)^{-3/2}\,dt+1$.

The prime sums. For every real $x\ge1$, $S_1(x)/x\le\log x+C_{\mathrm{sq}}$ and
$S_2(x)/x\le C_{\mathrm{mo}}\,x\,(\log x+1)^2$. This is partial summation against $\PsiC$, with
$\abs{\PsiC(y)-y}\le E_\psi(y)$ and $\log(t+2)E_\psi(t)\le K_\psi t^{3/4}$ for $t\ge1$: since
$W(y)^2\le\min(y^{-1},y^3)$ and $\vM(n)^2\le\vM(n)\log n$, one uses $w_x(n)^2\le\vM(n)^2n/x$ for
$n\le x$, with $\sum_{n\le x}n\vM(n)\le x^2/2+2xE_\psi(x)$, and $w_x(n)^2\le x^3\vM(n)^2n^{-3}$ for
$n>x$, with Abel summation of $t^{-3}\log t$ against $\PsiC$ (for $1\le x<2$ this bound alone
suffices); the bound for $S_2$ is the same argument with $n\,w_x(n)^2\le x^3\vM(n)^2n^{-2}$ on $n>x$
and $t^{-2}\log t$. For all real $x>0$ and $T\ge0$,
\[
\int_0^T\abs{\mathcal D(x,t)}^2\,dt\le T\,S_1(x)+C_{\mathrm{MV}}\,S_2(x):
\]
since $w_x(n)\le x^{3/2}\vM(n)n^{-3/2}$, the series $\mathcal D(x,t)=\sum_nw_x(n)n^{-it}$ converges
absolutely and uniformly in $t$, \cref{thm:v-mean-value} with $c(n)=w_x(n)$, $t_0=0$ and $U=T$ bounds
the integral for every partial sum, and the bound passes to the limit.

\begin{theorem}\label{thm:mean-square}
For all real $x$ and $T$ with $1\le x\le T$,
\begin{multline*}
\int_\R\abs{\Sigma_T(x,t)}^2dt\le\Bigl(\sqrt{\tfrac T4\bigl(\log x+C_{\mathrm{sq}}+1\bigr)
+\tfrac14C_{\mathrm{MV}}C_{\mathrm{mo}}\,x(\log x+1)^2}\\
+\tfrac{\sqrt T}2x^{-1}\bigl(\log(T+2)+C_{\mathrm{ld}}\bigr)+\sqrt{C_RT}+\sqrt{C_{\mathrm{tr}}}\,\log(T+6)\Bigr)^2.
\end{multline*}
\end{theorem}

\begin{proof}
Write $\Sigma(x,t)=\mathcal A_x(t)+\mathcal B_x(t)+R(t)$ with the remainder $R$ that
\cref{thm:explicit-formula} bounds; $\Sigma(x,\cdot)$, $\mathcal D(x,\cdot)$ and $\mathcal B_x$ are
continuous in $t$ (\cref{sec:explicit}, Step 2, the uniform convergence above, and $\zeta(p_t)\ne0$),
hence so is $R$. On $(0,T]$: since $\abs{\mathcal A_x(t)}^2=\abs{\mathcal D(x,t)}^2/(4x)$, the bounds
for the prime sums give
$\int_{(0,T]}\abs{\mathcal A_x}^2\le\frac T4(\log x+C_{\mathrm{sq}})+\frac14C_{\mathrm{MV}}C_{\mathrm{mo}}x(\log x+1)^2$;
the bound for $\frac{\zeta'}\zeta(p_t)$ of \cref{sec:explicit} gives
$\abs{\mathcal B_x(t)}\le\frac12x^{-1}(\log(\abs t+2)+C_{\mathrm{ld}})$; and \cref{thm:explicit-formula}
with $x^{-5/4}\le1$ gives $\abs{R(t)}^2\le512x/(1+t^2)+2C_E^2$, whose integral is at most $C_RT$
since $\int_0^T(1+t^2)^{-1}dt<\pi$, $x\le T$ and $T\ge1$. For real $u,v$ and $F,G>0$,
$(u+v)^2\le(1+G/F)u^2+(1+F/G)v^2$, the difference being $(Gu-Fv)^2/(FG)$; so if
$\int\abs f^2\le F^2$ and $\int\abs g^2\le G^2$, then $\int\abs{f+g}^2\le(F+G)^2$. Two applications
of this, with the first three summands inside the square on the right-hand side of the theorem as $F$
and $G$ (they are positive, as $\log x\ge0$, $T\ge1$,
$C_{\mathrm{ld}},C_{\mathrm{sq}},C_{\mathrm{mo}},C_{\mathrm{MV}}\ge0$ and $C_R>0$), bound
$\int_{(0,T]}\abs{\Sigma(x,t)}^2dt$ by the square of their sum. Finally
$\abs{\Sigma_T(x,t)-\one_{[0,T]}(t)\Sigma(x,t)}\le B(T,t)$ (\cref{sec:explicit}, Step 2), and
$\int_\R B(T,t)^2dt\le4C_{\mathrm z}^2\log^2(T+6)\int_\R(1+\abs t)^{-3/2}dt\le C_{\mathrm{tr}}\log^2(T+6)$;
a third application, on $\R$, gives the theorem.
\end{proof}

In the rest of this section $T$ is real, $\rho$ and $\rho'$ run over the finite set $\ZZ T$
(\cref{sec:zeta}), and $\gamma=\Im\rho$, $\gamma'=\Im\rho'$. Logarithms follow the conventions of
\cref{app:lean}, and $\sqrt y=0$ for real $y<0$. For real $\gamma,\gamma'$ put
$J(\gamma,\gamma')=\int_\R k(t-\gamma)\,k(t-\gamma')\,dt$, with $k$ as in \cref{sec:explicit}, and
for real $\alpha$ and $a$ put
\[
\mathcal F(T,\alpha)=\int_\R\bigl\lvert\Sigma_T\bigl(e^{\alpha\log T},t\bigr)\bigr\rvert^2dt,\qquad
\Phi(T,a)=\int_0^a\!\!\int_0^a\mathcal F(T,\beta-\beta')\,d\beta'\,d\beta.
\]

\begin{lemma}\label{lem:fejer}
\begin{enumerate}[label=(\roman*)]
\item For all real $\gamma$ and $\gamma'$, $J(\gamma,\gamma')\ge0$ and $J(\gamma,\gamma)=\pi/2$.
\item For every real $\alpha$,
\[
\mathcal F(T,\alpha)=\sum_{\rho\in\ZZ T}\sum_{\rho'\in\ZZ T}w(\rho)w(\rho')J(\gamma,\gamma')
\cos\bigl(\alpha\log T\,(\gamma-\gamma')\bigr),
\]
$\mathcal F(T,-\alpha)=\mathcal F(T,\alpha)$, and $\alpha\mapsto\mathcal F(T,\alpha)$ is continuous.
\item For every real $a$,
\begin{multline*}
\Phi(T,a)=\sum_{\rho\in\ZZ T}\sum_{\rho'\in\ZZ T}w(\rho)w(\rho')J(\gamma,\gamma')
\Bigl(\Bigl(\int_0^a\cos\bigl(\beta\log T\,(\gamma-\gamma')\bigr)d\beta\Bigr)^2\\
+\Bigl(\int_0^a\sin\bigl(\beta\log T\,(\gamma-\gamma')\bigr)d\beta\Bigr)^2\Bigr).
\end{multline*}
\item Let $a\ge0$ be real and let $U\colon\R\to\R$ be continuous with $\mathcal F(T,u)\le U(u)$ for
every $u\in[0,a]$. Then $\Phi(T,a)\le2\int_0^a(a-u)\,U(u)\,du$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $k>0$ is integrable, and $k^2$ is the derivative of $t/(2(1+t^2))+\frac12\arctan t$, whose limits
at $\pm\infty$ are $\pm\pi/4$; translate by $\gamma$. (ii) $Z_\rho(e^{\alpha\log T},t)=w(\rho)k(t-\gamma)e^{i\alpha\log T\,\gamma}$,
and $\abs{\sum_\rho r_\rho e^{i\theta_\rho}}^2=\sum_{\rho,\rho'}r_\rho r_{\rho'}\cos(\theta_\rho-\theta_{\rho'})$ for
real $r_\rho,\theta_\rho$; integrate the finite double sum termwise. Evenness and continuity are those
of the cosine. (iii) Insert (ii) into $\Phi$, exchange the integrals with the finite sums, and use
$\cos((\beta-\beta')c)=\cos(\beta c)\cos(\beta'c)+\sin(\beta c)\sin(\beta'c)$. (iv) For
$\beta,\beta'\in[0,a]$, $\mathcal F(T,\beta-\beta')=\mathcal F(T,\abs{\beta-\beta'})\le U(\abs{\beta-\beta'})$ by
(ii); integrate in $\beta'$ (the inner integral is continuous in $\beta$ by (ii)), split at $\beta'=\beta$
to get $\int_0^\beta U+\int_0^{a-\beta}U$, integrate in $\beta$, and use
$\int_0^a\int_0^\beta U(u)\,du\,d\beta=\int_0^a(a-u)U(u)\,du$, which is an integration by parts.
\end{proof}

\begin{lemma}\label{lem:fejer-lower}
For all real $T$ and $a$,
\[
\frac\pi2\,a^2\sum_{\rho\in\ZZ T}w(\rho)^2\le\Phi(T,a).
\]
\end{lemma}

\begin{proof}
In \cref{lem:fejer}(iii) every term is non-negative, since $w\ge0$ (\cref{sec:explicit}) and
$J\ge0$ (\cref{lem:fejer}(i)). Keep only the terms with $\rho=\rho'$: there $J(\gamma,\gamma)=\pi/2$,
$\int_0^a\cos0\,d\beta=a$ and $\int_0^a\sin0\,d\beta=0$.
\end{proof}

The next lemma bounds $\mathcal F(T,u)$ by \cref{thm:mean-square} at $x=e^{u\log T}$ and prepares the
integration over $u$ in \cref{lem:fejer}(iv). For real $T$, $a$, $u$ and $\eta$ put $L=\log T$,
$\ell_T=\log(T+2)+C_{\mathrm{ld}}$,
\[
E(T,a)=\sqrt{\tfrac14C_{\mathrm{MV}}C_{\mathrm{mo}}e^{aL}}\,(L+1)+\sqrt{C_RT}+\sqrt{C_{\mathrm{tr}}}\,\log(T+6),
\]
\[
U_{T,a}(u)=\Bigl(\sqrt{\tfrac T4\bigl(uL+C_{\mathrm{sq}}+1\bigr)}+\tfrac{\sqrt T}2e^{-Lu}\ell_T+E(T,a)\Bigr)^2,
\]
\[
\begin{split}
\mathrm{Maj}(T,a,\eta)=2\Bigl(&(1+\eta)\tfrac T4\Bigl(\tfrac{La^3}6+\tfrac{(C_{\mathrm{sq}}+1)a^2}2\Bigr)
+(1+\eta)\,a\,\tfrac T4\ell_T^2\cdot\tfrac1{2L}+(1+\eta)\,a\,\tfrac T2\ell_T\cdot\tfrac2L\\
&+(1+\eta)\,a\,\tfrac T2\ell_T\sqrt{C_{\mathrm{sq}}+1}\cdot\tfrac1L+\bigl(1+\tfrac1\eta\bigr)a^2E(T,a)^2\Bigr).
\end{split}
\]

\begin{lemma}\label{lem:pair-bound}
\begin{enumerate}[label=(\roman*)]
\item For all real $T$ and $a$, the function $U_{T,a}$ is continuous.
\item For all real $T,a,u$ with $T\ge1$ and $0\le u\le a\le1$, $\mathcal F(T,u)\le U_{T,a}(u)$.
\item For all real $T,a,\eta,u$ with $T\ge1$, $\eta>0$ and $0\le u\le a$, with $L=\log T$,
\[
\begin{split}
(a-u)\,U_{T,a}(u)\le{}&(1+\eta)\tfrac T4(a-u)\bigl(uL+C_{\mathrm{sq}}+1\bigr)
+(1+\eta)\,a\,\tfrac T4\ell_T^2\,e^{-2Lu}+(1+\eta)\,a\,\tfrac T2\ell_T\,e^{-Lu/2}\\
&+(1+\eta)\,a\,\tfrac T2\ell_T\sqrt{C_{\mathrm{sq}}+1}\,e^{-Lu}+\bigl(1+\tfrac1\eta\bigr)\,a\,E(T,a)^2.
\end{split}
\]
\item For real $\lambda>0$ and real $a,c,k_0,\dots,k_4$,
\[
\begin{split}
\int_0^a\bigl(k_0(a-u)(u\lambda+c)+k_1e^{-2\lambda u}+k_2e^{-\lambda u/2}+k_3e^{-\lambda u}+k_4\bigr)du
={}&k_0\Bigl(\frac{\lambda a^3}6+\frac{ca^2}2\Bigr)+k_1\frac{1-e^{-2\lambda a}}{2\lambda}\\
&+k_2\frac{1-e^{-\lambda a/2}}{\lambda/2}+k_3\frac{1-e^{-\lambda a}}{\lambda}+k_4a.
\end{split}
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) is clear. (ii) Put $x=e^{uL}$; then $1\le x\le T$, $\log x=uL$, $x^{-1}=e^{-Lu}$ and
$\mathcal F(T,u)=\int_\R\abs{\Sigma_T(x,t)}^2dt$, which \cref{thm:mean-square} bounds. Bound the first
square root there by $\sqrt{\frac T4(uL+C_{\mathrm{sq}}+1)}+\sqrt{\frac14C_{\mathrm{MV}}C_{\mathrm{mo}}e^{uL}}\,(uL+1)$,
using $\sqrt{y+z}\le\sqrt y+\sqrt z$, and use $e^{uL}\le e^{aL}$ and $uL+1\le L+1$; all summands are
non-negative ($E(T,a)\ge0$ for $T\ge1$), so the square is at most $U_{T,a}(u)$.
(iii) Write $U_{T,a}(u)=(y_1+y_2+E(T,a))^2$ with $y_1=\sqrt{\frac T4(uL+C_{\mathrm{sq}}+1)}$ and
$y_2=\frac{\sqrt T}2e^{-Lu}\ell_T\ge0$. The inequality $(u+v)^2\le(1+G/F)u^2+(1+F/G)v^2$ of the proof
of \cref{thm:mean-square}, with $F=1$ and $G=\eta$, gives
$(y_1+y_2+E)^2\le(1+\eta)(y_1+y_2)^2+(1+\frac1\eta)E^2$. Expand $(y_1+y_2)^2$: $y_1^2$ and $y_2^2$ give
the first two terms, and $2y_1y_2\le\frac T2\ell_T(\sqrt{uL}+\sqrt{C_{\mathrm{sq}}+1})e^{-Lu}$ with $\sqrt{uL}\le e^{uL/2}$ gives
the next two. Multiply by $a-u\ge0$ and replace $a-u$ by $a$ in all terms but the first.
(iv) The integrand is the derivative of
$k_0\bigl(acu+\frac{a\lambda-c}2u^2-\frac\lambda3u^3\bigr)-k_1\frac{e^{-2\lambda u}}{2\lambda}
-k_2\frac{e^{-\lambda u/2}}{\lambda/2}-k_3\frac{e^{-\lambda u}}\lambda+k_4u$.
\end{proof}

\begin{proposition}\label{prop:fejer-upper}
For all real $T,a,\eta$ with $T>1$, $0<a\le1$ and $\eta>0$, $\Phi(T,a)\le\mathrm{Maj}(T,a,\eta)$.
\end{proposition}

\begin{proof}
By \cref{lem:fejer}(iv) with $U=U_{T,a}$, which is allowed by \cref{lem:pair-bound}(i),(ii),
$\Phi(T,a)\le2\int_0^a(a-u)U_{T,a}(u)\,du$. Bound the integrand by \cref{lem:pair-bound}(iii),
integrate with \cref{lem:pair-bound}(iv) for $\lambda=\log T>0$, and use
$(1-e^{-ba})/b\le1/b$ for $b>0$, the coefficients of the three exponentials being non-negative
($\ell_T\ge0$ since $C_{\mathrm{ld}}\ge0$).
\end{proof}

\section{Simple zeros of \texorpdfstring{$\zeta$}{zeta} and the proof of \texorpdfstring{\cref{thm:C}}{Theorem 1.1}}\label{sec:simple}


This section proves \cref{thm:D} and then \cref{thm:C}. For an integer $\mu$ let $[\mu=1]$ be $1$ if
$\mu=1$ and $0$ otherwise; since $[\mu=1]\ge2\mu-\mu^2$ for $\mu\ge1$, the number of simple zeros of $\zeta$
in $\ZZ T$ is at least twice the sum of the orders of the zeros in $\ZZ T$ minus the sum of their
squares, and for every $\varepsilon>0$ and all large $T$ the first sum is at least
$(1-\varepsilon)\frac T{2\pi}\log T$ (\cref{prop:zero-count-sharp}) while the second is at most
$(\frac a3+\frac1a+\varepsilon)\frac T{2\pi}\log T$ for each $0<a<1$ (\cref{lem:square-sum}, from the
bounds for $\Phi$ of \cref{sec:meansquare}), which gives the proportion $2-\frac43=\frac23$ as $a\to1$.
\Cref{thm:C} then follows from \cref{thm:A} and \cref{thm:D} by the
argument of the proof of \cref{thm:B}, applied to the simple zeros of $\zeta$ alone.

For $T\in\R$ let $X(T)=\frac T{2\pi}\log T$ and let $\Nsimp(T)$ be the number of elements of the
subset $\{\rho\in\ZZ T:\ \ordN_\rho\zeta=1\}$ of the finite set $\ZZ T$ (\cref{sec:zeta}); by the
definition of $\ZZ T$, it is the number of elements of the set in \cref{thm:D}.

\begin{lemma}\label{lem:simple-indicator}
For every $T\in\R$,
\[
\sum_{\rho\in\ZZ T}\bigl(2\ordN_\rho\zeta-(\ordN_\rho\zeta)^2\bigr)\le\Nsimp(T).
\]
\end{lemma}

\begin{proof}
Compare term by term with $\Nsimp(T)=\sum_{\rho\in\ZZ T}[\ordN_\rho\zeta=1]$: for $\rho\in\ZZ T$ we
have $\rho\ne1$, so $\mu=\ordN_\rho\zeta\ge1$ (\cref{sec:zeta}), and $2\mu-\mu^2=\mu(2-\mu)$ is $1$ for
$\mu=1$ and at most $0$ for $\mu\ge2$.
\end{proof}

The weighted sum over the zeros is bounded through the Fej\'er integral $\Phi$ of
\cref{sec:meansquare}, which lies between $\frac\pi2a^2\sum_{\rho\in\ZZ T}w(\rho)^2$ and the
majorant of \cref{prop:fejer-upper}. With the constants $C_{\mathrm{ld}}$ of \cref{sec:explicit} and
$C_{\mathrm{sq}}$ of \cref{sec:meansquare} let
\[
K_{\mathrm{ss}}=\frac{C_{\mathrm{sq}}+1}8+\frac{C_{\mathrm{ld}}+1}4+\frac{(C_{\mathrm{ld}}+1)^2}8
+\bigl(1+(C_{\mathrm{ld}}+1)\bigr)+\frac{\bigl(1+(C_{\mathrm{ld}}+1)\bigr)\sqrt{C_{\mathrm{sq}}+1}}2 .
\]

\begin{lemma}\label{lem:square-sum}
Let $a,\varepsilon\in\R$ with $0<a<1$ and $\varepsilon>0$. There is $T_3\in\R$ such that for every
real $T\ge T_3$
\[
\sum_{\rho\in\ZZ T}w(\rho)^2\le\Bigl(\frac a3+\frac1a+\varepsilon\Bigr)\frac T{2\pi}\log T .
\]
\end{lemma}

\begin{proof}
Put $\eta=\varepsilon a/4$, $\delta=\varepsilon a^2/6$, $L=\log T$, $S(T)=\sum_{\rho\in\ZZ T}w(\rho)^2$,
and let $E(T,a)$, $\ell_T$ and $\mathrm{Maj}$ be as in \cref{sec:meansquare}. Step 1: for $T\ge6$,
\[
\frac\pi2a^2S(T)\le(1+\eta)\frac{TL}4\Bigl(\frac{a^3}3+a\Bigr)+R(T),\qquad
R(T)=2(1+\eta)TK_{\mathrm{ss}}+2\Bigl(1+\frac1\eta\Bigr)E(T,a)^2 .
\]
Indeed, $\frac\pi2a^2S(T)\le\Phi(T,a)\le\mathrm{Maj}(T,a,\eta)$ by
\cref{lem:fejer-lower,prop:fejer-upper}. Here $L\ge1$, since $e<6$, and
$0\le\ell_T\le L+C_5$ with $C_5=C_{\mathrm{ld}}+1$, since $\log(T+2)\le\log(2T)\le L+1$ and
$C_{\mathrm{ld}},C_{\mathrm{sq}}\ge0$ (proof of \cref{thm:mean-square}). So $1/L\le1$,
$\ell_T^2/(2L)\le\frac L2+C_5+\frac{C_5^2}2$ and $\ell_T/L\le1+C_5$; the term $\frac L2$ gives
$(1+\eta)\frac{TL}4a$, and collecting the other terms of $\mathrm{Maj}(T,a,\eta)$ with
$a^2\le a\le1$ bounds it by the right-hand side, the constant being $K_{\mathrm{ss}}$. Step 2: there is $T_2\ge6$ with $R(T)\le\delta\,TL$ for $T\ge T_2$. Indeed, for
$T\ge6$, $e^{-(1-a)L}T=e^{aL}\ge1$, $(L+1)^2\le4L^2$ and $\log(T+6)\le L+1$, so the three summands
of $E(T,a)$ have squares at most $C_{\mathrm{MV}}C_{\mathrm{mo}}e^{aL}L^2$, $C_RT$ and
$4C_{\mathrm{tr}}L^2e^{aL}$, and $(y_1+y_2+y_3)^2\le3(y_1^2+y_2^2+y_3^2)$ gives
$E(T,a)^2\le3\bigl(C_RT+(C_{\mathrm{MV}}C_{\mathrm{mo}}+4C_{\mathrm{tr}})e^{-(1-a)L}TL^2\bigr)$. Hence
$R(T)\le TL\bigl(K_A/L+K_Be^{-(1-a)L}L\bigr)$ with constants $K_A$, $K_B$ formed from $\eta$,
$K_{\mathrm{ss}}$ and the constants of \cref{sec:meansquare}, and the bracket tends to $0$, since
$L\to\infty$ and $ye^{-y}\to0$ as $y\to\infty$, applied to $y=(1-a)L$.

Step 3: let $T\ge T_3=T_2$. Then $TL\ge0$, and
\[
\eta\Bigl(\frac{a^3}3+a\Bigr)=\frac{\varepsilon a^2}3-\frac{\varepsilon a^2}{12}(1-a^2)\le\frac{\varepsilon a^2}3 .
\]
By Steps 1 and 2,
\[
\frac\pi2a^2S(T)\le\frac{TL}4\Bigl(\frac{a^3}3+a\Bigr)+\frac{\varepsilon a^2TL}{12}+\frac{\varepsilon a^2TL}6
=\frac{TL}4\Bigl(\frac{a^3}3+a\Bigr)+\frac{\varepsilon a^2TL}4
=\frac\pi2a^2\Bigl(\frac a3+\frac1a+\varepsilon\Bigr)\frac T{2\pi}L .
\]
Dividing by $\frac\pi2a^2>0$ gives the inequality of the lemma.
\end{proof}

\begin{proof}[Proof of \cref{thm:D}]
Let $\kappa<\frac23$, and put $d=\frac23-\kappa>0$, $a=2/(2+d)$ and $\varepsilon=d/6>0$; then
$0<a<1$. Let $T_3$ be as in \cref{lem:square-sum} for $a$ and $\varepsilon$, and $T_1$ as in
\cref{prop:zero-count-sharp} for $\varepsilon$. Let $T\ge T_0=\max(1,T_1,T_3)$, and write
$\mu_\rho=\ordN_\rho\zeta$ and $N(T)=\sum_{\rho\in\ZZ T}\mu_\rho$ as in \cref{prop:zero-count-sharp}.
The number of elements of the set in \cref{thm:D} is $\Nsimp(T)$, and by \cref{lem:simple-indicator}
\[
\Nsimp(T)\ge\sum_{\rho\in\ZZ T}(2\mu_\rho-\mu_\rho^2)=2N(T)-\sum_{\rho\in\ZZ T}\mu_\rho^2 .
\]
Since $\mu_\rho=w(\rho)$ for every $\rho\in\ZZ T$ (\cref{sec:explicit}), \cref{lem:square-sum} gives
$\sum_{\rho\in\ZZ T}\mu_\rho^2\le(\frac a3+\frac1a+\varepsilon)X(T)$. Since $\frac1a=1+\frac d2$ and
$a<1$, we have $\frac a3+\frac1a\le\frac43+\frac d2$, and $X(T)\ge0$ because $T\ge1$. With
$N(T)\ge(1-\varepsilon)X(T)$ from \cref{prop:zero-count-sharp} we obtain
\[
\Nsimp(T)\ge\Bigl(2(1-\varepsilon)-\frac43-\frac d2-\varepsilon\Bigr)X(T)
=\Bigl(\frac23-\frac d2-3\cdot\frac d6\Bigr)X(T)=\kappa\,X(T)=\kappa\,\frac T{2\pi}\log T .
\]
\end{proof}

The proof of \cref{thm:C} follows the proof of \cref{thm:B}, with the number $\Nsimp(T)$ of simple
zeros of $\zeta$ in place of the sum of the orders of all zeros. At every zero of $\zeta$ in the
upper half-plane the numerator $g$ of \cref{thm:A} vanishes to order at least $128$
(\cref{thm:A}(a)(iv)), which forces multiple zeros of the at most $90$ primitive factors of $F$, of
total order at least $39$ at a simple zero (\cref{lem:sum-order}).

\begin{proof}[Proof of \cref{thm:C}]
Step 1. Choose $F$, $G$, $g_F$ witnessing items (i) to (v) of \cref{thm:A}(a). Since
$F\in\Sel\subseteq\Mem$, \cref{thm:v-gap-one}(iii) and the facts on membership in \cref{sec:selberg}
give $h\in\N$ and primitive $P_1,\dots,P_h\in\Sel$ with $P_1*\dots*P_h=F$; choose functional equations
$(G_i,m_i,g_i)$ of the $P_i$. By \cref{prop:factor-degree}(v), $h\le90$. For $T\in\R$ and
$1\le i\le h$ let $A_i(T)=\{\rho\in\ZZ T:\ \ordN_\rho\zeta=1,\ \ordN_\rho g_i\ge2\}$, let $S_i(T)$ be
as in the proof of \cref{thm:B}, and let $B_i(T)$ be the sum of the weights $b_i(\rho)$ over the
$\rho\in\ZZ T$ with $\ordN_\rho\zeta=1$, where $b_i(\rho)=\min(1,\ordN_\rho g_i/39)$ if
$\ordN_\rho g_i\ge2$ and $b_i(\rho)=0$ otherwise.

Step 2. Let $\rho\in\ZZ T$ with $\ordN_\rho\zeta=1$; then $0<\Re\rho<1$ (\cref{sec:zeta}), and
\cref{lem:sum-order}(i) gives $\sum_i\ordN_\rho g_i\ge39$, the sum over the $i$ with
$\ordN_\rho g_i\ge2$. If one of these orders is at least $39$, its weight is $1$; otherwise every
weight in this sum is $\ordN_\rho g_i/39$. In both cases $\sum_{i=1}^hb_i(\rho)\ge1$, and summing over
these $\rho$ gives, for every $T\in\R$,
\begin{equation}\label{eq:simple-cover}
\Nsimp(T)\le\sum_{i=1}^hB_i(T).
\end{equation}
Moreover $0\le b_i(\rho)\le1$, $b_i(\rho)=0$ unless $\ordN_\rho g_i\ge2$, and
$39\,b_i(\rho)\le\ordN_\rho g_i$, so $B_i(T)\le\#A_i(T)$ and $39\,B_i(T)\le S_i(T)$.

Step 3. $h>0$: for a threshold $T_0$ of \cref{thm:D} with $\kappa=\frac35$ and $T=\max(T_0,3)$,
\cref{thm:D} gives $0<\frac35X(T)\le\Nsimp(T)$, while for $h=0$ the right-hand side of
\eqref{eq:simple-cover} is $0$.

Step 4. For $k\in\N$ let $\kappa_k=\frac23-\frac1{k+2}$, let $T_1(k)$ be a threshold of \cref{thm:D}
for $\kappa_k$, and let $M_k$ be the least natural number with $M_k\ge\max(T_1(k),k)$. By
\cref{thm:D} and \eqref{eq:simple-cover} at $T=M_k$ there is $f(k)\in\{1,\dots,h\}$ with
$\kappa_kX(M_k)/h\le B_{f(k)}(M_k)$, for otherwise the $h\ge1$ opposite strict inequalities would sum
to a contradiction. Some $i_0$ has an infinite fibre $f^{-1}(i_0)$; put $P=P_{i_0}$, $m=m_{i_0}$ and
$g=g_{i_0}$. Then $P$ is primitive, $g$ is entire, and $\Dser Ps$ has sum $g(s)/(s-1)^m$ for every
$s$ with $\Re s>1$ (\cref{def:selberg}).

Step 5. $P\ne\zetaA$. If $P=\zetaA$, then, since $\Dser{\zetaA}s$ has sum $\zetaone(s)/(s-1)$ for
$\Re s>1$ with $\zetaone$ entire (\cref{sec:zeta}), the facts on numerators in \cref{sec:selberg} give
$g(z)(z-1)=\zetaone(z)(z-1)^m$ for every $z\in\C$. Since $\zeta(-2)=0$ (Mathlib),
$\zetaone(-2)=-3\zeta(-2)=0$, so $g(-2)=0$; a zero of one numerator $g_i$ at a point $\ne1$ is a zero
of $g_F$ (\cref{sec:selberg}), so $g_F(-2)=0$, and \cref{thm:A}(a)(v) gives $-2=-n\sqrt2$ with an
integer $n>0$, which is impossible because $\sqrt2$ is irrational.

Step 6. Let $c<1/(270\pi)$ and $c'<13/(90\pi)$, and put $c_0=\max(c,c'/39)$; then
$c_0<1/(270\pi)$, so $\frac23-180\pi c_0>0$; choose $K\in\N$ with $K>(\frac23-180\pi c_0)^{-1}$. Given
$T'\in\R$, the infinite set $f^{-1}(i_0)$ contains some $k>\max(K,\lceil T'\rceil)$; put $T=M_k$, so
$T\ge k\ge T'$. Since $k+2>(\frac23-180\pi c_0)^{-1}$, $c_0<\kappa_k/(180\pi)$, and
$\kappa_k\ge\frac23-\frac12>0$. Since $T\in\N$, $T\log T\ge0$, and with $h\le90$ and $f(k)=i_0$,
\[
c_0\,T\log T\le\frac{\kappa_k}{180\pi}\,T\log T=\frac{\kappa_kX(T)}{90}\le\frac{\kappa_kX(T)}h\le B_{i_0}(T).
\]
By Step 2, $c\,T\log T\le c_0\,T\log T\le\#A_{i_0}(T)$ and
$c'\,T\log T\le39\,c_0\,T\log T\le S_{i_0}(T)$. By the definition of $\ZZ T$, $\#A_{i_0}(T)$ is the
number of elements of the set in \cref{thm:C} for this $g$, and $S_{i_0}(T)$ is the sum in
\cref{thm:C}, a finite-support sum whose index set is a subset of $\ZZ T$. Hence both inequalities of
\cref{thm:C} hold for arbitrarily large $T$.
\end{proof}

\section{Prime coefficients of functions of different degrees}\label{sec:degrees}


This section proves \cref{thm:E,cor:E-criterion}. It uses the statements of
\cref{sec:libraries-degrees}, the facts on membership, on the unit series and on $\GR$ and $\psi$ in
\cref{sec:selberg}, \cref{thm:v-gap-one}(iv), \cref{thm:v-mean-value} and the dictionary of
\cref{app:lean}, and none of
\cref{thm:A,thm:B,thm:C,thm:D}. For arithmetic functions $a,b$ we write
$\Mab ab(x)=\sum_{p\le x}\abs{a(p)-b(p)}/\sqrt p$ for real $x$, as in \cref{thm:E}, and we say that
$(a,b)$ satisfies (H) if for every real $\varepsilon>0$ there is $C\in\R$ with
$\Mab ab(x)\le Cx^{\varepsilon}$ for all real $x\ge1$. For a condition $P$ we write $[P]$ for $1$ if
$P$ holds and $0$ otherwise.

\subsection{Objects}\label{sec:degrees-objects}

\begin{definition}\label{def:deg-objects}
Let $a$ and $b$ be arithmetic functions.
\begin{enumerate}[label=(\alph*)]
\item An \emph{Euler logarithm} $E$ of $a$ consists of $\theta_E,C_E\in\R$ and
$\beta_E\colon\N\times\N\to\C$ such that (1) $\theta_E<1/2$; (2) $C_E>0$; (3) $\beta_E(p,1)=a(p)$ for
every prime $p$; (4) $\abs{\beta_E(p,j)}\le C_Ep^{j\theta_E}$ for every prime $p$ and every $j\ge1$;
(5) for every prime $p$ and every $z\in\C$ with $\abs z<1/p$ the family $(a(p^j)z^j)_{j\in\N}$ is
summable with sum $\exp\lloc{\beta_E(p,\cdot)}(z)$. When Euler logarithms $E_a$ of $a$ and $E_b$ of
$b$ are given, we write $\theta_a,C_a,\beta_a$ and $\theta_b,C_b,\beta_b$ for their data.
\item For Euler logarithms $E_a,E_b$ let $\Delta\beta(p,j)=\beta_a(p,j)-\beta_b(p,j)$, and for
$s\in\C$ and real $\sigma$ let
\begin{gather*}
\ell_{a,b}(s)=\sum_{(p,k)}\Delta\beta(p,k+1)\,(p^{-s})^{k+1},\\
\mu_\sigma(p,k)=[k=0]\,\abs{a(p)-b(p)}\,p^{-\sigma}+[k\ge1]\bigl(\abs{\beta_a(p,k+1)}
+\abs{\beta_b(p,k+1)}\bigr)(p^{-\sigma})^{k+1},
\end{gather*}
where $(p,k)$ runs over the pairs of a prime $p$ and $k\in\N$ and the sum is taken in the
convention of \cref{app:lean}. We write $\ell=\ell_{a,b}$ when $E_a,E_b$ are fixed.
\item For $t\in\R$ let $s_t=\frac12+it$; $\arg$ is the principal argument, with $\arg0=0$. For
$\ell\colon\C\to\C$ and $t\in\R$ let
\[
u_\ell(t)=\limsup_{n\to\infty}\Im\ell\Bigl(\frac12+\frac1{n+1}+it\Bigr),
\]
the limit superior of a real sequence in the sense of Mathlib (a conventional real number if the
sequence is unbounded), and write $u=u_{\ell_{a,b}}$. For entire $F_1,F_2$ and $z\in\C$ let
$\nu_z(F_1,F_2)=\ordN_zF_1-\ordN_zF_2\in\Z$. A triple $(\ell,F_1,F_2)$ of functions $\C\to\C$
\emph{satisfies (L)} if $\ell$ is holomorphic on $\Re s>\frac12$, $F_1$ and $F_2$ are entire,
$F_1(s)=e^{\ell(s)}F_2(s)$ for $\Re s>\frac12$, and $F_2(s)\ne0$ for $\Re s>1$. If $a$ has the
functional equation $(G,m,g)$ and $b$ the functional equation $(G',m',h)$, we put
$F_1(s)=g(s)(s-1)^{m'}$ and $F_2(s)=h(s)(s-1)^m$.
\item Let $G$ be a gamma factor with the data $Q$, $n_G$, $\lambda_j$, $\mu_j$. For $t\in\R$ and
$1\le j\le n_G$ let $z_j(t)=\lambda_js_t+\mu_j$, $x_j=\lambda_j/2+\Re\mu_j$ and
$y_j(t)=\lambda_jt+\Im\mu_j$, and let
\[
\phase G'(t)=\Re\frac{\gf G'(s_t)}{\gf G(s_t)},\qquad\phase G(t)=\int_0^t\phase G'(\tau)\,d\tau,
\qquad\phase G''(t)=-\Im\sum_{j=1}^{n_G}\lambda_j^2\,\trig\bigl(z_j(t)\bigr),
\]
where $\gf G'/\gf G$ is the logarithmic derivative and the integral is oriented. The primes are
part of the names; \cref{lem:deg-gamma-phase}(i) shows that they are derivatives. For two gamma
factors $G,G'$ let $v=\phase G-\phase{G'}$, $v'=\phase G'-\phase{G'}'$, $v''=\phase G''-\phase{G'}''$
and $\Delta=\dG G-\dG{G'}$.
\item Let $\tri(x)=\max(0,1-\abs x)$ and $\tri_2(x)=\int_\R\tri(y)\tri(x-y)\,dy$ for real $x$, let
$\operatorname{sinc}x=(\sin x)/x$ for $x\ne0$ and $\operatorname{sinc}0=1$, and let
$\mathcal Ff(w)=\int_\R e^{-2\pi ixw}f(x)\,dx$ be the Fourier transform. The \emph{Jackson kernel}
and its transform are
\[
K(y)=\frac3{8\pi}\operatorname{sinc}(y/4)^4,\qquad\Kh(\xi)=\frac32\,\tri_2(2\xi)\qquad(y,\xi\in\R),
\]
and for $R>0$ we write $K_R(y)=RK(Ry)$. Let $m_1=\int_\R\abs yK(y)\,dy$ and
$m_2=\int_\R y^2K(y)\,dy$.
\item For real $R$ and $N\in\N$ let $\PR R$ be the set of pairs $(p,k)$ with
$p<\fl{e^R}+1$ and $k<\lceil R/\log2\rceil_+$, where $\lceil x\rceil_+$ is the ceiling of $x$ for
$x\ge0$ and $0$ for $x<0$; let $\PRN RN$ be the set of $(p,k)\in\PR R$ with $k=0$ or
$p^{k+1}\le N$, and $\PB N$ the set of pairs with $p<N+1$ and $k<N+1$. For Euler logarithms
$E_a,E_b$, a pair $(p,k)$ and real $R$ and $\vartheta$ let
\[
\alpha_R(p,k)=\Delta\beta(p,k+1)\,(p^{-1/2})^{k+1}\,\Kh\Bigl(\frac{(k+1)\log p}R\Bigr),\qquad
\xi(p,k)=-(k+1)\log p,
\]
and $q_\vartheta(p,k)=\bigl(\abs{\beta_a(p,2)}+\abs{\beta_b(p,2)}\bigr)^2p^{-(1+\vartheta)}$ if $k=1$
and $q_\vartheta(p,k)=0$ otherwise. For real $\phi$ we write $\ex\phi=\exp(i\phi)$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:deg-discrepancy}
Let $a$ and $b$ be arithmetic functions.
\begin{enumerate}[label=(\roman*)]
\item For real $x$,
$\Mab ab(x)=\sum_{n=0}^{\fl x}[n\text{ is prime}]\,\abs{a(n)-b(n)}/\sqrt n$.
\item For all real $x\le y$: $\Mab ba(x)=\Mab ab(x)$, $0\le\Mab ab(x)$ and $\Mab ab(x)\le\Mab ab(y)$.
\item If $(a,b)$ satisfies (H), then for every real $\sigma>\frac12$ the family
$\bigl(\abs{a(p)-b(p)}\,p^{-\sigma}\bigr)_p$ over the primes is summable.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) and (ii) hold termwise; the set of primes $p\le x$ grows with $x$. (iii) Put
$\delta=\sigma-\frac12$, $\varepsilon=\delta/2$ and $r=2^{\varepsilon-\delta}<1$, and take $C$ from (H)
for $\varepsilon$. The primes in $(2^K,2^{K+1}]$ contribute at most
$2^{-K\delta}\Mab ab(2^{K+1})\le C2^{\varepsilon}r^K$ to $\sum_p\abs{a(p)-b(p)}p^{-\sigma}$, so the
partial sums of this series of non-negative terms are at most $C2^{\varepsilon}/(1-r)$.
\end{proof}

\subsection{The logarithm of the quotient}\label{sec:degrees-quotient}

Under (H) and the Ramanujan bound the logarithm of the quotient of the two Euler products is a
convergent series on $\Re s>\frac12$: the terms at the primes converge by
\cref{lem:deg-discrepancy}(iii), and the terms at the prime powers because the Ramanujan bound passes
to the logarithmic Euler coefficients (\cref{lem:deg-euler-log}(v)), while $\theta<\frac12$ controls
the high powers (\cref{lem:deg-euler-log}(vi)).

\begin{lemma}\label{lem:deg-euler-log}
Let $a$ be an arithmetic function, $p\in\N$, $\theta,C\in\R$ and $c\colon\N\to\C$.
\begin{enumerate}[label=(\roman*)]
\item If $a\in\Sel$, then $a$ has an Euler logarithm. If $E$ is an Euler logarithm of $a$ and $p$ is
prime, then $\beta_E(p,\cdot)$ is log-bounded at $p$ with $(\theta_E,C_E)$.
\item If $c$ is log-bounded at $p$ with $(\theta,C)$, then the $k$-th derivative of $\lloc c$ at $0$ is
$k!\,c(k)$ for every $k\ge1$.
\item Let $U\subseteq\C$ be open and connected, let $L,F$ be holomorphic on $U$ with
$e^{L(z)}=e^{F(z)}$ for $z\in U$, and let $z_0\in U$ with $L(z_0)=F(z_0)$. Then $L=F$ on $U$.
\item Let $E$ be an Euler logarithm of $a$, where $a$ is multiplicative and satisfies the Ramanujan
bound, and let $\Re s>1$. Then the family $\bigl(\beta_E(p,k+1)(p^{-s})^{k+1}\bigr)_{(p,k)}$ is
summable and $\sum_{n\ge1}a(n)n^{-s}=\exp\bigl(\sum_{(p,k)}\beta_E(p,k+1)(p^{-s})^{k+1}\bigr)$.
\item Let $E$ be an Euler logarithm of $a$, where $a(1)=1$ and $a$ satisfies the Ramanujan bound.
For every real $\varepsilon>0$ there is $B\ge1$ with $\abs{\beta_E(q,k)}\le B^kq^{k\varepsilon}$ for
every prime $q$ and every $k\ge1$.
\item Let $E$ be an Euler logarithm of $a$, where $a(1)=1$ and $a$ satisfies the Ramanujan bound,
and let $\sigma\in\R$ and $k_0\in\N$ with $\theta_E<\sigma$ and $k_0\sigma>1$. Then the family
$\bigl([k_0\le j+1]\,\abs{\beta_E(q,j+1)}\,(q^{-\sigma})^{j+1}\bigr)_{(q,j)}$ over the pairs of a
prime $q$ and $j\in\N$ is summable.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By the dictionary of \cref{app:lean}, $a\in\Mem$, so $a$ has a local Euler product; choosing its
sequence $b$ at each prime gives $\beta_E$, and conditions (1) to (5) are those of the local Euler
product, with $\lloc{\beta_E(p,\cdot)}(z)=l$ by uniqueness of sums. (ii) By
\cref{thm:v-euler-log}(i), $\lloc c$ is the sum of the power series $\sum_{n\ge1}c(n)z^n$ on $\abs z<1/p$;
the $k$-th derivative at the centre is $k!$ times the $k$-th coefficient. (iii) Differentiating
$e^L=e^F$ gives $L'=F'$, so $L-F$ is constant on the connected set $U$. (iv) Summability is
\cref{thm:v-euler-log}(iii); by \cref{thm:v-euler-log}(v), (vii) the series is the product over $p$
of $\sum_ea(p^e)p^{-es}$, by \cref{thm:v-euler-log}(iv) the product of the factors
$\exp\lloc{\beta_E(p,\cdot)}(p^{-s})$ is the exponential of the sum, and the factors agree by
condition (5), \cref{thm:v-euler-log}(ii) and (vi); products are unique.

(v) This is Cauchy's estimate. Let $\abs{a(n)}\le C_0n^\varepsilon$, $C_1=\max(C_0,1)$, $x=q^{\varepsilon}$,
$\rho=1/(4C_1x)$ and $A(z)=\sum_ja(q^j)z^j$. For $\abs z<2\rho$ the series converges, and since $a(1)=1$,
$\abs{A(z)-1}\le2C_1x\abs z<1$, so the principal logarithm $\operatorname{Log}A$ is holomorphic there.
By condition (5) and (iii), $\lloc{\beta_E(q,\cdot)}=\operatorname{Log}A$ on $\abs z<\min(\rho,1/q)$,
both vanishing at $0$. On $\abs z=\rho$ we have $\abs{A(z)-1}\le\frac12$, hence
$\abs{\operatorname{Log}A(z)}\le1$, and Cauchy's estimate with (ii) gives
$\abs{\beta_E(q,k)}\le\rho^{-k}=(4C_1)^kq^{k\varepsilon}$.

(vi) Put $\varepsilon=(k_0\sigma-1)/(2k_0)$, $\tau=\sigma-\varepsilon$, so $k_0\tau>1$, take $B$ from
(v) for $\varepsilon$, put $\delta=\sigma-\theta_E$ and choose an integer $K>2/\delta$. For $j<K$ the
term is at most $B^K(q^{-\tau})^{k_0}$ by (v), since $B\ge1$ and $(q^{-\tau})^{j+1}\le(q^{-\tau})^{k_0}$
for $j+1\ge k_0$; for $j\ge K$ it is at most $C_Eq^{-2}(2^{-\delta})^{j-K}$ by condition (4). Both
majorants are summable, the first because $\sum_qq^{-k_0\tau}$ over the primes converges for
$k_0\tau>1$.
\end{proof}

\begin{proposition}\label{prop:deg-log-quotient}
Let $a$ and $b$ be arithmetic functions with Euler logarithms $E_a$ and $E_b$, and let
$\ell=\ell_{a,b}$ and $\mu_\sigma$ be formed with them.
\begin{enumerate}[label=(\roman*)]
\item If $a\in\Sel$, then $a$ is multiplicative.
\item If $a$ and $b$ are multiplicative and satisfy the Ramanujan bound, then
$\sum_{n\ge1}a(n)n^{-s}=e^{\ell(s)}\sum_{n\ge1}b(n)n^{-s}$ for every $s$ with $\Re s>1$.
\item If $a$ and $b$ satisfy the Ramanujan bound, $a(1)=b(1)=1$ and $(a,b)$ satisfies (H), then
$\mu_\sigma$ is summable for every real $\sigma>\frac12$, $\ell$ is holomorphic on $\Re s>\frac12$, and
$\abs{\ell(s)}\le\sum_{(p,k)}\mu_\sigma(p,k)$ for every real $\sigma>\frac12$ and every $s$ with
$\Re s\ge\sigma$.
\item Let $a,b\in\Sel$, let $a$ have the functional equation $(G,m,g)$ and $b$ the functional
equation $(G',m',h)$. Then $e^{\ell(s)}=\bigl(g(s)/(s-1)^m\bigr)/\bigl(h(s)/(s-1)^{m'}\bigr)$ for
$\Re s>1$, and $g(s)(s-1)^n\ne0$ and $h(s)(s-1)^n\ne0$ for every $n\in\N$ and $\Re s>1$. If moreover
$(a,b)$ satisfies (H), then $g(s)(s-1)^{m'}=e^{\ell(s)}\,h(s)(s-1)^m$ for $\Re s>\frac12$.
\item Let $a,b,G,G',m,m',g,h$ be as in (iv) and let $(a,b)$ satisfy (H). There is $C\ge0$ with
$\abs{\Im\ell(\sigma+it)}\le C\log(2+\abs t)+C$ for all real $\sigma>\frac12$ and $t$.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $\abs{p^{-s}}=p^{-\Re s}$ (\cref{thm:v-euler-log}(ii)) and $\Delta\beta(p,1)=a(p)-b(p)$, the
$(p,k)$ term of $\ell(s)$ has modulus at most $\mu_\sigma(p,k)$ for $\Re s\ge\sigma$. (i) $a\in\Mem$ by the
dictionary of \cref{app:lean}. (ii) Apply \cref{lem:deg-euler-log}(iv) to $E_a$ and $E_b$ and subtract
the summable families. (iii) The part $k=0$ of $\mu_\sigma$ is summable by
\cref{lem:deg-discrepancy}(iii), the part $k\ge1$ by \cref{lem:deg-euler-log}(vi) with $k_0=2$; the
termwise bound and the Weierstrass test give holomorphy on $\Re s>\sigma$ for every $\sigma>\frac12$
and the bound for $\abs{\ell(s)}$. (iv) By (i), (ii) and $\sum_nb(n)n^{-s}\ne0$, a value of $\exp$,
the first identity holds. The non-vanishing is \cref{thm:v-continuation}(ii) with the dictionary of
\cref{app:lean}, and $s\ne1$. Under (H) both sides of the last identity are holomorphic on the
connected half-plane $\Re s>\frac12$ by (iii) and agree on $\Re s>1$ by the first identity, so they
agree on $\Re s>\frac12$ by the identity theorem.

(v) This is Backlund's argument. By \cref{thm:v-dirichlet}(i), (ii), applied to $a-\one$ and to
$b-\one$, whose series are those of $a$ and $b$ minus the series of $\one$, which is the constant $1$
(\cref{sec:selberg}), and whose coefficients at $1$ vanish as $a(1)=b(1)=1$, there is $\sigma_0\ge2$ with
$\abs{g(s)/(s-1)^m-1}\le\frac14$ and $\abs{h(s)/(s-1)^{m'}-1}\le\frac14$ for $\Re s\ge\sigma_0$. On
$\Re s=\sigma_0$ this gives $\abs{e^{\ell(s)}-1}\le(\frac14+\frac14)/\frac34=\frac23$ by (iv), hence
$\Re e^{\ell(s)}\ge\frac13$, and $\abs{F_2(s)}\ge\frac34$ as $\abs{s-1}\ge1$. Fix $t$ and let
$H(z)=\frac12\bigl(F_1(z+it)\cj{F_2(\cj z+it)}+\cj{F_1(\cj z+it)}F_2(z+it)\bigr)$, an entire function with
$H(x)=e^{\Re\ell(x+it)}\abs{F_2(x+it)}^2\cos\Im\ell(x+it)$ for real $x>\frac12$, since
$F_1=e^\ell F_2$ there by (iv). In particular $H(\sigma_0)\ge\frac13(\frac34)^2\ge\frac1{12}$, and every
real $x>\frac12$ with $\cos\Im\ell(x+it)=0$ is a zero of $H$, also where $F_1$ and $F_2$ vanish
together. Apply Jensen's inequality to $H$ with outer radius $\sigma_0$ and inner radius
$\sigma_0-\frac12$ about $\sigma_0$; with $\abs{H(\sigma_0)}\ge\frac1{12}$ and the polynomial growth of
\cref{thm:v-continuation}(i) (with the dictionary of \cref{app:lean}) on the outer circle, it bounds
the number $N$ of zeros of $\cos\Im\ell(\cdot+it)$ on $[\sigma,\sigma_0]$ by $O(\log(2+\abs t))$. Between
two consecutive such zeros the continuous function $\Im\ell(\cdot+it)$ stays in one interval of length
$\pi$ on which the cosine has constant sign, so its change on $[\sigma,\sigma_0]$ is at most $(N+1)\pi$,
and $\abs{\Im\ell(\sigma+it)-\Im\ell(\sigma_0+it)}\le D\log(2+\abs t)+D$ for $\frac12<\sigma\le\sigma_0$.
For $\Re s\ge\sigma_0$, $\abs{\ell(s)}\le\sum\mu_{\sigma_0}$ by (iii).
\end{proof}

\subsection{The phase on the critical line}\label{sec:degrees-phase}

On the critical line the functional equation makes $\gf G(s_t)\Lser a{s_t}$ a real multiple of a
square root of the root number. The phase of $\gf G(s_t)$ is $\phase G(t)$ up to a constant, and the
difference of the degrees of two gamma factors appears in the second derivative of the difference of
their phases.

\begin{lemma}\label{lem:deg-gamma-phase}
Let $G$ be a gamma factor with the data of \cref{def:deg-objects}(d).
\begin{enumerate}[label=(\roman*)]
\item For every real $t$, $\phase G$ has derivative $\phase G'(t)$ and $\phase G'$ has derivative
$\phase G''(t)$ at $t$, and the functions $\phase G'$ and $\phase G''$ are continuous.
\item There is $\kappa_G\in\C$ with $\abs{\kappa_G}=1$ and
$\gf G(s_t)=\abs{\gf G(s_t)}\,\kappa_G\,\ex{\phase G(t)}$ for every real $t$.
\item There are $C\in\R$ and $t_0\ge1$ with
$\bigl\lvert\phase G'(t)-\frac{\dG G}2\log t\bigr\rvert\le C$ for every real $t\ge t_0$.
\item There are $C\in\R$ and $t_0\ge1$ with
$\bigl\lvert\phase G''(t)-\frac{\dG G}{2t}\bigr\rvert\le C/t^2$ for every real $t\ge t_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By \cref{thm:v-gamma-right}, $\Re z_j(t)=x_j>0$ and
$\phase G'(t)=\log Q+\sum_j\lambda_j\Re\psi(z_j(t))$; as $z_j'=i\lambda_j$ and $\psi'=\trig$ on
$\Re z>0$ (\cref{thm:v-trigamma}(ii), (iii)), the chain rule gives the derivative
$-\sum_j\lambda_j^2\Im\trig(z_j(t))=\phase G''(t)$. $\phase G'$ is continuous as it is
differentiable, and $\phase G''$ is continuous since $\trig$ is complex differentiable on $\Re z>0$
(\cref{thm:v-trigamma}(ii)); the fundamental theorem of calculus gives the derivative of $\phase G$. (ii) With $J(t)=\int_0^t\Im\bigl(\gf G'(s_\tau)/\gf G(s_\tau)\bigr)\,d\tau$, the
function $t\mapsto\gf G(s_t)e^{-i\phase G(t)}e^{J(t)}$ has derivative $0$, so it equals
$c=\gf G(\frac12)\ne0$, and $\kappa_G=c/\abs c$. (iii) Since $\frac{\dG G}2=\sum_j\lambda_j$, the
difference is $\log Q+\sum_j\lambda_j\bigl(\Re\psi(z_j)-\log\abs{z_j}\bigr)
+\sum_j\lambda_j\log\bigl(\abs{z_j}/(\lambda_jt)\bigr)+\sum_j\lambda_j\log\lambda_j$; the first sum is
bounded by the bound for $\psi$ in \cref{sec:selberg}, the second by $\frac{\dG G}2\log2$ for large $t$,
as then $\lambda_jt/2\le\abs{z_j(t)}\le2\lambda_jt$, and the third does not depend on $t$. (iv) Comparing the series of $\trig$ termwise with the
telescoping series $z^{-1}=\sum_{n\ge0}\bigl((z+n)^{-1}-(z+n+1)^{-1}\bigr)$ and bounding
$\sum_n\abs{z+n}^{-2}$ by \cref{thm:v-trigamma}(iv) gives $\abs{\trig(z)-z^{-1}}\le3\pi/\abs{\Im z}^2$ for
$\abs{\Im z}\ge1$; for $t$ so large that $y_j(t)\ge\lambda_jt/2+1$ for all $j$, this and
$-\lambda_j^2\Im z_j^{-1}-\lambda_j/t=-\lambda_j(y_j\Im\mu_j+x_j^2)/(t(x_j^2+y_j^2))$ bound
$\abs{-\lambda_j^2\Im\trig(z_j(t))-\lambda_j/t}$ by $(2\abs{\Im\mu_j}+4x_j^2/\lambda_j+12\pi)/t^2$, and
$\frac{\dG G}{2t}=\sum_j\lambda_j/t$.
\end{proof}

By (i) and (iv) applied to $G$ and $G'$, the difference $v=\phase G-\phase{G'}$ has derivative $v'$,
$v'$ has the continuous derivative $v''$, and $v''(t)=\frac\Delta{2t}+O(t^{-2})$. This is how the
difference of the degrees enters the proof of \cref{prop:deg-engine}. In the next proposition, (iii)
makes $u+v$ locally constant off the zeros of $gh$ on the critical line, with a jump of $\pi$ times
the signed order difference at a zero, and counting the zeros with the Riemann--von Mangoldt formula
bounds the mean increment of $u$ in (vii).

\begin{proposition}\label{prop:deg-phase}
\begin{enumerate}[label=(\roman*)]
\item Let $(\ell,F_1,F_2)$ satisfy (L), let $t_1\in\R$, $\rho=s_{t_1}$ and $n=\nu_\rho(F_1,F_2)$. There
are $\delta>0$ and $q$ holomorphic on the disc $\abs{s-\rho}<\delta$ such that (a)
$\ell(s)=n\log(s-\rho)+q(s)$ for $\abs{s-\rho}<\delta$ with $\Re s>\frac12$, where $\log$ is the principal
branch; (b) $F_1(s_t)\ne0$ and $F_2(s_t)\ne0$ for $0<\abs{t-t_1}<\delta$; (c)
$u_\ell(t)=n\arg(s_t-\rho)+\Im q(s_t)$ for every real $t$ with $\abs{t-t_1}<\delta$.
\item Let $(\ell,F_1,F_2)$ satisfy (L) and let $t\in\R$ with $F_1(s_t)\ne0$ and $F_2(s_t)\ne0$. Then
$F_1(s_t)/F_2(s_t)=\abs{F_1(s_t)/F_2(s_t)}\,\ex{u_\ell(t)}$.
\item Let $a,b\in\Sel$, let $a$ have the functional equation $(G,m,g)$ and $b$ the functional equation
$(G',m',h)$, let $E_a,E_b$ be Euler logarithms of $a,b$, and let $(a,b)$ satisfy (H). There is
$w\in\C$ with $\ex{2\bigl(u(t)+\phase G(t)-\phase{G'}(t)\bigr)}=w$ for every real $t$ with
$g(s_t)\ne0$ and $h(s_t)\ne0$.
\item Let $\ell\colon\C\to\C$ and $t\in\R$. If $\Im\ell(\frac12+x+it)\to L$ as $x\to0^+$ through the
real numbers, then $u_\ell(t)=L$. If $\abs{\Im\ell(\sigma+it)}\le M$ for every real $\sigma>\frac12$,
then $\abs{u_\ell(t)}\le M$. If $\ell$ is continuous on $\Re s>\frac12$, then $u_\ell$ is Borel
measurable.
\item We say that $(\ell,F_1,F_2,v,w)$ satisfies (Ph) if $(\ell,F_1,F_2)$ satisfies (L), $v\colon\R\to\R$ is
continuous, $w\in\C$, and $\ex{2(u_\ell(t)+v(t))}=w$ for every real $t$ with $F_1(s_t)\ne0$ and
$F_2(s_t)\ne0$. Let $(\ell,F_1,F_2,v,w)$ satisfy (Ph), let $\alpha\le\beta$ be real with
$F_1(s_\alpha)F_2(s_\alpha)\ne0$ and $F_1(s_\beta)F_2(s_\beta)\ne0$, and let $S$ be a finite set equal to
$\{t\in\R:F_1(s_t)F_2(s_t)=0\}\cap(\alpha,\beta)$. Then
\[
\bigl\lvert(u_\ell+v)(\beta)-(u_\ell+v)(\alpha)\bigr\rvert\le\sum_{x\in S}\pi\bigl(\ordN_{s_x}F_1+\ordN_{s_x}F_2\bigr).
\]
\item Let $a\in\Sel$ have the functional equation $(G,m,g)$. There are $C,T_0\in\R$ such that for
every real $T\ge T_0$ and every finite set $S\subseteq\R$ with $T/2\le x\le5T/2$ and $g(s_x)=0$ for
$x\in S$,
\[
\sum_{x\in S}\ordN_{s_x}g\le\frac{\dG G}\pi\,T\log T+C\,T.
\]
\item Let $a,b\in\Sel$ with Euler logarithms $E_a,E_b$, let $a$ have the functional equation
$(G,m,g)$ and $b$ the functional equation $(G',m',h)$, let $(a,b)$ satisfy (H), and let
$\dG{G'}<\dG G$. There are $C,T_0\in\R$ such that for every real $T\ge T_0$ and every real $y$ with
$\abs y\le T/2$
\[
\int_T^{2T}\abs{u(t)-u(t-y)}\,dt\le\abs y\bigl(2\,\dG G\,T\log T+C\,T\bigr).
\]
\item Let $F$ be entire with $F(c)\ne0$ for some $c\in\C$. Then
$\{t\in[\alpha,\beta]:F(s_t)=0\}$ is finite for all real $\alpha,\beta$, and $\{t\in\R:F(s_t)=0\}$ is
countable.
\end{enumerate}
\end{proposition}

\begin{proof}
(iv) A limit along $x\to0^+$ is the limit of the sequence at $x=1/(n+1)$, hence its limit superior; a
limit superior of values in $[-M,M]$ lies in $[-M,M]$; a countable limit superior of continuous
functions of $t$ is measurable.

(i) Since $F_1(2),F_2(2)\ne0$, near $\rho$ we have $F_i(z)=(z-\rho)^{n_i}q_i(z)$ with $q_i$ analytic and
$q_i(\rho)\ne0$, $n_i=\ordN_\rho F_i$, and $F_i$ has no zeros on a punctured neighbourhood of $\rho$,
which is (b). On a small disc $q_1/q_2$ has a holomorphic logarithm $q_0$. On the convex set where
moreover $\Re s>\frac12$, the holomorphic difference $\ell-n\log(s-\rho)-q_0$ has exponential
identically $1$ by (L) and therefore takes its values in $2\pi i\Z$; being continuous on a connected
set, it is constant (\cref{lem:deg-euler-log}(iii), applied to $\ell$ and $n\log(s-\rho)+q_0$ plus
the value of the difference at one point). Absorbing that constant in $q_0$ gives $q$ and (a).
For $t\ne t_1$ the point $s_t-\rho=i(t-t_1)$ lies off $(-\infty,0]$, where $\arg$ is continuous, and
$q$ is continuous at $s_t$; so $\Im\ell(\frac12+x+it)\to n\arg(s_t-\rho)+\Im q(s_t)$ as $x\to0^+$. For
$t=t_1$ the point $\frac12+x+it_1-\rho=x$ is positive, so $\arg x=0=\arg0$ and
$\Im\ell(\frac12+x+it_1)=\Im q(\frac12+x+it_1)\to\Im q(\rho)=n\arg(s_{t_1}-\rho)+\Im q(s_{t_1})$. In
both cases (iv) gives (c).

(ii) Here $n=0$, so by (i) $u_\ell(t)=\Im q(s_t)$, and letting $s\to s_t$ from the right in
$F_1=e^qF_2$ gives $F_1(s_t)/F_2(s_t)=e^{q(s_t)}=e^{\Re q(s_t)}\ex{\Im q(s_t)}$.

(iii) Let $\rho=s_t$, $X=g(\rho)/(\rho-1)^m$ and $Y=h(\rho)/(\rho-1)^{m'}$. Since $1-\cj\rho=\rho$ and
$0<\Re\rho<1$, the functional equations (\cref{def:selberg}(a)) say that $P=\gf G(\rho)X$ and
$P'=\gf{G'}(\rho)Y$ satisfy $P=\omega_G\cj P$ and $P'=\omega_{G'}\cj{P'}$; hence $Q=P\cj{P'}$ satisfies
$Q=\mu\cj Q$ with $\mu=\omega_G\cj{\omega_{G'}}$. By \cref{prop:deg-log-quotient}(iii), (iv) the triple
$(\ell_{a,b},F_1,F_2)$ satisfies (L), and $F_1(\rho),F_2(\rho)\ne0$ as $\rho\ne1$; so (ii) gives
$Z=F_1(\rho)/F_2(\rho)=\abs Z\ex{u(t)}$, and $X=ZY$. With \cref{lem:deg-gamma-phase}(ii) for $G$ and $G'$,
$Q=R\,\kappa_G\cj{\kappa_{G'}}\,E$ with $R=\abs{\gf G(\rho)}\abs Z\abs{\gf{G'}(\rho)}\abs Y^2>0$ and
$E=\ex{u(t)+\phase G(t)-\phase{G'}(t)}$. From $Q=\mu\cj Q$, $\abs E=1$ and
$\abs{\kappa_G\cj{\kappa_{G'}}}=1$ we get $(\kappa_G\cj{\kappa_{G'}}E)^2=\mu$, so
$E^2=\mu\,(\cj{\kappa_G}\kappa_{G'})^2=:w$, which does not depend on $t$.

(viii) The image of $[\alpha,\beta]$ under $t\mapsto s_t$ is compact and the map is injective, so
\cref{thm:v-continuation}(iv) applies; $\R$ is the union of the intervals $[-n,n]$.

(v) Let $x\in\R$ and take $\delta,q,n$ of (i) at $t_1=x$. For $0<\abs{y-x}<\delta$,
$u_\ell(y)+v(y)=\varphi_\pm(y)=\pm n\frac\pi2+\Im q(s_y)+v(y)$, the sign that of $y-x$, since
$\arg(s_y-s_x)=\pm\frac\pi2$. The functions $\varphi_\pm$ are continuous on $(x-\delta,x+\delta)$ and satisfy
$\ex{2\varphi_\pm}=w$ off $x$. A continuous $\varphi$ with $\ex{2\varphi}$ constant on an interval is
constant there, since $2\varphi$ can only change by multiples of $2\pi$; so $u_\ell+v$ is constant on
each side of $x$, with one-sided values that differ by $n\pi$, and
$\abs n\le\ordN_{s_x}F_1+\ordN_{s_x}F_2$. If $F_1(s_x)F_2(s_x)\ne0$, then $n=0$ and $u_\ell+v$ is constant
near $x$. Induction on the number of points of $S$, splitting $[\alpha,\beta]$ just below and above
$\max S$, gives (v).

(vi) The numerator $g$ has no zeros on $\Re s>1$ (\cref{prop:deg-log-quotient}(iv)), and its zeros with
$\Im s>\htop G$ lie in $0\le\Re s\le1$ (\cref{thm:v-continuation}(iii) with the dictionary of
\cref{app:lean}), finitely many in each bounded window (\cref{thm:v-continuation}(iv)); for
$t_0>\htop G$ the sum of $\ordN_{s_x}g$ over the points of $S$ in
$[t_0,t_0+U]$ is therefore at most $\zin g{t_0}U$. Split $S$ along $[T/2,T]$, $(T,2T]$, $(2T,5T/2]$ and
apply \cref{thm:v-gap-one}(iv), with the dictionary of \cref{app:lean}, to the windows $(t_0,U)=(T/2,T/2),(T,T),(2T,T/2)$, which is allowed for
large $T$. The main terms add up to $\frac{\dG G}{2\pi}\bigl(\frac T2\log\frac T2+T\log T+\frac T2\log(2T)\bigr)
=\frac{\dG G}\pi T\log T$, and the error terms to $O(T)$.

(vii) By (iii), \cref{prop:deg-log-quotient}(iii), (iv) and \cref{lem:deg-gamma-phase}(i),
$(\ell_{a,b},F_1,F_2,v,w)$ satisfies (Ph) with $v=\phase G-\phase{G'}$, and by
(viii) the set $Z=\{t:F_1(s_t)F_2(s_t)=0\}$ is countable and $S=Z\cap[T/2,5T/2]$ is finite. Let
$n(x)=\pi(\ordN_{s_x}F_1+\ordN_{s_x}F_2)$ for $x\in S$. For $T/2\le\alpha\le\beta\le5T/2$ with
$\alpha,\beta\notin Z$, (v) bounds the change of $u+v$ by $\sum_{x\in S\cap(\alpha,\beta)}n(x)$, and the mean value
inequality with \cref{lem:deg-gamma-phase}(iii) for $G$ and $G'$ bounds the change of $v$ by
$L(\beta-\alpha)$ with $L=\frac\Delta2\log\frac{5T}2+O(1)$. For $t\in[T,2T]$ with $t,t-y\notin Z$, apply this to
$\{\alpha,\beta\}=\{t,t-y\}$: a zero $x$ contributes only if $t$ lies in an interval of length $\abs y$
determined by $x$ and $y$. Integrating over $[T,2T]$, which is allowed as $Z\cup(Z+y)$ is a null set
and $u$ is measurable by (iv), gives
$\int_T^{2T}\abs{u(t)-u(t-y)}\,dt\le\abs y\bigl(TL+\sum_{x\in S}n(x)\bigr)$. Since
$\ordN_{s_x}F_1=\ordN_{s_x}g$ and $\ordN_{s_x}F_2=\ordN_{s_x}h$ ($s_x\ne1$), (vi) for $g$ and $h$ gives
$\sum_Sn\le(\dG G+\dG{G'})T\log T+O(T)$, and
$\frac\Delta2+\dG G+\dG{G'}=\frac{3\dG G+\dG{G'}}2\le2\dG G$.
\end{proof}

\subsection{Smoothing and truncation}\label{sec:degrees-smoothing}

The boundary value $u$ is convolved with $K_R$, whose transform $\xi\mapsto\int_\R K_R(y)e^{iy\xi}\,dy=\Kh(\xi/R)$ vanishes for $\abs\xi\ge R$, so
that only the prime powers $p^{k+1}<e^R$ survive; the prime powers $p^{k+1}>N$ with $k\ge1$ are then
dropped at a small cost in mean, while all the pairs $(p,0)$ of $\PR R$ are kept.

\begin{lemma}\label{lem:deg-kernel}
\begin{enumerate}[label=(\roman*)]
\item $K\ge0$ is continuous and integrable, $K(y)\le\frac3{2\pi}\bigl(1+(y/4)^2\bigr)^{-2}$ for real $y$,
and $\int_\R K(y)\,dy=1$. For real $\xi$, $\int_\R K(y)e^{iy\xi}\,dy=\Kh(\xi)$, $\abs{\Kh(\xi)}\le1$, and
$\Kh(\xi)=0$ if $\abs\xi\ge1$.
\item $m_1=12\log2/\pi$, and $y\mapsto\abs yK(y)$ and $y\mapsto y^2K(y)$ are integrable.
\item Let $R>0$. The functions $K_R$, $y\mapsto\abs yK_R(y)$ and $y\mapsto y^2K_R(y)$ are integrable,
$\int_\R K_R=1$, $\int_\R K_R(y)e^{iy\xi}\,dy=\Kh(\xi/R)$ for real $\xi$, $\int_\R\abs yK_R(y)\,dy=m_1/R$
and $\int_\R y^2K_R(y)\,dy=m_2/R^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
These are the classical properties of the Fej\'er and Jackson kernels. The transform of $\tri$ is
$\int_0^12(1-x)\cos(2\pi wx)\,dx=\operatorname{sinc}(\pi w)^2$; the convolution theorem gives
$\mathcal F\tri_2(w)=\operatorname{sinc}(\pi w)^4$, and Fourier inversion, with
$\operatorname{sinc}(x)^4\le4(1+x^2)^{-2}$ (which also gives the bound for $K$), gives
$\tri_2(x)=\int_\R e^{2\pi iwx}\operatorname{sinc}(\pi w)^4\,dw$. The substitution $y=4\pi w$ turns
$\int K(y)e^{iy\xi}\,dy$ into this formula at $x=2\xi$; $\tri_2(0)=\int\tri^2=\frac23$ gives $\int K=\Kh(0)=1$, whence $\abs{\Kh}\le\int K=1$, and
$\tri_2$ vanishes outside $(-2,2)$. The bound for $K$ gives the integrability in (ii). Since $K$ is
even, the substitution $y=4x$ gives $m_1=\frac{12}\pi\int_0^\infty x^{-3}\sin^4x\,dx$. With
$x^{-3}=\frac12\int_0^\infty s^2e^{-xs}\,ds$ for $x>0$, the exchange of the two integrals of a
non-negative function, and $\int_0^\infty e^{-xs}\sin^4x\,dx=24/\bigl(s(s^2+4)(s^2+16)\bigr)$ for
$s>0$, this is
\[
m_1=\frac{12}\pi\int_0^\infty\frac{12\,s}{(s^2+4)(s^2+16)}\,ds
=\frac{12}\pi\Bigl[\frac12\log\frac{s^2+4}{s^2+16}\Bigr]_0^\infty=\frac{12\log2}\pi .
\]
Finally, (iii) is the substitution $y\mapsto Ry$.
\end{proof}

\begin{proposition}\label{prop:deg-smoothing}
Let $a$ and $b$ be arithmetic functions with Euler logarithms $E_a,E_b$, and let $\ell=\ell_{a,b}$.
\begin{enumerate}[label=(\roman*)]
\item If $a$ and $b$ satisfy the Ramanujan bound, $a(1)=b(1)=1$ and $(a,b)$ satisfies (H), then for
all real $\sigma>\frac12$, $R>0$ and $t$
\[
\int_\R K_R(y)\,\ell\bigl(\sigma+i(t-y)\bigr)\,dy=\sum_{(p,k)}\Delta\beta(p,k+1)\bigl(p^{-(\sigma+it)}\bigr)^{k+1}
\Kh\Bigl(\frac{(k+1)\log p}R\Bigr),
\]
the sum taken in the convention of \cref{app:lean}.
\item For real $R$ and a pair $(p,k)\notin\PR R$, $R\le(k+1)\log p$. If $R>0$, then
$\Kh((k+1)\log p/R)=0$ for every pair $(p,k)\notin\PR R$, and for every $s\in\C$ the sum
$\sum_{(p,k)}\Delta\beta(p,k+1)(p^{-s})^{k+1}\Kh((k+1)\log p/R)$, in the convention of \cref{app:lean},
equals the finite sum of the same terms over $\PR R$.
\end{enumerate}
Let now $a,b\in\Sel$, let $a$ have the functional equation $(G,m,g)$ and $b$ the functional equation
$(G',m',h)$, and let $(a,b)$ satisfy (H).
\begin{enumerate}[label=(\roman*),resume]
\item There is $C_u\ge0$ with $\abs{\Im\ell(\sigma+it)}\le C_u(\abs t+2)$ for all real $\sigma>\frac12$
and $t$, and $\abs{u(t)}\le C_u(\abs t+2)$ for all real $t$. If $t\in\R$, $g(s_t)\ne0$ and
$h(s_t)\ne0$, then $\Im\ell(\frac12+x+it)\to u(t)$ as $x\to0^+$ through the real numbers.
\item For real $R>0$ and $t$, the function $y\mapsto K_R(y)u(t-y)$ is integrable and
\[
\int_\R K_R(y)\,u(t-y)\,dy=\Im\sum_{(p,k)\in\PR R}\Delta\beta(p,k+1)\bigl(p^{-(1/2+it)}\bigr)^{k+1}
\Kh\Bigl(\frac{(k+1)\log p}R\Bigr).
\]
\end{enumerate}
Finally:
\begin{enumerate}[label=(\roman*),resume]
\item Let $u_0\colon\R\to\R$ be measurable, let $C_u\ge0$ with $\abs{u_0(t)}\le C_u(\abs t+2)$ for all real
$t$, let $R>0$, $T\ge8$ and $V\ge0$ be real, and suppose that
$\int_T^{2T}\abs{u_0(t)-u_0(t-y)}\,dt\le\abs yV$ for every real $y$ with $\abs y\le T/2$. Then
\[
\int_T^{2T}\Bigl\lvert u_0(t)-\int_\R K_R(y)\,u_0(t-y)\,dy\Bigr\rvert\,dt\le V\,\frac{m_1}R+20\,C_u\,\frac{m_2}{R^2}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(i) By \cref{thm:v-euler-log}(ii), $(p^{-(s-iy)})^{k+1}=(p^{-s})^{k+1}\ex{y(k+1)\log p}$. Insert the
series of $\ell$; since $\int K_R=1$ and the family $\mu_\sigma$ is summable
(\cref{prop:deg-log-quotient}(iii)), the sum of the integrals of the moduli of the terms is finite, so
sum and integral may be interchanged, and each term integrates by \cref{lem:deg-kernel}(iii). (ii) Off
$\PR R$ either $p>e^R$, so that $(k+1)\log p\ge\log p>R$, or $k\ge R/\log2$, so that
$(k+1)\log p\ge k\log2\ge R$. If $R>0$, division by $R$ gives an argument
$(k+1)\log p/R\ge1$, so that the transform vanishes by \cref{lem:deg-kernel}(i); and a family with finite
support has its finite sum as sum.

(iii) The first claim is \cref{prop:deg-log-quotient}(v) with $\log(2+\abs t)\le\abs t+1$, and
\cref{prop:deg-phase}(iv). If $g(s_t)h(s_t)\ne0$, then $\nu_{s_t}(F_1,F_2)=0$ as $s_t\ne1$, and
\cref{prop:deg-phase}(i) at $t_1=t$, applied to $(\ell,F_1,F_2)$, which satisfies (L) by
\cref{prop:deg-log-quotient}(iii), (iv), gives $\ell=q$ on the part of a disc around $s_t$ with
$\Re s>\frac12$ and $u(t)=\Im q(s_t)$; as $q$ is continuous at $s_t$, the limit follows.

(iv) Let $\sigma_n=\frac12+\frac1{n+1}$. By (i), (ii) and taking imaginary parts,
$\int_\R K_R(y)\Im\ell(\sigma_n+i(t-y))\,dy$ equals the right side with $\frac12$ replaced by $\sigma_n$,
a finite sum continuous in $\sigma_n$, which tends to the right side. The set of $t'$ with
$g(s_{t'})h(s_{t'})=0$ is countable (\cref{prop:deg-phase}(viii)), so for almost every $y$ the
integrand tends to $K_R(y)u(t-y)$ by (iii); the bound of (iii) gives the integrable majorant
$C_u(\abs t+2)K_R(y)+C_u\abs yK_R(y)$ (\cref{lem:deg-kernel}(iii)), and $u$ is measurable
(\cref{prop:deg-phase}(iv)). Dominated convergence gives integrability and the identity.

(v) Since $\int K_R=1$, the integrand is at most $\int_\R K_R(y)\abs{u_0(t)-u_0(t-y)}\,dy$. By
Fubini and Tonelli the left side is at most $\int_\R K_R(y)I(y)\,dy$ with
$I(y)=\int_T^{2T}\abs{u_0(t)-u_0(t-y)}\,dt$. For $\abs y\le T/2$, $I(y)\le\abs yV$; for $\abs y>T/2$, the
growth bound gives $I(y)\le TC_u(4T+\abs y+4)\le20C_uy^2$, as $T<2\abs y$ and $4\le T/2<\abs y$.
\Cref{lem:deg-kernel}(iii) gives the claim.
\end{proof}

\begin{proposition}\label{prop:deg-truncation}
Let $a$ and $b$ be arithmetic functions with Euler logarithms $E_a,E_b$.
\begin{enumerate}[label=(\roman*)]
\item For real $R$ and $t$ and every pair $(p,k)$,
$\Delta\beta(p,k+1)\bigl(p^{-(1/2+it)}\bigr)^{k+1}\Kh((k+1)\log p/R)=\alpha_R(p,k)\,\ex{\xi(p,k)t}$.
\item For real $R$ and $N\in\N$,
\[
\sum_{(p,k)\in\PRN RN}\abs{\alpha_R(p,k)}\le\Mab ab(e^R)+C_N,\qquad
C_N=\sum_{(p,k)\in\PB N}\bigl(\abs{\beta_a(p,k+1)}+\abs{\beta_b(p,k+1)}\bigr)p^{-(k+1)/2}.
\]
\item Let $a$ and $b$ satisfy the Ramanujan bound with $a(1)=b(1)=1$, and let $A>0$ and $\delta>0$ be
real. There are $N\in\N$ and $T_0\in\R$ such that for every real $T\ge T_0$, with $R=A\log T$,
\[
\int_T^{2T}\Bigl\lvert\sum_{(p,k)\in\PR R}\alpha_R(p,k)\,\ex{\xi(p,k)t}
-\sum_{(p,k)\in\PRN RN}\alpha_R(p,k)\,\ex{\xi(p,k)t}\Bigr\rvert\,dt\le\delta T.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(i) is \cref{thm:v-euler-log}(ii) with $s=\frac12$ and $y=-t$ as in the proof of
\cref{prop:deg-smoothing}(i). By $\abs{\Kh}\le1$, $\abs{\alpha_R(p,k)}\le\bigl(\abs{\beta_a(p,k+1)}
+\abs{\beta_b(p,k+1)}\bigr)p^{-(k+1)/2}$. (ii) For $k=0$, $\alpha_R(p,0)=(a(p)-b(p))p^{-1/2}\Kh(\log p/R)$
by condition (3) of \cref{def:deg-objects}(a), and $p\le\fl{e^R}$, so these terms contribute at most
$\Mab ab(e^R)$. For $k\ge1$ and $p^{k+1}\le N$ we have $p\le N$ and $k+1<2^{k+1}\le N$, so
$(p,k)\in\PB N$.

(iii) The difference is the sum over the pairs of $\PR R$ with $k\ge1$ and $p^{k+1}>N$. The part
$k\ge2$ is bounded for every $t$ by the tail beyond $N$ of the family
$\bigl(\abs{\beta_a(p,k+1)}+\abs{\beta_b(p,k+1)}\bigr)p^{-(k+1)/2}[k\ge2]$, which is summable by
\cref{lem:deg-euler-log}(vi) with $k_0=3$ and $\sigma=\frac12$. For every $\vartheta>0$,
\cref{lem:deg-euler-log}(v) with $\varepsilon=\vartheta/8$ gives $\abs{\beta_a(p,2)}+\abs{\beta_b(p,2)}\ll_\vartheta
p^{\vartheta/4}$, hence $q_\vartheta(p,1)\ll_\vartheta p^{-1-\vartheta/2}$, and $q_\vartheta$ is summable, as
$\sum_pp^{-x}$ over the primes converges for $x>1$. Choose the cutoff $N$ so that the tail of the
higher powers is at most $\delta/4$ and $\sum_{p^2>N}q_1(p,1)\le\delta^2/64$. The part $k=1$ is the
Dirichlet polynomial $\Phi(2t)$ with $\Phi(\tau)=\sum_{n\le e^R}c(n)n^{-i\tau}$, $c(p)=\alpha_R(p,1)$
for the primes $p$ of this part and $c(n)=0$ otherwise. Since
$\abs{c(p)}^2\le\bigl(\abs{\beta_a(p,2)}+\abs{\beta_b(p,2)}\bigr)^2p^{-2}=q_1(p,1)$, we have
$\sum_p\abs{c(p)}^2\le\sum_{p^2>N}q_1(p,1)\le\delta^2/64$. Now set $\vartheta=1/(2A)$. Then $p\le e^R$
gives $p^\vartheta\le e^{R\vartheta}=\sqrt T$, and
\[
\sum_p\abs{c(p)}^2p\le e^{R\vartheta}\sum_pq_\vartheta(p,1)=\sqrt T\sum_pq_\vartheta(p,1).
\]
Applying \cref{thm:v-mean-value} with start $2T$ and length $2T$, and dividing the integral by two,
gives $\int_T^{2T}\abs{\Phi(2t)}^2\,dt\le T\delta^2/64+C'\sqrt T$ with $C'$ independent of $T$, and
$\abs\Phi\le\frac\eta2+\frac{\abs\Phi^2}{2\eta}$ with $\eta=\delta/4$ gives
$\int_T^{2T}\abs{\Phi(2t)}\,dt\le\frac{5}{32}\delta T+\frac2\delta C'\sqrt T$. For $T\ge T_0$ with $T_0$ so
large that $\frac2\delta C'\sqrt T\le\frac\delta2T$, the total is at most
$(\frac14+\frac5{32}+\frac12)\delta T\le\delta T$.
\end{proof}

\subsection{The oscillatory integral and the proof of \texorpdfstring{\cref{thm:E}}{Theorem 1.5}}\label{sec:degrees-proof}

The last tool is the second-derivative test. It is uniform in an added linear phase, so it applies to
every monomial in the exponential series of a trigonometric polynomial.

\begin{lemma}\label{lem:deg-vdc}
Let $f,f',f''\colon\R\to\R$ be such that $f$ has derivative $f'(x)$ and $f'$ has derivative $f''(x)$
at every real $x$, and $f''$ is continuous; let $v,v',v''\colon\R\to\R$ be likewise.
\begin{enumerate}[label=(\roman*)]
\item If $\alpha\le\beta$ and $r>0$ are real and $r\le f''(x)$ for $x\in[\alpha,\beta]$, then
$\bigl\lvert\int_\alpha^\beta\ex{f(x)}\,dx\bigr\rvert\le6/\sqrt r$.
\item Let $\alpha\le\beta$ and $r>0$ be real with $r\le2v''(x)$ for $x\in[\alpha,\beta]$, let $H$ be a
finite set, $c_i\in\C$ and $\xi_i\in\R$ for $i\in H$, $Q(x)=\sum_{i\in H}c_i\ex{\xi_ix}$ and
$W=\sum_{i\in H}\abs{c_i}$. Then
\[
\Bigl\lvert\int_\alpha^\beta\exp\bigl(Q(x)\bigr)\,\ex{2v(x)}\,dx\Bigr\rvert\le e^W\frac6{\sqrt r}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) is van der Corput's second-derivative test, proved through the first-derivative bound $2/m$ for
$f''\ge0$, $f'\ge m>0$: on each side of the point of $[\alpha,\beta]$ where $\abs{f'}$ is least, the
length bound is used if that side has length at most $1/\sqrt r$, and otherwise it is split at distance
$1/\sqrt r$ from that point, giving $3/\sqrt r$ per side. (ii) A linear phase does not change the second
derivative, so (i) bounds each monomial of $Q^j$, whose coefficients have moduli adding up to $W^j$
(with $W^0=1$), by $6/\sqrt r$; the exponential series of $Q$, dominated by $\sum_jW^j/j!$, is
integrated termwise.
\end{proof}

\begin{proposition}\label{prop:deg-engine}
Let $a,b\in\Sel$, let $a$ have the functional equation $(G,m,g)$ and $b$ the functional equation
$(G',m',h)$, let $(a,b)$ satisfy (H), and let $\dG{G'}<\dG G$.
\begin{enumerate}[label=(\roman*)]
\item There are $K_0\in\R$ and $T_1\ge1$ with
$\frac{\log T}4+K_0\le\Mab ab\bigl(\exp(32\,\dG G\log T)\bigr)$ for every real $T\ge T_1$.
\item There is $C\in\R$ with $\frac{\log x}{128\,\dG G}-C\le\Mab ab(x)$ for every real $x\ge1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Step 0 (constants). Since $\dG{G'}\ge0$, we have $\dG G>0$ and $\Delta=\dG G-\dG{G'}>0$. Fix
Euler logarithms $E_a,E_b$ (\cref{lem:deg-euler-log}(i)), let $\ell=\ell_{a,b}$, $u=u_\ell$,
$v=\phase G-\phase{G'}$, $A=32\,\dG G$ and $\eta=1-3/\pi>0$. By \cref{lem:deg-kernel}(ii) and $\log2<2$,
$m_1/8=3\log2/(2\pi)\le3/\pi=1-\eta$, and $m_2\ge0$. Take $C_u\ge0$ of \cref{prop:deg-smoothing}(iii), $C_8$ of
\cref{prop:deg-phase}(vii), $N$ of \cref{prop:deg-truncation}(iii) for this $A$ and $\delta=\eta/16$,
$C_N$ of \cref{prop:deg-truncation}(ii) for this $N$, $w$ of \cref{prop:deg-phase}(iii), and $C_1$ and
$C_2$ of \cref{lem:deg-gamma-phase}(iv) for $G$ and $G'$. The set $Z$ of $t$ with $g(s_t)h(s_t)=0$ is
countable (\cref{prop:deg-phase}(viii); $g(2)h(2)\ne0$ by \cref{prop:deg-log-quotient}(iv)), hence
null, so $\ex{2(u(t)+v(t))}=w$ for almost every $t$, and $\abs w=1$. By
\cref{lem:deg-gamma-phase}(i), $v$ has derivative $v'$ and $v'$ has the continuous derivative $v''$.
Each step below holds for all sufficiently large $T$; $T_1\ge1$ is the largest of the finitely many
bounds for $T$ it requires, and $K_0=\frac12\log\frac{\eta\sqrt\Delta}{16}-C_N$.

For large $T$ let $R=A\log T>0$, let $\mathrm{Full}(t)=\sum_{(p,k)\in\PR R}\alpha_R(p,k)\ex{\xi(p,k)t}$,
let $\mathrm{Head}(t)$ be the same sum over $\PRN RN$, and let $S_R=\Im\mathrm{Head}$, a continuous
real function. All the pairs $(p,0)$ of $\PR R$, that is, all the primes $p\le e^R$, are kept in
$\mathrm{Head}$.

Step 1 (smoothing). By \cref{prop:deg-smoothing}(iv) and \cref{prop:deg-truncation}(i),
$\int_\R K_R(y)u(t-y)\,dy=\Im\mathrm{Full}(t)$ for every real $t$. By \cref{prop:deg-phase}(vii), for
large $T$ the hypothesis of \cref{prop:deg-smoothing}(v) holds for $u_0=u$ with $C_u$ and
$V=2\,\dG G\,T\log T+\abs{C_8}T$, so
\[
\int_T^{2T}\abs{u(t)-\Im\mathrm{Full}(t)}\,dt\le\bigl(2\,\dG G\,T\log T+\abs{C_8}T\bigr)\frac{m_1}R
+20C_u\frac{m_2}{R^2}=\frac{Tm_1}{16}+o(T),
\]
since $2\,\dG G\,T\log T\cdot m_1/R=Tm_1/16$ for $R=32\,\dG G\log T$; this is where the bandwidth is
fixed, against the coefficient $2\,\dG G$ of the mean increment. The remaining terms are
$O(T/\log T)$ and $O(1/\log^2T)$, so the integral is at most $Tm_1/16+T\eta/16$ for large $T$.

Step 2 (truncation). By \cref{prop:deg-truncation}(iii) with $\delta=\eta/16$ and $\abs{\Im z}\le\abs z$,
$\int_T^{2T}\abs{\Im\mathrm{Full}-S_R}\le T\eta/16$ for large $T$. Hence
$\int_T^{2T}\abs{u-S_R}\le T(m_1/16+\eta/8)$; here $u$ is measurable (\cref{prop:deg-phase}(iv)) and
integrable on $[T,2T]$ since $\abs{u(t)}\le C_u(\abs t+2)$.

Step 3 (lower bound). Since $\ex{2(u+v)}=w$ almost everywhere,
$\bigl\lvert\int_T^{2T}\ex{2(u(t)+v(t))}\,dt\bigr\rvert=T$. As $\abs{\ex x-\ex y}\le\abs{x-y}$ for real $x,y$
(mean value inequality), the integrals of $\ex{2(u+v)}$ and $\ex{2(S_R+v)}$ over $[T,2T]$ differ by at
most $2\int_T^{2T}\abs{u-S_R}\le2T(m_1/16+\eta/8)$, so
\[
\Bigl\lvert\int_T^{2T}\ex{2(S_R(t)+v(t))}\,dt\Bigr\rvert\ge T\Bigl(1-\frac{m_1}8-\frac\eta4\Bigr)\ge\frac{3\eta}4T.
\]

Step 4 (upper bound). For $x\in[T,2T]$, \cref{lem:deg-gamma-phase}(iv) for $G$ and $G'$ gives
\[
2v''(x)\ge\frac{\dG G-\dG{G'}}x-\frac{2(\abs{C_1}+\abs{C_2})}{x^2}\ge\frac\Delta{2T}
-\frac{2(\abs{C_1}+\abs{C_2})}{T^2}\ge\frac\Delta{4T}=:r
\]
for large $T$. Since $2i\Im z=z-\cj z$ and $\cj{\ex\phi}=\ex{-\phi}$,
\[
\ex{2S_R(t)}=\exp\Bigl(\sum_{(p,k)\in\PRN RN}\bigl(\alpha_R(p,k)\ex{\xi(p,k)t}-\cj{\alpha_R(p,k)}\,\ex{-\xi(p,k)t}\bigr)\Bigr)
=\exp\bigl(Q(t)\bigr),
\]
where $Q$ is a trigonometric polynomial as in \cref{lem:deg-vdc}(ii) with the frequencies $\pm\xi(p,k)$
and $W=2\sum_{(p,k)\in\PRN RN}\abs{\alpha_R(p,k)}$. Each frequency contributes only a linear term
$\pm\xi(p,k)t$ to the phase, so the second derivative of every monomial phase is $2v''\ge r$, however
many primes $\mathrm{Head}$ contains. \Cref{lem:deg-vdc}(ii) and \cref{prop:deg-truncation}(ii) give
\[
\Bigl\lvert\int_T^{2T}\ex{2(S_R(t)+v(t))}\,dt\Bigr\rvert\le
\exp\Bigl(2\sum_{(p,k)\in\PRN RN}\abs{\alpha_R(p,k)}\Bigr)\frac6{\sqrt r}
\le\exp\bigl(2(\Mab ab(e^R)+C_N)\bigr)\cdot12\sqrt{T/\Delta}.
\]

Step 5 (comparison). Steps 3 and 4 give, with $X=\Mab ab(e^R)+C_N$,
$\frac{3\eta}4T\le12\,e^{2X}\sqrt{T/\Delta}$, that is, $\frac{\eta\sqrt\Delta}{16}\sqrt T\le e^{2X}$, and so
$\frac{\log T}4+K_0\le\Mab ab(e^R)$ for every $T\ge T_1$. With $e^R=\exp(32\,\dG G\log T)$ this is (i).

(ii) Take $K_0,T_1$ from (i), $L=32\,\dG G\log T_1\ge0$ and $C=\max(-K_0,L/(128\,\dG G))$. Let $x\ge1$.
If $\log x\ge L$, put $T=\exp(\log x/(32\,\dG G))\ge T_1$; then $\exp(32\,\dG G\log T)=x$ and
$\frac{\log T}4=\frac{\log x}{128\,\dG G}$, so (i) gives
$\Mab ab(x)\ge\frac{\log x}{128\,\dG G}+K_0\ge\frac{\log x}{128\,\dG G}-C$. If $\log x<L$, then
$\frac{\log x}{128\,\dG G}-C<0\le\Mab ab(x)$ by \cref{lem:deg-discrepancy}(ii).
\end{proof}

\begin{proof}[Proof of \cref{thm:E}]
If $\dG{G'}<\dG G$, then $\max(\dG G,\dG{G'})=\dG G$ and \cref{prop:deg-engine}(ii) is the claim. If
$\dG G<\dG{G'}$, then $(b,a)$ satisfies (H), since $\Mab ba=\Mab ab$ (\cref{lem:deg-discrepancy}(ii)), and
\cref{prop:deg-engine}(ii) for $(b,a)$ with the functional equations $(G',m',h)$ and $(G,m,g)$ gives
$C$ with $\frac{\log x}{128\,\dG{G'}}-C\le\Mab ba(x)=\Mab ab(x)$ for every real $x\ge1$, and here
$\max(\dG G,\dG{G'})=\dG{G'}$.
\end{proof}

\subsection{Corollaries}\label{sec:degrees-corollaries}

\begin{proof}[Proof of \cref{cor:E-criterion}]
Where $\dG G\ne\dG{G'}$ let $D=\max(\dG G,\dG{G'})$; then $D>0$, since both degrees are non-negative
and they differ.

(i) Suppose that $\dG G\ne\dG{G'}$. Since $\log x>0$ for $x>1$, the hypothesis gives, for every
$\delta>0$, an $X$ with $\Mab ab(x)\le\delta\log x$ for $x\ge X$. With $\delta=1$ this gives (H): for
$\varepsilon>0$ and $X_0=\max(X,1)$, the constant $\Mab ab(X_0)+1/\varepsilon$ works, by
\cref{lem:deg-discrepancy}(ii) and $x^\varepsilon\ge1$ for $1\le x\le X_0$, and by
$\log x\le x^\varepsilon/\varepsilon$ for $x>X_0$. So \cref{thm:E} gives $C$ with
$\Mab ab(x)\ge\log x/(128D)-C$ for $x\ge1$. Taking $\delta=1/(256D)$ and $x\ge1$ with
$\Mab ab(x)\le\log x/(256D)$ and $\log x\ge256D(C+1)$, we get $\log x/(256D)\le C$ and
$C+1\le\log x/(256D)$, a contradiction.

(ii) By \cref{thm:E}, $\Mab ab(x)\ge\log x/(128D)-C$ for $x\ge1$, and the right side tends to $\infty$.

(iii) For $\varepsilon>0$ there is $K\ge0$ with $(1+\log x)^B\le Kx^\varepsilon$ for all real $x\ge1$:
take $K=1$ if $B\le0$, and if $B>0$ use $\log x\le x^{\varepsilon/B}B/\varepsilon$, so that
$1+\log x\le(1+B/\varepsilon)x^{\varepsilon/B}$, and $K=(1+B/\varepsilon)^B$. Hence
$\Mab ab(x)\le\abs CKx^\varepsilon$, which is (H), and \cref{thm:E} gives $C_0$ with
$\Mab ab(x)\ge\log x/(128D)-C_0$ for $x\ge1$. Since $\frac1{128D}-c>0$, we have
$C_0\le(\frac1{128D}-c)\log x$ for all large $x$, and then $c\log x\le\Mab ab(x)$.

(iv) Let $\delta'=\min(\delta,\frac14)$ and $\varepsilon=\delta'/2$, and let $\abs{a(n)}\le K_an^\varepsilon$
and $\abs{b(n)}\le K_bn^\varepsilon$ for all $n$. Each non-zero term of $\Mab ab$ is at most
$(K_a+K_b)p^{\varepsilon-1/2}$, and the primes in $(2^k,2^{k+1}]$ with $a(p)\ne b(p)$ number at most
$C2^{(k+1)(1/2-\delta')}$. So the primes in $(2^k,2^{k+1}]$ contribute at most
$C(K_a+K_b)2^{1/2-\delta'}r^k$ with $r=2^{\varepsilon-\delta'}<1$, and every partial sum is at most
$C(K_a+K_b)2^{1/2-\delta'}/(1-r)$.

(v) Elements of $\Sel$ satisfy the Ramanujan bound, so (iv) gives
$0\le\Mab ab(x)/\log x\le B/\log x$ for $x>1$, which tends to $0$, and (i) gives $\dG G=\dG{G'}$.
\end{proof}

\section{Open questions}\label{sec:open}

What is the least integer $k\ge2$ for which there is a function $F$ of the Selberg class with gamma
factor $Q^s\Gamma(s/\sqrt2)^{k}$ for some $Q>0$ and root number $1$ such that
$\ord_\rho F\ge k\ord_\rho\zeta$ at every zero $\rho$ of $\zeta$ with $0<\Re\rho<1$ and the zeros of
$F$ in $\Re s<0$ are exactly the points $-n\sqrt2$ with $n\ge1$?

Can the primitive function $P$ of \cref{thm:C} be chosen such that $\ord_\rho P\ge2\ord_\rho\zeta$ at
every zero $\rho$ of $\zeta$ with $0<\Re\rho<1$?

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations of a numbered statement and the files that contain them; the
declarations together imply the printed statement, sometimes after unfolding definitions,
specialising variables and applying the dictionary below, and where a row lists more declarations
than the statement needs, the others are those its proof uses. The pinned sources are batch
\texttt{B0072} of \cite{clarelab2026math} at repository commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, a later snapshot than
the tag \texttt{B0072}, batch \texttt{B0095} at commit
\href{https://github.com/clareLab/math/tree/\revS}{\texttt{\StrLeft{\revS}{8}}} and batch
\texttt{B0123} at commit \href{https://github.com/clareLab/math/tree/\revD}{\texttt{\StrLeft{\revD}{8}}},
with the libraries of other authors that each batch ships in its directory \path{vendor} and whose
origin its file \path{NOTICE} records; the Lake projects \texttt{papers/P0022/lean},
\texttt{papers/P0022/lean-simple} and \texttt{papers/P0022/lean-degrees} of \cite{li2026math}; and
Mathlib at the commit \texttt{fc4f59e5} recorded in their files \path{lake-manifest.json}. A path
\texttt{B0072/X.lean}, \texttt{B0095/X.lean} or \texttt{B0123/X.lean} denotes the file
\path{batches/B0072/B0072/X.lean}, \path{batches/B0095/B0095/X.lean} or
\path{batches/B0123/B0123/X.lean} at the commit of its batch, with names relative to the namespace
\texttt{B0072}, \texttt{B0095} or \texttt{B0123}; batches \texttt{B0095} and \texttt{B0123} ship
unchanged copies of the files \texttt{B0072/X.lean} that they use. A path \texttt{P0022/X.lean},
\texttt{P0022Simple/X.lean} or \texttt{P0022Degrees/X.lean} denotes the file of that name in
\path{papers/P0022/lean}, \path{papers/P0022/lean-simple} or \path{papers/P0022/lean-degrees}, with
names relative to the namespace \texttt{P0022}, \texttt{P0022Simple} or \texttt{P0022Degrees}. A
path beginning with \path{SelbergDefinitions/}, \path{SelbergOrthogonality/} or
\path{PrimeNumberTheoremAnd/} denotes the file of that name in the directory
\path{vendor/SelbergOrthogonality} or, for the last, \path{vendor/PrimeNumberTheoremAnd} of batch
\texttt{B0095} in the rows of \cref{sec:libraries-zeros,sec:explicit,sec:meansquare,sec:simple},
of batch \texttt{B0123} in the rows of \cref{sec:libraries-degrees,sec:degrees}, and of batch
\texttt{B0072} in the other rows; a path beginning with \path{Theorems/} denotes the file of that
name in \path{batches/B0072/vendor/Arithmetic/src}, and a path beginning with \path{Mathlib/} the
file of Mathlib; the names in these files are given in full. The printed statements use the
following conventions of the Lean statements. Division by zero gives zero: $z/0=0$ and $0^{-1}=0$
for $z\in\C$; in formulas defining total real-valued functions $\log0=0$, $\log x=\log\abs x$ for
$x<0$ and $x/0=0$. For a family $(x_i)_{i\in I}$ of complex numbers, $\sum_{i\in I}x_i$ is its sum
if the family is summable, that is, absolutely convergent, and $0$ otherwise. A finite-support sum
$\sum_{\rho\in A}f(\rho)$ is the sum of the finitely many non-zero terms if only finitely many terms
are non-zero, and $0$ otherwise, unless the family is explicitly designated an absolutely summable
family. For an arithmetic function $a$ and $s\in\C$, $\Dser as$ has sum $v$ if the family
$(a(n)n^{-s})_{n\ge1}$ is summable with sum $v$, and $\Dser as=0$ if the series
$\sum_{n\ge1}a(n)n^{-s}$ does not converge absolutely. The gamma function is extended by
$\Gamma(-n)=0$ for $n\in\N$, so that $\Gamma(s)^{-1}$ is the entire reciprocal of the gamma function,
and $\psi(s)=\Gamma'(s)/\Gamma(s)$ off the poles and $\psi(-n)=0$. The function $\zeta$ is Mathlib's
\texttt{riemannZeta}: for $t>0$ let $\theta(t)=\sum_{n\in\Z}e^{-\pi n^2t}$, let $f(t)=\theta(t)-1$ for
$t>1$, $f(t)=\theta(t)-t^{-1/2}$ for $0<t<1$ and $f(t)=0$ for $t\le0$ and $t=1$, let
$\Lzero(s)=\frac12\int_0^\infty t^{s/2-1}f(t)\,dt$, the integral being $0$ if the integrand is not
integrable, and $\Lz(s)=\Lzero(s)-1/s-1/(1-s)$; then $\zeta(s)=\Lz(s)/\GR(s)$ for $s\ne0$ and
$\zeta(0)=-1/2$, and $\zeta(1)$ is the value that this formula gives. For $f\colon\C\to\C$,
$\ord_zf=0$ if $f$ is not analytic at $z$, $\ord_zf=\infty$ if $f$ vanishes near $z$, and $\ordN_zf$
is $\ord_zf$ if this is finite and $0$ otherwise. For $g\colon\C\to\C$ and $t_0,U\in\R$,
$\zin g{t_0}U$ is the finite-support sum of $\ordN_\rho g$ over the zeros $\rho$ of $g$ with
$t_0\le\Im\rho\le t_0+U$. A function $g\colon\C\to\C$ has finite order in the strict sense if there
are $C>0$ and $d\in\N$ with $\abs{g(s)}\le\exp\bigl(C(1+\abs s)^d\bigr)$ for all $s$, and quadratic
growth if there is $C>0$ with $\abs{g(s)}\le\exp\bigl(C(1+\abs s)^2\bigr)$ for all $s$; a function
$h\colon\R\to\C$ decays exponentially if there are $b>0$ and $C\ge0$ with $\abs{h(t)}\le Ce^{-bt}$
for all $t\ge1$. An arithmetic function has the functional equation $(G,m,g)$ in the strict sense if
it has the functional equation $(G,m,g)$ and $g$ has finite order in the strict sense, and an Euler
product in the strict sense if the constant $C$ of \cref{def:selberg} can be taken positive; the
class $\SelS$ is $\Sel$ with the Euler product and the functional equation in the strict sense, and
primitivity in $\SelS$ is primitivity with $\SelS$ in place of $\Sel$. An arithmetic function $a$
has a local Euler product if there are $\theta<1/2$ and $C>0$ such that for every prime $p$ there is
$b\colon\N\to\C$ with $b(1)=a(p)$ and $\abs{b(j)}\le Cp^{j\theta}$ for $j\ge1$ such that for every
$z$ with $\abs z<1/p$ there is $l\in\C$ for which $\sum_{j\in\N}b(j+1)z^{j+1}$ is summable with sum
$l$ and $\sum_{j\in\N}a(p^j)z^j$ is summable with sum $e^l$; the class $\Mem$ consists of the
multiplicative arithmetic functions that satisfy the Ramanujan bound, have a local Euler product
and have some functional equation in the strict sense, and primitivity in $\Mem$ is defined as in
$\Sel$. For gamma factors $A$ and $B$, the gamma factor $A\join B$ has $Q_{A\join B}=Q_AQ_B$,
$n_{A\join B}=n_A+n_B$, the weights and shifts of $A$ followed by those of $B$, and
$\omega_{A\join B}=\omega_A\omega_B$; the gamma factor $\Aunit$ has $Q=1$, $n_{\Aunit}=0$ and
$\omega=1$. An arithmetic function $a$ has growth degree $d\in\R$ if there are $m\in\N$, an entire
$g$ and $E\in\R$ such that $\Dser as$ has sum $g(s)/(s-1)^m$ for every $s$ with $\Re s>1$ and, for
all sufficiently large real $\beta$ and $H(t)=g(-\beta+it)/(-\beta+it-1)^m$, there is $C>0$ with
$\abs{H(t)}\le C(1+\abs t)^{d(\beta+1/2)+E}$ for all real $t$ and there is $C>0$ with
$(1+\abs t)^{d(\beta+1/2)-E}\le C\abs{H(t)}$ for all sufficiently large real $t$. The degree
$\deg a$ is, if $a$ has a growth degree, a growth degree of $a$ fixed once and for all, and
$\deg a=0$ otherwise; $\deg a=\dG G$ for every functional equation $(G,m,g)$ of $a\in\Sel$
(\cref{sec:selberg}). The strict notions agree with those of \cref{def:selberg} by the following
dictionary: for an arithmetic function $a$, a gamma factor $G$, $m\in\N$ and $g\colon\C\to\C$, $g$
has finite order if and only if it has finite order in the strict sense; $a$ has the functional
equation $(G,m,g)$ if and only if it has it in the strict sense; $a$ has an Euler product if and
only if it has one in the strict sense; $a\in\Sel$ if and only if $a\in\SelS$; $a$ is primitive if
and only if it is primitive in $\SelS$; and if $a\in\Sel$, then $a\in\Mem$.

\input{leanmap}

\end{document}